\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}

\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,margin=1.09in,top=1.12in,bottom=1.07in,headheight=14pt]{geometry}
\usepackage{placeins}
\definecolor{sea}{HTML}{134B5E}
\definecolor{copper}{HTML}{913F21}
\usepackage[colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\ifdefined\pdfglyphtounicode
\begingroup
\def\mathsizes#1#2{%
  \pdfglyphtounicode{#1big}{#2}\pdfglyphtounicode{#1Big}{#2}%
  \pdfglyphtounicode{#1bigg}{#2}\pdfglyphtounicode{#1Bigg}{#2}}
\def\mathopsizes#1#2{\pdfglyphtounicode{#1display}{#2}\pdfglyphtounicode{#1text}{#2}}
\mathsizes{parenleft}{0028}\mathsizes{parenright}{0029}
\mathsizes{bracketleft}{005B}\mathsizes{bracketright}{005D}
\mathsizes{braceleft}{007B}\mathsizes{braceright}{007D}
\mathsizes{angbracketleft}{27E8}\mathsizes{angbracketright}{27E9}
\mathsizes{floorleft}{230A}\mathsizes{floorright}{230B}
\mathsizes{ceilingleft}{2308}\mathsizes{ceilingright}{2309}
\mathsizes{radical}{221A}\mathsizes{slash}{002F}
\mathopsizes{integral}{222B}\mathopsizes{summation}{2211}
\mathopsizes{product}{220F}\mathopsizes{union}{22C3}
\mathopsizes{logicaland}{22C0}\mathopsizes{circlemultiply}{2A02}
\pdfglyphtounicode{vextendsingle}{007C}\pdfglyphtounicode{vextenddouble}{2016}
\pdfglyphtounicode{hatwide}{005E}\pdfglyphtounicode{hatwider}{005E}
\pdfglyphtounicode{tildewide}{007E}\pdfglyphtounicode{tildewider}{007E}
\endgroup
\fi
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\makeatletter
\def\section{\@startsection{section}{1}\z@
  {1.25\linespacing\@plus.4\linespacing}{.52\linespacing}%
  {\normalfont\large\bfseries\color{sea}\raggedright}}
\def\subsection{\@startsection{subsection}{2}\z@
  {.85\linespacing\@plus.25\linespacing}{.26\linespacing}%
  {\normalfont\bfseries\raggedright}}
\def\subsubsection{\@startsection{subsubsection}{3}\z@
  {.54\linespacing\@plus.3\linespacing}{-.5em}%
  {\normalfont\itshape}}
\makeatother
\newcommand{\entryline}[2]{\noindent
  \makebox[1.85em][l]{\color{copper}\textsf{\textbf{\ref*{#1}}}}%
  \hyperref[#1]{#2}\nobreak\hspace{.55em}{\color{sea!42}\dotfill}\hspace{.55em}\pageref{#1}\par}
\allowdisplaybreaks[1]
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\ind}{\mathbf1}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\ent}{\mathsf H}
\newcommand{\dif}{\mathsf h}
\newcommand{\mi}{\mathsf I}
\newcommand{\calT}{\mathcal T}
\newcommand{\calR}{\mathcal R}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Exp}{\operatorname{Exp}}

\newcommand{\pos}[1]{(#1)_+}
\definecolor{deep}{HTML}{184661}
\definecolor{rust}{HTML}{AB431F}
\definecolor{pine}{HTML}{126A61}
\definecolor{fog}{HTML}{EDF3F5}
\newcommand{\panel}[1]{{\color{deep}\sffamily\bfseries #1}}

\newcommand{\G}{\mathcal G}
\newcommand{\W}{\mathcal W}
\newcommand{\V}{\mathcal V}

\newcommand{\Z}{\mathbb Z}
\newcommand{\rinf}{\mathcal R_\infty}
\newcommand{\surp}{\imath}
\newcommand{\lab}{\mathcal L}

\newcommand{\tc}{\operatorname{TC}}
\newcommand{\ex}{\mathcal E}
\newcommand{\code}{\mathcal M}

\newcommand{\uu}{\mathrm{Unif}}
\newcommand{\dens}{h_*}

\hypersetup{pdftitle={Grouping permanent cuts in Luce permutations and the value of split ranks},pdfauthor={Adam Guetz}}
\title[Grouping permanent cuts]{Grouping permanent cuts in Luce permutations\\and the value of split ranks}
\author{Adam Guetz}
\thanks{Learned Response Labs.}
\date{December 28, 2026}
\begin{document}
\begin{abstract}
One observer watches a Luce permutation split at its permanent
prefix cuts. Another folds the line in half and waits for both
members of a reflected pair. The observers must decide whether
they saw the same clocks. With individual cuts, two binary trees
already suffice for a linear-time support test. For $n\ge253$ labels
a test using $57$ comparisons has power one at size below $4.8\%$.
Grouping the layers in aligned pairs makes every pair of rankings
possible. At any fixed width of at least two, both errors
can be exponentially small, and ranking either tree strictly
improves the optimal rate at fixed power. We derive reliability
thresholds, exhibit the information carried by a shared winning
time and give computable bounds for the loss from limiting
comparisons to a finite radius.
\end{abstract}
\maketitle

Take two neighboring layers, each with a left and a right cut.
If the first layer wins on each arm, it wins on the fold too.
A violation of this implication certifies that two observers
were watching different races. Neither needs a stopwatch or
even a ranking of distant events.

The implication can fail for groups. On the two arms the first
cuts in a group can come from different layers, so both arms may
favor one group even while a pair in another group finishes first.
We show that with two layers per group the obstruction disappears
entirely. The statistical question survives. How fast can we
distinguish a common race from two independent ones, and how
much do distant comparisons help? We answer these questions in
turn for individual cuts, fixed groups and partial rankings.

\par\medskip
\begingroup\small
\noindent{\color{sea!55}\rule{\linewidth}{0.5pt}}\par\smallskip
\entryline{sec-1}{Support and perfect detection at unit width}
\entryline{sec-2}{Information in an order and its spacings}
\entryline{sec-3}{Reliability and exceptional clocks}
\entryline{sec-4}{The support transition under grouping}
\entryline{sec-5}{Optimal exponents at fixed width}
\entryline{sec-6}{Strict information gains from ranking}
\entryline{sec-7}{Sparse reports and a local question}
\entryline{sec-8}{Entropy of a marked interval}
\entryline{sec-end}{From local comparisons to testing rates}
\smallskip\noindent{\color{sea!55}\rule{\linewidth}{0.5pt}}\par\endgroup
\clearpage

\section{Support and perfect detection at unit width}\label{sec-1}

The observers share the same line of clocks under $P$. Under
$Q$ each receives a separate line with its correct law. The
distinction depends on how many sites are hidden in a cell.
At unit width we can sometimes exclude sharing altogether
(Theorem~\ref{unit:introtest}). With at least two layers in
each aligned group every pair of rankings is possible
(Theorem~\ref{groups:all}). The question changes from which
pairs are possible to which pairs are likely.

For the fixed-width rates start at Theorem~\ref{groups:rate}.
Section~\ref{sec-6} shows that one can strictly improve on two
trees even with a sparse report of ranks. We let the number
of groups grow at fixed width. The later limit of the rates
as width increases is compared with growing populations in
\cite[Corollary~3.2]{timing}. For an explicit width-two test see
\cite[Theorem~1.1]{prediction}. Its finite error bounds use
the frequency of successful predictions on the two arms.

\subsection{The two records}\label{unit-s1}

Let $n\ge2$, $N=n-1$ and $m=\lfloor N/2\rfloor$. For independent
$E_i\sim\Exp(1)$ set $y_i=\log E_i$. At slope $s\ge0$ (denoted $d$ in \cite{cuts}) rank
$y_i+is$ in increasing order, with the smaller index first at a tie.
This is the exponential race for Plackett--Luce weights $e^{-is}$.
Gap $j$ is \emph{clean} when every label through $j$ beats every
later label. Its signed threshold and its observed birth are
\begin{equation}\label{unit:births}
 b_j=\max_{a\le j<c}\frac{y_a-y_c}{c-a},\qquad
 B_j=\max(0,b_j)\quad(1\le j\le N).
\end{equation}
The folded birth at layer $j$ is
\begin{equation}\label{unit:fold}
 D_j=\max(B_j,B_{n-j})\qquad (1\le j\le m).
\end{equation}
The unpaired middle gap for even $n$ occurs only on the line.
We study these permanent boundaries. Individual cycles inside them
can split and merge.

For a list $z$ write $\calR(z)$ for its indices in increasing
order of value, ties first to the smaller index \emph{in that list}.
Write $\calT(z)$ for the binary tree rooted at the first index in
this order, with the two remaining intervals treated recursively.
Inorder is part of the observation. This minimum Cartesian tree
records the winner on every subinterval, including every adjacent
pair. It discards the order of splits in disjoint branches.
For the time records $A=B$ and $C=D$ at unit width.
We display the site letters $B,D$ here to allow for the
unpaired site at the seam. On the line and the fold we have
\[
 (T,R,B)=(\calT(B),\calR(B),B),\qquad
 (U,S,D)=(\calT(D),\calR(D),D).
\]
Each gap is visible individually. No cross-list comparison of times
is included in an order or a tree.

Let $P$ denote a common race and $Q$ the product of the two
actual marginal laws, using independent exponential samples.
A test reports sharing with probability $\varphi$ based on
the observed pair $({O_1},{O_2})$. Write
\[
 \alpha_n^{{O_1},{O_2}}(\epsilon)=
 \inf\{\E_Q\varphi:0\le\varphi\le1,\ \E_P\varphi\ge1-\epsilon\}.
\]
Thus size means the probability of a false report of sharing.
Throughout, logs are natural. The following four results describe
different error requirements.

\begin{theorem}[No misses from shapes]\label{unit:introtest}
When each record is given as a tree or an order, one can decide
in $O(n)$ time whether the pair has positive probability under $P$. On acceptance
one obtains priorities and the set of sites that must have been
clean at zero. For $n\ge253$, a weaker test using only $19$ triples
of adjacent directions has power one and size below $0.048$.
Using linearly many triples gives exponentially small size.
\end{theorem}

For a pair of records other than $(B,D)$, write
$\imath_n=\log(\mathrm d P_{{O_1},{O_2}}/\mathrm d Q_{{O_1},{O_2}})$ on
a shared draw. This likelihood exists since at least one record
is discrete. Its expectation is mutual information.

\begin{theorem}[Fixed miss probability]\label{unit:introinfo}
There are finite constants $d>0$, $i,j,h_f,h_o$ with
\[
 0<i<j<h_o,\qquad i<h_f,\qquad
 h_o=\lim\ent(T)/m,\quad h_f=\lim\ent(U)/m.
\]
Put $a_m=\log(m!)-dm$. For each entry $L$ in the table,
\[
 \E_P|\imath_n-L|=o(m),\qquad
 -\log\alpha_n^{{O_1},{O_2}}(\epsilon)=L+o(m)
 \quad(0<\epsilon<1\text{ fixed}).
\]
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Line $\backslash$ fold & Tree $U$ & Order $S$ & Times $D$\\
\midrule
Tree $T$   & $im$   & $jm$ & $jm$\\
Order $R$  & $h_fm$ & $a_m$ & $a_m+\kappa_{\rm sp} m$\\
Times $B$  & $h_fm$ & $a_m$ & see below\\
\bottomrule
\end{tabular}
\end{center}
The spacing constant $\kappa_{\rm sp}$ is universal for the iid comparison
in Section~\ref{unit:spacing}. With $\psi$ the digamma function,
\begin{equation}\label{unit:kappadef}
 \kappa_{\rm sp}=\frac12+
 \sum_{\ell\ge1}\frac{2(\psi(\ell)-\log\ell)}
                          {(\ell+1)(\ell+2)}
 \in(0.2192194181,0.2192194186).
\end{equation}
For two time records the exact answer for $0\le\epsilon\le1$ is
\[
 \alpha_n^{B,D}(\epsilon)=p_0\pos{p_0-\epsilon},\qquad
 p_0=(1+\ind_{\{n\ {\rm even}\}})/n!.
\]
\end{theorem}

The constants other than $\kappa_{\rm sp}$ are specified by stationary
entropy rates below. In particular $i\ge-\log(0.8515)/6$.
We do not order $j$ and $h_f$. The table concerns the optimal
test for two specified laws. The first theorem gives a directly
usable rule without computing any likelihood.

\begin{theorem}[Reliability]\label{unit:introrel}
For every entry of the table except two times,
$-\log\alpha_n^{{O_1},{O_2}}(0)=\Theta(m)$. For each of
$(R,S),(B,S),(R,D)$, and $0\le\epsilon_n\le1/2$,
\begin{equation}\label{unit:iff}
 \frac{-\log\alpha_n^{{O_1},{O_2}}(\epsilon_n)}{\log(m!)}
 \longrightarrow 1
 \quad\Longleftrightarrow\quad
 \log(1/\epsilon_n)=o(m),
\end{equation}
where $\log(1/0)=+\infty$. More precisely put
$t=\log(1/\epsilon)$, $u=\min(t,n)$. For $0\le\epsilon\le1/2$,
uniformly in these three experiments, there are absolute
constants $0<c_*<C_*$ such that
\begin{equation}\label{unit:loss}
 c_* u\log n-C_*n\ \le\
 \log(m!)+\log\alpha_n^{{O_1},{O_2}}(\epsilon)
 \ \le\ C_*(u\log n+n).
\end{equation}
For $t\ge C_*n$ the negative log size is already $\Theta(m)$.
\end{theorem}

The loss from the factorial benchmark is of order $t\log n$
when $n/\log n=o(t)$ and $t\le n$.
In particular for $\epsilon=e^{-a m}$ and small fixed $a>0$
the liminf and limsup of the ratio in \eqref{unit:iff} both lie
between $1-C_0a$ and $1-c_0a$ for absolute positive constants.
The linear remainder in \eqref{unit:loss} matters. Theorem~\ref{unit:introinfo}
resolves that scale for a fixed tolerance. Here is the range
of validity of that finer answer.

\begin{theorem}[Linear accuracy]\label{unit:accuracy}
Take a sequence of tolerances $0\le\epsilon_n\le1/2$ and write
$t_n=\log(1/\epsilon_n)$. For each of the three pairs
$(R,S),(B,S),(R,D)$ with its entry $L$ in the table,
\[
 -\log\alpha_n^{{O_1},{O_2}}(\epsilon_n)=L+o(m)
 \quad\Longleftrightarrow\quad t_n=o(n/\log n).
\]
For each of the five entries with a tree, the same estimate
holds whenever $t_n=o(n)$.
\end{theorem}

The two orders therefore have two different thresholds for
accuracy. A demand for fewer misses can already change the
answer by a linear amount while leaving its leading term intact.

\subsubsection*{Context}
The sparse observation problem in \cite{cuts} records the
first permanent cut over many sites in each gap. At unit width
the observers instead see every gap. We use no sparse-window approximation. The conditional comparison
methods of \cite{comparisons} can preserve the power of a chosen score.
Here the support itself gives an absolute size bound.

Cartesian trees and their range-minimum interpretation are
classical \cite{vui,rmq}. The positive part of our support test
is an instance of AND/OR precedence feasibility \cite{andor}.
We give the reduction and the completion rule for zero births.
The entropy of ordinal patterns has a substantial
literature \cite{bp,akk}. We retain the linear deficit from
$\log(m!)$, including joint observations with trees, and derive
the needed likelihood limits by blocking. The final testing
step is an information-spectrum argument \cite{han}.

\subsection{Joint support}\label{unit-s2}\label{unit:support}

\begin{lemma}[Birth coordinates, after \cite{cuts}]\label{unit:coordinates}
Modulo a common translation of $y$, \eqref{unit:births} gives
piecewise linear coordinates $b\in\R^N$. Almost surely their
entries are distinct. On a chamber with distinct entries and
unique witnesses $(a_j,c_j)$ let $w_j=c_j-a_j$. Relative to
Lebesgue measure in the $b$ coordinates the density is
\begin{equation}\label{unit:density}
 f(b)=\frac{(n-1)!\exp(\sum_i y_i)}
                 {(\sum_i e^{y_i})^n}\prod_j w_j
 \ \le\ \prod_j w_j .
\end{equation}
Every strict order with any prescribed initial set of negative
coordinates has positive probability.
\end{lemma}
\begin{proof}
Apply the signed inverse and the density following
\cite[Theorem~1.1, p.~4]{cuts} to the $N$ adjacent differences.
This also proves the nullity of the ties. The numerator in
\eqref{unit:density} divided by the denominator is at most
$(n-1)!/n^n$ by the arithmetic-geometric mean inequality.
Every strict order with the stated signs is a nonempty open
region in the signed coordinates. Its inverse image is open
and nonempty, hence has positive log-clock probability.
\end{proof}

\subsubsection*{Reading the observations backwards}
Make precedence graphs $G$ on ordinary sites and $F$ on folded
layers, directing edges from parent to child for a tree and
between consecutive entries for an order. A total order gives
the specified tree exactly when it respects these edges. Think
of a layer as a box containing the two sites $j,n-j$.

\begin{enumerate}
\item Start with all sites present and all boxes untouched.
Delete any site with all its $G$-children gone, subject to the
following condition. To touch a box for the first time, every
$F$-child box must already have been touched. The single unpaired
site has no box.
\item Continue until no deletion is possible. Denote the
remaining sites by $K$ and untouched boxes by $J$.
Accept exactly when every edge internal to $K$ in $G$ and
every edge internal to $J$ in $F$ runs from a smaller to a
larger index in that list.
\end{enumerate}

\begin{proposition}\label{unit:algorithm}
The rule decides positive probability under $P$ and $K$ is the
unique smallest possible zero set whenever the rule accepts.
Requiring strictly positive times throughout amounts to requiring
$K=\varnothing$. All versions take linear time and space.
\end{proposition}
\begin{proof}
A legal deletion stays legal as other sites disappear. Inducting
through any legal sequence shows that every terminal run deletes
all sites of that sequence. In particular $K,J$ are independent
of the choices.

With probability one, read the positive births in reverse.
The first encountered site in each box records its maximum.
This is a legal sequence. Thus $K$ is forced to zero, as is $J$,
which consists precisely of boxes wholly in $K$. The two sets
are closed towards their roots, by the deletion rules. Their
internal edges must therefore agree with the respective tie rules.

For sufficiency, assign decreasing positive integers to the deleted
sites in deletion order, and zero to $K$. Positive ordinary
precedences hold by construction, and positive folded ones by
the first touches. Closure and the final check handle every
other edge. Replace the zeros by distinct negative signed entries
before applying Lemma~\ref{unit:coordinates}. This also describes a
conversion of the witness into log clocks, with $O(n^2)$ arithmetic
sufficient by direct recursion.

For the decision, maintain counts of remaining children and of
untouched child boxes. Queue an eligible site whenever its count
falls to zero or its box is freed. Each edge updates at most
once. This is the usual linear feasibility algorithm for
AND/OR waiting conditions \cite{andor}. Here each child box
offers a choice of two sites. The forced-zero completion uses
the residual of that computation.
\end{proof}

\subsubsection*{A quick necessary test}
For any interval of layers, read the ordinary winner on its left
copy and on the reflected copy, converting the latter back to a
layer. If they agree, that layer must win on the fold. Indeed
it minimizes both entries, hence also their maximum. A tie in
maxima at a positive value is null. If two layers have zero
maxima, their physical tie preferences are opposite. An agreed
winner at zero has no rival with zero maximum.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \dx/\lab/\captext in {0/A/Impossible,6.55/B/Requires zero births}{
 \begin{scope}[xshift=\dx cm]
 \node[anchor=west] at (-.2,2.5){\panel{\lab\quad\captext}};
 \draw[deep!65] (.05,1.68)--(5.18,1.68);
 \draw[deep!40,densely dashed] (2.6,0.8)--(2.6,2.18);
 \foreach \i/\x in {1/.45,2/1.8,3/3.4,4/4.75}{
  \node[draw=deep,fill=white,circle,minimum size=6.2mm] at (\x,1.68){$\i$};
 }
 \draw[pine,line width=.95pt] (.45,1.35)--(.45,.68)--(4.75,.68)--(4.75,1.35);
 \draw[rust,line width=.95pt] (1.8,1.35)--(1.8,1.1)--(3.4,1.1)--(3.4,1.35);
 \node[fill=white,inner sep=.8pt,text=pine] at (2.6,.68){$D_1$};
 \node[fill=white,inner sep=.8pt,text=rust] at (2.6,1.1){$D_2$};
 \node at (2.6,.19){Fold requests $1$ before $2$};
 \end{scope}
}
\draw[-{Stealth},deep,line width=1pt] (4.98,2.12)--(.24,2.12);
\draw[-{Stealth},deep,line width=1pt] (6.79,2.12)--(11.53,2.12);
\end{tikzpicture}
\caption{The four gaps for five labels. Arrows run from earlier
to later. Both requests pass the common-winner test. Only the
second belongs to joint support.}\label{unit:obstruction}
\end{figure}

This condition can miss global obstructions
(Figure~\ref{unit:obstruction}). With ordinary order $4,3,2,1$,
the two physical winners disagree, but $B_1>B_2\ge B_3$,
so $D_1>D_2$. With order $1,2,3,4$, having layer 1 first
requires $B_4=B_3=0$, forcing all four to zero. The same
examples work as trees, since the chains specify the orders.

\begin{table}[ht]
\centering
\caption{Pairs of shapes, counted once each. The middle two
columns require agreement when the two physical winners agree.}
\label{unit:counts}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & All pairs & Adjacent & All intervals & Joint support & Positive only\\
\midrule
5 & 28 & 20 & 20 & 19 & 18\\
6 & 84 & 60 & 60 & 58 & 56\\
7 & 660 & 352 & 320 & 266 & 256\\
8 & 2,145 & 1,141 & 1,039 & 897 & 873\\
9 & 20,020 & 8,034 & 6,534 & 4,695 & 4,572\\
\bottomrule
\end{tabular}
\end{table}

Each marginal shape is possible. Prescribe a positive order on
the line or assign each desired maximum to one member of the
box and smaller distinct values to the others. Table~\ref{unit:counts}
comes from enumerating zero sets and all strict orders on their
complements. It gives no probability weights to the shapes.
The next subsection uses their actual laws.

\subsection{Fifty-seven directions}\label{unit-s3}\label{unit:finite}

A center $s$ compares gaps $s-1$ and $s$. Let $+$ mean that the
smaller gap wins and $-$ that the larger one wins. Use physical
order, also on the right. One triple consists of the directions on
the line at $s$ and $n+1-s$, and on the fold at $s$. A
\emph{contradiction} is $(+,-,-)$ or $(-,+,+)$. Under $P$ there
are none almost surely.

\begin{theorem}\label{unit:finitebound}
Use centers $s_i=4+6i$, $0\le i<g$, where $g\ge1$ and
$n\ge12g+25$. Let $C$ count contradictions. For $0\le z\le1$,
with $0^0=1$,
\begin{equation}\label{unit:pgf}
 \E_Q z^C
 \ \le\ (0.8661+0.17z)(0.8515+0.17z)^{g-1}.
\end{equation}
\end{theorem}

In particular, reporting sharing for $C=0$ at $g=19$ costs
at most $0.047962$ under independence. This proves
Theorem~\ref{unit:introtest} with Proposition~\ref{unit:algorithm}.
All we need from each tree is which way certain adjacent pairs
point. If the smaller position in an inorder tree has a right
child, it precedes its successor, and otherwise it follows it.

The same bound divided by $z^k$ for $z>0$ controls the rule
$C\le k$. It tolerates arbitrary changes to $k$ triples under
sharing. Its stated size assumes clean observations under
independence. If up to $k$ triples can also be changed there,
bound the unaltered event $C\le2k$ instead.
\begin{center}
\begin{tabular}{@{}rrccc@{}}
\toprule
$n$ & $g$ & $C=0$ & $C\le 1$ & $C\le 2$\\
\midrule
253 & 19 & $0.047962$ & $0.482$ & $1$\\
512 & 40 & $0.001640$ & $0.03514$ & $0.184$\\
1,024 & 83 & $0.00000164$ & $0.0000731$ & $0.000808$\\
\bottomrule
\end{tabular}
\end{center}
Here we use $z=\min(1,0.8661k/(0.17(g-k)))$ for $0<k<g$.
These sufficient bounds do not estimate the least sample size.

\subsubsection*{Keeping a losing cut local}
Use two independent bi-infinite rows of unit exponentials,
one per record. Restricting each to labels $1,\ldots,n$ gives
$Q$. At a center use the two physical locations in each row.
Each of the four neighborhoods starts with labels
$s-2,\ldots,s+3$ relative to its own center $s$. Call these
six labels the core. At step $r$ add $6r$ labels on each side of
the core. Different centers use disjoint cores. On the right arm
the neighborhood is not mirrored: it consists of the labels
$c-2-6r,\ldots,c+3+6r$ about $c=n+1-s$. Only the names of the two
layers are exchanged there.

Test at the finite increasing grid of ratios
\begin{equation}\label{unit:grid}
 \mathcal A=\{2^v h/32:0\le v\le12,\ 32\le h\le63,\
             2^v h/32\ge27/16\}\cup\{8192\},
\end{equation}
with integer $v,h$. Ratio $a$ means slope $\log a$.
On the line certify a direction if at some grid point the winning
cut is clean in the enlarged interval while the losing cut is still
dirty on the core. On the fold a layer is clean if both its
physical cuts are clean. Use the enlarged intervals for the
winner and only the cores for its rival. Each of the three
directions may use its own grid point. A winning cut stays
clean as the slope increases, so opposite directions cannot
both be certified.

Let $J_{i,r}$ say that a contradictory triple is certified in
this way at step $r$. The events decrease with $r$.
If a certificate persists through all steps, the triple in
the actual sample is contradictory. The failed comparisons
are already inside the sample, and the enlarged intervals
eventually contain it. Requiring more than is available at the
physical ends only weakens our probability bound.

\subsubsection*{A covering bound}
Write $p=Q(J_{i,0})$, $q=1-p$ and
$e_{i,r}=Q(J_{i,r-1}\setminus J_{i,r})$ for $r\ge1$. Then
\begin{equation}\label{unit:cover}
 \E_Q z^C\le\prod_{i=0}^{g-1}
 \left(q+pz+\sum_{r\ge1}e_{i,r}q^{-4r}\right).
\end{equation}
To prove it, put radius $r$ at $i$ if its certificate disappears
for the first time at step $r$. Visit those centers in decreasing
order of radius, breaking ties by index. Keep a center if its
integer interval $[i-r,i+r]$ misses all kept intervals.
Every discarded center is within $2r$ of some kept center of
radius $r$. Beyond these doubled intervals any core success
must persist.

For a fixed possible selection, first require only the stated
disappearances at the kept centers. Beyond the doubled intervals
weight a core failure by 1 and a core success by $z$. Ignore the
other triples. These factors are independent. In fact for
$|i-j|>r+t$ the distance between any physical centers of
$i,j$ is at least $6(r+t+1)$, enough for disjoint label sets
even across the fold. The radius-zero tests also meet this
condition. The product on a realization of the selection bounds
$z^C$ from above. Summing the expectations bounds the total,
without conditioning on which selection occurred. Each kept
radius removes at most $4r+1$ factors $q+pz$. Pay for the center
itself by replacing its factor by $e_{i,r}$ and for its neighbors
by at most $q^{-4r}$. Dropping the disjointness restriction in
this last sum gives \eqref{unit:cover}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.65cm,y=.62cm,font=\small]
\foreach \x in {0,...,18}{
 \fill[deep] (\x,0) circle (1.6pt);
 \node[below,scale=.8] at (\x,-.04){$\x$};
}
\foreach \x/\r in {4/2,12/1,16/1}{
 \draw[line width=5pt,pine!23] (\x-2*\r,.5)--(\x+2*\r,.5);
 \draw[thick,pine] (\x-2*\r,.33)--(\x-2*\r,.67) (\x+2*\r,.33)--(\x+2*\r,.67);
 \draw[line width=2.2pt,deep] (\x-\r,1.12)--(\x+\r,1.12);
 \draw[deep,thick] (\x-\r,.94)--(\x-\r,1.3) (\x+\r,.94)--(\x+\r,1.3);
 \node[deep,above] at (\x,1.16){$r=\r$};
}
\draw[rust,dashed,line width=1pt] (6,2.3)--(8,2.3);
\node[above,rust] at (7,2.3){discarded};
\draw[rust,-{Stealth}] (9,-1.25)--(9,-.59);
\node[below,rust] at (9,-1.2){core only};
\end{tikzpicture}
\caption{Selecting first disappearances. The radius-one interval
at 7 meets the kept interval at 4. Its center is covered by the
longer pale bar. Outside all pale bars a successful core certifies
a true contradiction. Bars refer to the infinite array of indices.}
\label{unit:coverfig}
\end{figure}

\subsubsection*{Probabilities on one neighborhood}
The constants in \eqref{unit:pgf} have the following finite form.
Use relative labels $-A,\ldots,B'$ around the center 0, with
$A\ge2$, $B'\ge3$ possibly infinite on the right. Write $C(a)$
for cleanliness immediately \emph{before} 0 and $D(a)$ for
cleanliness immediately \emph{after} 0, temporarily using $D(a)$
for an event. Subscript 0 denotes the core. Put
\[
 \gamma_a(j)=\sum_{h=1}^j a^{-h},\quad
 G=\gamma_a(B'),\quad L_a=\max_{1\le h\le A}a^{-h}E_{-h}.
\]
The right minimum $\min_{1\le h\le B'} a^h E_h$ has rate $G$.
For $u>0$ the transform of $L_a$ is
\[
 \Phi_a(u)=\E e^{-u L_a}
  =\sum_{V\subseteq[A]}(-1)^{|V|}
       \frac{u}{u+\sum_{h\in V}a^h},
 \qquad \Phi_a(\infty)=0.
\]
Indeed integrate $u e^{-u y}\prod_h(1-e^{-a^h y})$.
Conditioning also on $E_0$ gives
\[
 c(a)=\PP(C(a))=\Phi_a(1+G),\qquad
 d(a)=\PP(D(a))=\Phi_a(G)-G c(a)/(1+G).
\]

For $a\le b$ let $x(a,b)=\PP(C(a),D_0(b))$ and
$y(a,b)=\PP(D(a),C_0(b))$. Write $v=b/a$. Then
\begin{align}
 x(a,b)
 &=\sum_{\ell=0}^3
   \frac{\Phi_a(z_\ell)-\Phi_a(z_{\ell+1})}{1+\gamma_b(\ell)},
 \quad z_\ell=v^\ell(1+\gamma_b(\ell))+G-\gamma_a(\ell)
 \quad(0\le\ell\le3),\quad z_4=\infty, \label{unit:plusint}\\
 y(a,b)
 &=G\sum_{\ell=0}^2\sum_{V\subseteq[A]}
 \frac{(-1)^{|V|}}{Q_\ell}
 \left(\frac1{P_\ell+Q_\ell v^\ell}
 -\frac{\ind_{\{\ell<2\}}}{P_\ell+Q_\ell v^{\ell+1}}\right),\label{unit:minusint}\\
 P_\ell&=1+\sum_{h\in V,\ h\le\ell} b^h,\qquad
 Q_\ell=G+\sum_{h\in V,\ h>\ell}a^h .\nonumber
\end{align}
For \eqref{unit:plusint}, condition on $L_a=u$. Need $E_0=t\ge u$,
and right marks above $u a^{-h}$, also above $t b^{-h}$ for
$h\le3$. The left-side condition for $D_0(b)$ follows from
$t\ge u$. Split the integral in $t/u$ at $v,v^2,v^3$.
On the $\ell$th piece the first $\ell$ extra bounds dominate.
The lower endpoint gives $z_\ell$, and at the shared endpoint
the two expressions for the exponent agree.
For \eqref{unit:minusint} condition instead on the right minimum
$u\ge t$. The core right marks already suffice for $C_0(b)$.
On $v^\ell\le u/t<v^{\ell+1}$, with the last piece extending
to infinity, the upper constraints on $E_{-h}$ are $t b^h$
for $h\le\ell$ and $u a^h$ otherwise. Expand the product and
integrate $G e^{-P_\ell t-Q_\ell u}$. Both formulas include
$a=b$ by allowing empty pieces.

For a marginal $c$ and a joint function $x$, define
\[
 W(c,x)=c(a_{\rm last})-\sum_{a\in\mathcal A}x(a,a)
       +\sum_{a,b\ {\rm consecutive}}x(a,b)
\]
with the consecutive pairs increasing. This counts first
cleanliness of the winner while its rival is still dirty.
Indeed, at a grid point $b$ take the event of cleanliness
with a dirty rival and subtract the part already clean at
the preceding $a$ with that rival dirty at $b$.
The two ordinary direction probabilities and either folded
direction probability are therefore
\begin{equation}\label{unit:onearm}
 l=W(c,x),\qquad r=W(d,y),\qquad u=W(cd,xy).
\end{equation}
Products in the last expression are pointwise, since a given
layer uses opposite physical choices. With all four neighborhoods
disjoint in their respective samples, the contradiction
probability is $2lru$.

\subsubsection*{Bounding the sum}
Put $b_*=27/16$. For a neighborhood with $A$ left and $B'$
right labels, enlarging it can turn a clean cut dirty only if
some new label replaces the old maximum on the left of the
cut or the old minimum on the right. If this happens at any
grid point it has already happened at $b_*$, since the new
label lies farther out. A right outsider beating the inner
minimum at this ratio has probability at most $b_*^{-B'}$
by the exponential race, even excluding the center.
For a left outsider $h>A$ to beat the maximum, it must beat
the $s$ nearest left marks, $1\le s\le A$. Conditional on its
unscaled value $t$, the chance is at most
$\prod_{j=1}^s t b_*^{j-h}$. Thus the total left risk is at most
\begin{equation}\label{unit:far}
 L(A,s)=\frac{s!\,b_*^{s(s+1)/2-s(A+1)}}{1-b_*^{-s}} .
\end{equation}
These bounds work for both cuts at once. We ignored the center
on each side.

Let $h=2$ for the last center and $h=3$ for the others.
The reflected center distance is at least $6+12h$, so the
four neighborhoods are independent through step $h$.
The following are outward bounds from \eqref{unit:onearm}.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Quantity & $A$ & $B'$ & Bound\\
\midrule
Core $p$ &2&3& $(0.16954939655,0.16954939656)$\\
Step 1, $p_1$ &8&9& $<0.16055378213$\\
Step 2, upper bound $p_2$ &9&15& $<0.16042395526$\\
Through step $h$, lower bound $p_*$ &9&$\infty$& $>0.16041870159$\\
\bottomrule
\end{tabular}
\end{center}
For the third row we shortened the left side of the winner.
In the last row extend each physical neighborhood independently
to infinity. Subtract $\eta=\min_{1\le s\le9}L(9,s)$ from
$l,r$ in \eqref{unit:onearm} and $2\eta$ from $u$ before multiplying.
All three lower bounds are positive. The extension here is
only for a bound on the first $h$ steps with independent arms.

For $r>h$ a disappearance requires at least one of the four
changes of extrema beyond step $r-1$. With $s=2$ in \eqref{unit:far},
\[
 e_{i,h+1}\le E_h=4\big\{b_*^{-3-6h}+L(2+6h,2)\big\},
 \qquad E_{h+1}\le b_*^{-6} E_h.
\]
No independence between the arms at these larger steps is needed.
Telescoping the positive increments of $q^{-4r}$ bounds
the $i$th factor in \eqref{unit:cover} at $z=0$ by
\begin{align}
 q&+(p-p_*)q^{-4}+(p_1-p_*)(q^{-8}-q^{-4}) \nonumber\\
 &+\ind_{\{h=3\}}(p_2-p_*)(q^{-12}-q^{-8})
       +\frac{E_h q^{-4h-4}}{1-q^{-4}b_*^{-6}} .
 \label{unit:arith}
\end{align}
For example, the weight increment at the second step pays for
losses from step 2 through step $h$, whose sum is at most
$p_1-p_*$. The denominator in \eqref{unit:arith} is positive.
Substitution gives upper bounds $0.8661$ and $0.8515$ for
$h=2,3$ respectively. Since $p<0.17$, this proves
Theorem~\ref{unit:finitebound}.

\paragraph{Arithmetic details.}
There are 395 grid points. For the table, sum
the rational terms for $\Phi$ and \eqref{unit:minusint} after
rounding each \emph{signed} summand down in units $10^{-19}$.
Add one unit per summand for the upper end. Use interval endpoints
in the intervening linear formulas, round out again after
$c,d,x(a,a),y(a,a),x(a,b),y(a,b)$, and use exact endpoint
arithmetic in \eqref{unit:onearm} and \eqref{unit:arith}. The last row
uses $\eta<0.000001033$. The factors before display rounding
are below $0.866017$ and $0.851441$. Even after rounding up,
$0.8661(0.8515)^{18}<0.047962<0.048$.
The supplementary \texttt{certificate.py} checks both bounds
and all nine entries of the tolerance table.
The grid is part of a proof using unobserved clocks. At test
time one just compares directions.

\FloatBarrier
\section{Information in an order and its spacings}\label{sec-2}

A support test answers a question about possibility.
Allowing a small chance of a miss changes the relevant
quantity to a typical log likelihood. To evaluate it,
we compare the line with two stationary arms and keep
track of the information discarded at their ends.

\subsection{A stationary pair of lines}\label{unit-s4}\label{unit:stationary}

The finite test quantifies one source of information. To count
all the information it helps to work from both ends of the
sample towards its middle. Let $(x_a)_{a\in\mathbb Z}$ and
$(z_a)_{a\in\mathbb Z}$ be independent arrays with the law of
the log clocks. Set
\begin{equation}\label{unit:xy}
 X_k=\sup_{a\le k<b}\frac{x_a-x_b}{b-a},\qquad
 Y_k=\sup_{a\le k<b}\frac{z_b-z_a}{b-a},\qquad
 Z_k=\max(X_k,Y_k).
\end{equation}
The sign in $Y$ accounts for reading the right half backwards.
For $1\le k\le M$ define the following records.
\begin{itemize}
\item $O_M$ is the pair of trees of $X$ and $Y$ separately,
and $F_M$ the tree of $Z$.
\item $L_M$ is the single total order of the $2M$ labeled
entries of $(X,Y)$, and $S_M$ the order of $Z$.
\item $Z^M$ is the vector of actual maxima.
\end{itemize}
We use $M$ for a stationary block length, reserving $m$ for the
number of folded cuts in the original sample.

\begin{lemma}[Locality]\label{unit:loc}
The suprema in \eqref{unit:xy} are attained, positive and finite
almost surely. The one-point law $\mu$ of $X$ and $Y$ has no
atoms and there are no ties in either list of ranks. The joint
process is a factor of an iid shift and is mixing. At a gap
with $r$ labels on either side, restricting the maximum to
those labels costs probability at most $C e^{-c\sqrt r}$,
in either a longer finite or an infinite line.
\end{lemma}
\begin{proof}
There are $\lfloor\sqrt r\rfloor$ disjoint crossing pairs of
length at most $2\sqrt r$ on the two sides. Each exceeds slope
$1/\sqrt r$ with probability at least $1/(1+e^2)$, by the
exponential race. A witness from outside with that slope costs
at most $\sum_{\ell\ge r}\ell e^{-\ell/\sqrt r}$. Both errors
have the stated bound after increasing the constant. This
also shows that the infinite maximum stabilizes almost surely.
For any finite collection apply the finite no-ties conclusion
on the countable possible finite windows. The factor assertion
follows from the formulas.
\end{proof}

\subsubsection*{The price of the edge and seam}
Couple the left clocks to $x_a$ and the right clocks in reversed
order to $z_a$, splitting the labels at $\lfloor n/2\rfloor$.
Remove $r=\lceil\log^4 n\rceil$ layers at either end of the
fold. On the remaining $M=m-2r$ layers the two priority arrays
agree exactly with the stationary ones, with failure probability
smaller than any inverse power of $n$ for large $n$.
This follows by applying Lemma~\ref{unit:loc} with radius
$\lfloor r/2\rfloor$ before and after coupling. We will use
this assertion only as $n$ tends to infinity.

For coupled discrete variables write
$\Delta(A,A')=\ent(A\mid A')+\ent(A'\mid A)$, where $\ent$
is Shannon entropy in nats. An order is recovered from a
restriction by inserting $O(r)$ entries at cost $O(r\log n)$.
On the failure event allow the full $O(n\log n)$ description,
plus one bit for the flag. In particular
\begin{equation}\label{unit:seam}
 \Delta(R,L_M)+\Delta(S,S_M)+\Delta(U,F_M)
             +\Delta(T,O_M)=o(m).
\end{equation}
Here are details for the trees. Restriction to an interval
uses its subinterval minima. Inserting one new endpoint into a
tree only requires its position on the neighboring spine.
Joining two such trees across the seam requires the interleaving
of the facing spines, hence at most the sum of their lengths
in bits plus logarithmic overhead. Indeed the next root is
the earlier of the two current roots and its far subtree stays
intact. Reversal reflects a tree on the interior where there
are no ties. One can add the missing boundary entries on each
side in physical order, including a possible seam gap, before
joining. Each insertion increases either spine length by at
most one. Expected spine lengths on a stationary block are
$o(M)$, since a left or right record at distance $k$ from an
end has probability tending to zero. By stationarity this
probability decreases to the probability of being least on a
half-line, which is zero by ergodicity and the continuous
marginal. These observations prove \eqref{unit:seam}.

For later use, if $\ell(A\mid C)=-\log P(A\mid C)$ evaluated
at the draw, then
\begin{equation}\label{unit:l1ent}
 \E|\ell(A\mid C)-\ell(A'\mid C)|\le\Delta(A,A').
\end{equation}
Expand the joint conditional surprise two ways and bound by the
two remaining nonnegative terms. This also works for a real
conditioning variable. If two pairs agree except on an event
of probability $\eta$, and the discrete first coordinate has
at most $K$ possible values, their conditional surprises differ
in $L^1$ by at most $4H_2(\eta)+2\eta\log K$,
where $H_2$ is binary entropy. Indeed adding the agreement flag
to either conditioning costs at most $2H_2(\eta)$ in $L^1$ by
the chain rule. On agreement the conditional laws then coincide.

\subsubsection{A bound on the loss from uniform orders}\label{unit:densitycost}
Let $\rho$ be the law of iid signed Laplace coordinates with density
$e^{-|x|}/2$ per coordinate. By \eqref{unit:density},
\begin{equation}\label{unit:cost}
 \KL(\mathcal L(b)\Vert\rho)\le
       \sum_{k=1}^N\E(\log w_k+\log 2+|b_k|)=O(n).
\end{equation}
The positive tail at level $u\ge1$ is at most
$\sum_{\ell\ge1}\ell e^{-\ell u}$ and the negative part is
bounded by that of the adjacent difference. At distance at
least $\sqrt n$ from the ends, $\PP(w_k>2r)$ is bounded by
Lemma~\ref{unit:loc} for $r\le\sqrt n$. Sum this bound up to
$\lfloor\sqrt n\rfloor$ and pay at most $\log n$ on the
remaining tail. The $O(\sqrt n)$ end sites cost $O(\log n)$
each.

Under $\rho$ the order on any fixed subset is uniform, as
is the order of the maxima of disjoint pairs. Relative entropy
decreases under these maps. Taking the two interiors above
before clamping changes either order only on the negligible
failure event. It follows that
\begin{equation}\label{unit:defbounds}
 \log((2M)!)-\ent(L_M)=O(M),\qquad
 \log(M!)-\ent(S_M)=O(M).
\end{equation}
For arbitrary large $M$ one may just use $n=4M+4$ and take $M$
consecutive layers in the middle of the fold.

\subsubsection*{How much of the zero block matters?}
The full ordinary times determine both folded orders and shapes.
Even just $R$ almost does. Order the boxes by the later of their
two entries in $R$. This gives $S$ up to reordering the initial
boxes at zero, in increasing layer order. If fewer than two
boxes are at zero, no change is needed. For $1\le a<b\le m$,
the probability of $D_a=D_b=0$ is
\[
 \frac{[a!(b-a)!]^2(n-2b)!}{n!}
\]
by uniformity of the ranking of labels at slope zero.
The sum is $O(n^{-4})$. For fixed $b<8$ use the displayed
formula, and for $b\ge8$ use just the clean cut at $b$,
of probability $\binom nb^{-1}\le\binom n8^{-1}$.
Sending an error flag and, on error, the zero count proves
\begin{equation}\label{unit:clamp}
 \ent(U\mid R)\le\ent(S\mid R)=O(n^{-4}\log n).
\end{equation}
The left tie convention on the two lists matters for exact support
even though the order correction is so rare.

\subsection{Likelihoods of stationary blocks}\label{unit-s5}\label{unit:entropy}

We give the blocking argument to specify the constants, including
those that need the temporal order of disjoint branches.

\subsubsection*{Tree codes}
Scan priorities from left to right, keeping the increasing stack
of suffix minima. Before pushing each priority remove all larger
entries. The counts removed at successive pushes encode exactly
the tree. Indeed, the stack is the right spine and a new node
takes the last removed subtree as its left child. Conversely
the tree gives the stack for every prefix and the spine
lengths give the counts.

Extend the past to infinity. The count $V_k$ at a fixed site
is the increasing limit of the counts over longer pasts.
Adding earlier entries can only put entries below the old
stack. Its mean is at most one, since the finite counts have
sum at most $M$ and their means are successive terms of this
nondecreasing sequence of expectations. In a block of length
$M$, the expected total difference from the infinite counts
is $o(M)$ by Ces\`aro convergence. This nonnegative integer
difference vector has entropy $o(M)$, since at mean $a$ the
geometric entropy bound is $(1+a)\log(1+a)-a\log a$, concave
and continuous at zero. Thus the tree and its stationary
count word have $\Delta=o(M)$. We can do this jointly for
any of $X,Y,Z$.

\subsubsection*{A block lemma}
Let $V$ collect any of these stationary count processes,
possibly none. Alongside $V^M$ optionally observe an order
$\Pi_M$ of one or two entries per site, or the full entries,
with a common nonatomic one-point law. In the order case
use a uniform permutation reference, and in the full case
the product of the one-point laws. Multiply the reference by
counting measure on the $V$ words. Let $A_M$ be the log density
of the observation against that measure. For example for one
order with one entry per site,
\[
 A_M=\log(M!)+\log P(V^M,\Pi_M).
\]
The expectation can be negative when there are marks.

\begin{lemma}\label{unit:block}
If the densities exist, $\E|A_M|<\infty$ for fixed $M$, and
$\sup_M \E A_M/M<\infty$, then
\[
 A_M/M\ \longrightarrow\ \sup_{k\ge1}\E A_k/k
 \quad\text{in }L^1.
\]
\end{lemma}
\begin{proof}
Relative orders within disjoint blocks are independent and uniform
under the uniform reference. Thus multiplying the shorter-block
densities, each read from its restriction of the observation,
gives a probability density against the long reference. The
same statement holds for full values and for marks. The log ratio
between the true density and this product has nonnegative mean
and probability at most $e^{-s}$ to be below $-s$, $s>0$.
In particular the means of $A_M$ are superadditive.

Fix a length $k$. The average of the log densities on successive
disjoint blocks of this length converges to its expectation
in $L^1$, by ergodicity of the $k$-step shift and truncation.
A final shorter piece has bounded first moment for fixed $k$.
The negative deviation of $A_M/M$ below $\E A_k/k$ therefore
tends to zero in mean. Take the supremum by approximation and
use convergence of the means to obtain both sides.
\end{proof}

We use the following observation repeatedly. If adding information
increases a mean log likelihood by $o(M)$ and the smaller statistic
is a restriction with its induced reference, the log likelihoods
differ in $L^1$ by $o(M)$. The difference is a conditional
log likelihood with negative part of mean at most one, by the
same density-ratio argument.

\subsubsection*{Ranks recover the relative entropy rate}
Let $W$ stand for $(X,Y)$ with two entries per site, or $Z$
with one. Write $\nu$ for the product of the one-point laws
at a site. In these two cases this is the actual site law.
Write $k_0=2$ or 1, and $\Pi_M$ for the corresponding pooled
order $L_M$ or $S_M$.

\begin{lemma}\label{unit:rankrate}
For either process the two limits are finite and equal,
\[
 \lim_M \frac{\KL(P_{W^M}\Vert\nu^M)}M
  =\lim_M\frac{\log((k_0M)!)-\ent(\Pi_M)}M.
\]
The corresponding log likelihoods differ by $o(M)$ in $L^1$.
After a uniform permutation of sites, keeping pairs intact,
the resulting law obeys $\KL(\bar P_M\Vert\nu^M)=o(M)$.
\end{lemma}
\begin{proof}
Partition each entry into $b$ equiprobable bins, with $b$ a
fixed power of two. The pooled order and the bin totals recover
the bin word. Conversely, given the word and its totals $n_j$,
there are at most $\prod_j n_j!$ refinements to an order.
Since $n_j/(k_0M)\to1/b$ by ergodicity, Stirling's estimate gives
\[
 \log((k_0M)!)-\ent(\Pi_M)
 \ \ge\ k_0M\log b-\ent(\text{bin word})-o(M).
\]
The right side before the error is the bin divergence. It is
superadditive in $M$, as are the continuous divergence and the
order deficit. For a fixed block the continuous divergence is
the supremum over these refining bin partitions, by the partition
formula for relative entropy. The quantiles generate the
coordinate sigma field modulo null sets. Interchanging the two
suprema, over bins and fixed block lengths, proves the desired
inequality of rates. The reverse is data processing.
Equation~\eqref{unit:defbounds} makes the rates finite, in particular
giving absolute continuity on every fixed block. The assertion
on log likelihoods follows by restriction.

For randomly permuted sites the divergence on a fixed bin
partition is just the divergence of its histogram from a
multinomial histogram. This is $o(M)$, by Stirling's estimate
and convergence of the site frequencies to the product bin
probabilities. For the extra information beyond the bins, the
conditional divergence cannot increase on mixing the site
permutations. This follows by revealing the permutation also
under the reference, then dropping it. Thus the extra cost is
at most the original continuous divergence minus the original
bin divergence. Divide by $M$ and refine.
\end{proof}

With $V$ a stationary tree code, one has also
\begin{equation}\label{unit:markrates}
 \lim_M M^{-1}\ent(V^M\mid S_M)
   =\lim_M M^{-1}\ent(V^M\mid Z^M).
\end{equation}
Indeed these conditional entropies are subadditive, since the
smaller orders can be read from the larger. For any fixed
binning of $Z$ the cost beyond the ranks of reconstructing
the bin word is at most $b\log(M+1)$ by sending its totals.
The conditional rate given ranks is therefore at most the
one given that binning. Take the infimum over block sizes and
binnings, using convergence of conditional entropy on a fixed
block with finite mark entropy. The other inequality is immediate.
Equivalently the gain in mutual information from $S_M$ to $Z^M$
for this code is $o(M)$.

\subsubsection*{The constants}
Define
\begin{align}
 h_o&=\lim_M\ent(O_M)/M,& h_f&=\lim_M\ent(F_M)/M,\nonumber\\
 i&=\lim_M\mi(O_M;F_M)/M,& j&=\lim_M\mi(O_M;S_M)/M,\label{unit:const}\\
 d&=\lim_M\{\log(M!)-\ent(S_M)\}/M.&&\nonumber
\end{align}
All limits exist by the tree codes and Lemmas~\ref{unit:block}
and \ref{unit:rankrate}. In applying the block lemma, adding codes
subtracts their conditional entropy from the mean and preserves
integrability. The geometric bound above controls the countable
marks. By \eqref{unit:l1ent} the finite tree codes give the same
limits also in $L^1$ for log probabilities. Taking joint minus
marginal log probabilities gives the mutual information limits
in $L^1$ for the corresponding information densities.
Equation~\eqref{unit:markrates} gives the same $j$ with $Z^M$ in
place of $S_M$. By \eqref{unit:seam}, the constants for discrete
records transfer to the sample, since $r\log n=o(m)$.
By \eqref{unit:clamp} the columns $U,S$ for the ordinary order
cost only their marginal surprises up to $o(1)$ in $L^1$.
They are exactly those surprises for the ordinary times.

For positivity of $d$, if it vanished all folded orders would
be uniform, by superadditivity. This would make the stationary
$Z$ process iid. Indeed the rank fractions of any fixed finite
set converge to their marginal cdf values by ergodicity and
continuity, whereas under uniform orders their joint limit is
independent uniform. To see the contradiction, take ratio $2$
in the infinite line. The chance $c$ that one gap is clean
is strictly below $1/2$. In the notation of Section~\ref{unit:finite},
$G=1$ and $\E e^{-2L_2}<\E e^{-E_{-1}}=1/2$.
The chance that two neighboring gaps are both clean is $c/2$
by the diagonal formula for $x$, taking both neighborhoods to
infinity. Thus neighboring folded gaps have joint probability
$(c/2)^2>c^4$ of being clean. Finally the event of no
contradictions has $P$-probability one. Data processing in
\eqref{unit:pgf}, with $g\sim m/6$, gives the stated lower bound on $i$.

\subsection{Strict information losses}\label{unit-s6}\label{unit:strict}

This subsection proves the strict inequalities in \eqref{unit:const}.
Two ordinary trees do not determine the folded tree, and the
entire folded order leaves uncertainty about the ordinary trees.
The more delicate point is that the folded order is strictly
better than the folded tree for learning the ordinary trees.

\subsubsection*{Two switches}
Use the stationary notation in \eqref{unit:xy} and indices $0,1,2$.
Take small open intervals about the following triples of log
clocks. In each row change only the middle $x$ value.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & $x$ & $z$\\
\midrule
Change the folded shape & $(6,4,0)$ or $(6,5,0)$ & $(0,4.5,5.5)$\\
Change the ordinary shape & $(6,2,0)$ or $(6,4,0)$ & $(0,6,14)$\\
\bottomrule
\end{tabular}
\end{center}
Require strict separation from the outside on both sides at
slope $1/2$, simultaneously for both choices. For the second
array read the positions in reverse. This event on the remaining
clocks has positive probability. Only finitely many constraints
are close, and the two infinite tail failure sums converge.
The separation persists for all larger slopes. At smaller
nonnegative slopes the varying score lies between the other two
scores and cannot alter an exterior cut. The two boundary
priorities are at most $1/2$ in each array.

In row one $(X_0,X_1)$ changes from $(3,4)$ to $(3,5)$ at the
displayed values, with $(Y_0,Y_1)=(4.5,2.75)$. The ordinary
tree pair stays fixed while the folded winner changes. In
row two $(X_0,X_1)$ changes from $(4,3)$ to $(3,4)$, below
$(Y_0,Y_1)=(7,8)$ in both cases, so the folded values stay
fixed. The strict comparisons persist on small boxes. The low
boundaries ensure that comparisons with arbitrarily distant
vertices cannot reveal the first switch in the ordinary trees.

Take linearly many disjoint triples. For each changed bit condition
on the record being held fixed and the earlier such bits. For
a lower bound on its conditional entropy further reveal all
clocks except the one middle value, and whether this value lies
in the union of its two intervals. On the stated positive
probability event the two choices retain their two fixed positive
relative probabilities, since the revealed record and other bits
are then constant over the union. The chain rule proves
$h_f-i>0$ and $h_o-j>0$.

\subsubsection*{A rank distinguishes two shapes of the underlying line}
We show $j>i$ by a local calculation. The constants here favor
simple strict inequalities over a useful size of the gap.
Use a large fixed $t$. The bit $W$ can be read from the
ordinary trees and the flag $V$ from the folded heights,
\begin{equation}\label{unit:bits}
 W=\ind_{\{Y_{-1}>Y_0\}},\qquad
 V=\ind_{\{Z_0>t,\ Z_{-1}<0.011t\}}.
\end{equation}
If both occur then $X_0>t$ and $X_{-1}<0.011t$. The witness
of $X_0$ must start at $0$. If it ends at $b\ge1$ and
$x_0\le0.01t$, comparison across $-1$ with that same endpoint
forces
\[
 x_{-k}<x_b+0.011t(b+k)
       \le[-0.99+0.011(k+1)]t\qquad(1\le k\le50).
\]
As $\PP(x<-a)\le e^{-a}$, this gives
\begin{equation}\label{unit:joint}
 \PP(W=V=1)\le e^{-34.925t}+\exp(-e^{0.01t}).
\end{equation}

We next exhibit a common component of the two laws of the
\emph{folded tree}, one with $W=1$, one with $V=1$. The
heights specified in the following display are multiples of $t$.
In both configurations take $x_{-1}=z_2=-4.005t$.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
 & Additional nonzero multiples & Total absolute cost\\
\midrule
Flag & $x_0=-0.02t,\quad z_0=-1.05t$ & $9.08t$\\
Bit & $x_1=-0.50t,\quad z_1=-0.70t$ & $20.49t$\\
 & $x_{-k}=(-0.50+0.01(k+1))t,\quad 2\le k\le48$ & \\
\bottomrule
\end{tabular}
\end{center}
Take intervals of radius $10^{-5}$ in \emph{unscaled} units
around these values. On the remaining positions through distance
$421$ use the same radius around zero except for $z_{-1}$
near $-1$ and $x_2,z_{-49}$ near $0.01$, also unscaled.
Outside this range impose the common bounds
$|x_k|,|z_k|\le10^{-4}(1+|k|)$. The probability of each
configuration is bounded below by a positive constant times
the exponential of minus its cost. This follows from the
log-clock density $e^{u-e^u}$ and summable tail failures.

Here is a verification of the component. Couple all common
coordinates identically under the two box conditions. The
remaining coordinates can vary freely within their intervals.
For $|k|\le410$, the leading values of $Z_k/t$ up to $O(1/t)$
are as follows, with $A=4.005$.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Index & Flag & Bit\\
\midrule
$-k,\ 2\le k\le410$ & $A/(k-1)$ &
$\{A-\max(0,0.50-0.01(k+1))\}/(k-1)$\\
$-1$ & $0.01$ & $0.01$\\
$0$ & $1.05$ & $0.50$\\
$1$ & $0.35$ & $0.35$\\
$k,\ 2\le k\le410$ & $A/(k-1)$ & $A/(k-1)$\\
\bottomrule
\end{tabular}
\end{center}
Indeed the negative branch ends at the deep $x_{-1}$.
For a start at $-k$ the indicated ratio decreases with $k$.
In the bit configuration any internal drop along the short
linear segment has slope at most $0.01$. The positive branch
starts at the deep $z_2$ in the formula for $Y$. At $-1$
use $x_{-2},x_0$ in the flag case and the segment through
$x_1$ in the bit case. At $1$ use $z_0,z_3$ or $z_1,z_3$.
The exterior bounds contribute uniformly bounded errors to
slopes on this finite region. The first configuration has $V=1$.
In the second $z_0-z_{-1}$ is close to one, whereas $Y_0<1/2$.
For the latter comparison the two low marks at $1,2$ leave
the first possible high endpoint at $3$, and starts to the left
of $-1$ contribute only small slopes. Thus $W=1$.

Two details are important for equality of the observed tree.
\begin{enumerate}
\item The priorities themselves are identical for $k\le-50$
and $k\ge2$. On the far left the varying $x$ endpoints
between $-49$ and $-1$ lie strictly above the chord of those
two fixed endpoints. Their slopes from any earlier start
are bounded by the larger endpoint slope. Later varied
endpoints are shielded by $x_{-1}$. The varied $z$ values
as right endpoints are shielded by the higher $z_{-49}$.
On the right use the higher $x_2$ and the lower $z_2$.
Only positive slopes need be considered.
\item The changing part of the negative branch $-49,\ldots,-2$
is strictly increasing with a lower value on either side.
Position zero is a leaf, higher than its two neighbors.
For the remaining comparisons involving $-1$ and $1$, the
values $0.01$ and $0.35$ do not equal $A/k$ for any positive
integer $k$. The two positions at distance 410 are below
$0.01$ in the table. Thus every interval minimum agrees,
also for intervals reaching beyond the displayed range.
In particular, a tie between the two exterior branches in
the leading table is immaterial since those comparisons
either meet a lower separator or use identical values.
\end{enumerate}

Translate this construction to centers at least 500 sites
apart in the block. At a given center let $\mathcal G$ consist
of $F_M$ and the flags at preceding centers. The coupling
keeps all of $\mathcal G$ fixed. If $\nu$ is the common
conditional law on $\mathcal G$ in the two boxes and $\lambda$
its unconditional law, the conditional probabilities of
$W=1$ and $V=1$ given $\mathcal G$ are at least the respective
box probabilities times $\mathrm d\nu/\mathrm d\lambda$. Hence
\[
 \E\big[\PP(W=1\mid\mathcal G)\PP(V=1\mid\mathcal G)\big]
       \ge c e^{-29.57t},
\]
by Cauchy--Schwarz. For a sufficiently large fixed $t$ this
strictly exceeds \eqref{unit:joint}, uniformly in the block and
center. Conditional Pinsker and Jensen now give
$\mi(W;V\mid\mathcal G)\ge c_t>0$.

By the chain rule the flag vector carries at least a positive
constant times $M$ in additional information about $O_M$
given $F_M$. Sending ranks instead of heights loses $o(M)$
for this vector. One need only supply the two counts below
the fixed thresholds in \eqref{unit:bits}, at cost $2\log(M+1)$.
Since $F_M$ is a function of $S_M$, this proves $j>i$.

\subsection{The value of the spacings}\label{unit-s7}\label{unit:spacing}

Suppose now the ordinary order is known. It locates each
maximum among all the entries. Actual folded values can reveal
how many other entries lie between successive maxima. This
produces the extra constant in Theorem~\ref{unit:introinfo}.

\subsubsection*{An iid calculation}
First use the reference probability $P_*$ of $2M$ iid
entries of law $\mu$, and transform all entries by their
common cdf. This is lossless almost surely. Among the $2M$
positions of the order mark the later member of each pair.
Write $v_1<\cdots<v_M$ for the marked values in increasing
order, $v_0=0$, $\Delta_i=v_i-v_{i-1}$, and $K_i$ for the
number of unmarked entries since the preceding mark, counting
from the start for the first. In particular $\sum_i K_i=M$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=11.6cm,y=1cm,font=\small]
\draw[deep!45] (0,0)--(1,0);
\foreach \x/\y/\id in {.045/.36/a,.143/.85/b,.22/.36/a,.46/.39/c,.54/1.06/d,.63/.85/b,.78/.39/c,.88/1.06/d}{
 \fill[white] (\x,0) circle (3pt);
 \draw[deep,line width=.9pt] (\x,0) circle (3pt);
 \node[deep,above] at (\x,.08){\id};
}
\foreach \x/\z/\y in {.045/.22/.74,.143/.63/1.09,.46/.78/.82,.54/.88/1.42}{
 \draw[deep!75,line width=.58pt,preaction={draw=white,line width=2.7pt}]
   (\x,.5)--(\x,\y)--(\z,\y)--(\z,.5);
}
\foreach \x/\id in {.22/1,.63/2,.78/3,.88/4}{
 \fill[rust] (\x,0) circle (3.2pt);
 \node[rust,below] at (\x,-.08){$v_{\id}$};
}
\foreach \a/\b/\k in {0/.22/2,.22/.63/2,.63/.78/0,.78/.88/0}{
 \draw[pine,thin,|<->|] (\a,-.7)--node[below,inner sep=3pt]{$\k$}(\b,-.7);
}
\node[pine,left] at (0,-.92){$K_i$};
\node[below] at (0,0){$0$};
\node[below] at (1,0){$1$};
\end{tikzpicture}
\caption{The second occurrence of each letter is a maximum.
The folded order gives the sequence a, b, c, d. The spacings
also carry evidence about the counts $2,2,0,0$ known from
the ordinary order.}\label{unit:paired}
\end{figure}

Conditional on $L_M$ the full ordered sample has constant
density $(2M)!$ on its simplex. Integrating out the unmarked
values and dividing by the marginal density of the \emph{labeled}
maxima gives the reference information density
\begin{equation}\label{unit:ref}
 H_*=\log(2M)!+\sum_{i=1}^M
    \{K_i\log\Delta_i-\log(K_i!)-\log(2v_i)\}.
\end{equation}
The domain already specifies the permutation of the maxima.
The final unmarked spacing $1-v_M$ contains no point.

\begin{lemma}\label{unit:runs}
Under $P_*$, for each fixed $k\ge0$ the fraction of $K_i=k$
converges to
\[
 p_k=2\int_0^1 u^2(1-u)^k\dd u
       =\frac4{(k+1)(k+2)(k+3)} .
\]
Deviations by fixed positive amounts are exponentially unlikely
in $M$. The same holds for the empirical mean of any fixed
function $f(k)$ bounded in absolute value by $C(1+k)$, with
limit $\sum p_k f(k)$.
\end{lemma}
\begin{proof}
The pair matching on positions is uniform. Except for the first
run, count a mark, $k$ blanks, a mark. In a fixed window near
position $2Mu$ the chance of an internal match is $O_k(1/M)$.
Otherwise the partners form a sample without replacement
outside the window, so the statuses converge to independent
Bernoulli$(u)$ marks. Summing the window probabilities gives
the integral with factor two. A transposition of two labels in
the uniform permutation alters at most four statuses, hence
a bounded number of these windows. Expose the permutation one
label at a time. Two choices for the next label have completions
coupled by a transposition, so bounded martingale differences
give the exponential bound. Finally $\sum p_k=\sum k p_k=1$,
as follows by summation or integration. These are the exact
two empirical sums as well. The tail weighted by $1+k$ is
therefore controlled by the finitely many smaller counts.
\end{proof}

\begin{proposition}\label{unit:spacingresult}
Under the actual stationary law the information density for
$(L_M,Z^M)$ is
\[
 \log(M!)-dM+\kappa_{\rm sp} M+o_{L^1}(M).
\]
\end{proposition}
\begin{proof}
Under $P_*$ and conditional on the order, the spacings including
the final one have the law
$(G_1,\ldots,G_M,G_{M+1})/G_+$, where $G_+$ is the sum
of independent unit-rate gammas of shapes $K_i+1$ and a last
shape 1. This follows directly by the change to total and
proportions in the product density. Put $f(k)=k\psi(k+1)-\log(k!)$. In \eqref{unit:ref} we have
\begin{multline*}
 \sum_i K_i\log(2M\Delta_i)-\sum_i\log(K_i!)\\
 =
 \sum_i f(K_i)+\sum_i K_i(\log G_i-\psi(K_i+1))
             - M\log(G_+/(2M)).
\end{multline*}
Here and below such a gamma representation serves to bound the
distribution of the left side under the reference.

For clarity, the following estimates justify transfer of the
calculation even for log spacings close to the boundary. For
$|\theta|\le1/2$, the log moment generating function of
$k(\log G-\psi(k+1))$ at shape $k+1$ is at most
$Ck\theta^2$. Differentiate $\log\Gamma(k+1+k\theta)$ twice
and use $\psi'(1+x)\le1/x$ for $x>0$ from its positive series
\cite{dlmf}. Thus conditional on every order the centered sum
has log moment bound $CM\theta^2$. For the log of the total
use the same calculation at shape $2M+1$ and
$\psi(2M+1)=\log(2M)+O(1/M)$. Cauchy--Schwarz bounds the log
moment of their difference by $CM\theta^2+O(|\theta|)$
for sufficiently small $|\theta|$. Finally $\sum_i\log(2v_i)$
is a sum over unordered iid maxima, of mean
$M(\log2-1/2)$, with the same centered bound by integration.

All the quantities in \eqref{unit:ref} taken in this decomposition
are invariant under permutations of whole sites. For the gamma
terms take their \emph{difference}, a function of the data.
We may therefore use $\bar P_M$ in Lemma~\ref{unit:rankrate}. Events
of exponentially small reference probability have probability
$o(1)$ there by binary relative entropy. This transfers
Lemma~\ref{unit:runs} and its bounded empirical averages in $L^1$.
For any of the centered log terms $H$, the entropy inequality
\[
 \theta\,\E_{\bar P_M}|H|
 \le \KL(\bar P_M\Vert P_*)+\log\E_* e^{\theta|H|}
\]
gives $o(M)$ mean absolute error by taking the limsup after
division by $M$ and then letting $\theta\downarrow0$.
This inequality follows by comparing with the exponentially
tilted probability.

Now $f(0)=0$ and
$f(k)-f(k-1)=1+\psi(k)-\log k$ lies in $[0,1]$,
since $\log k-1/k\le\psi(k)\le\log k$ by Jensen applied
to a gamma variable and to the reciprocal at shape $k+1$.
Stirling's estimate gives
\[
 \frac{H_*-\log(M!)}M
 \longrightarrow
 \log2-1+\sum_k p_k f(k)-(\log2-1/2)
 =\kappa_{\rm sp}
 \quad\text{in }L^1(P).
\]
The last identity uses
$\sum_{k\ge\ell}p_k=2/((\ell+1)(\ell+2))$.

To convert $H_*$ to the true information density, add the
joint log likelihood relative to $P_*$ and subtract its two
marginal counterparts. The joint and the $L_M$ likelihoods
differ by $o_{L^1}(M)$, sandwiched in mean between the full
pair likelihood and its restriction to $L_M$ in
Lemma~\ref{unit:rankrate}. The $Z^M$ likelihood is $dM+o_{L^1}(M)$
by Lemmas~\ref{unit:block} and \ref{unit:rankrate}. This proves the claim.
\end{proof}

\paragraph{Numerical enclosure.}
After $K$ summands in \eqref{unit:kappadef} the tail lies between
$-1/((K+1)(K+2))$ and zero by the same digamma bound.
Use $\psi(k)=\sum_{j<k}1/j-\gamma$ \cite{dlmf}, with
\[
 \frac1{2(M+1)}\le \sum_{j=1}^M\frac1j-\log M-\gamma
                  \le\frac1{2M}.
\]
Indeed sum the integrals of $(1-x)/((j+x)(j+1))$ over $0<x<1$
for $j\ge M$. The enclosure uses $K=50{,}000$,
$M=2{,}000{,}000$, and logarithms by range reduction to $[1,2]$
and 26 terms of the inverse hyperbolic tangent series with
geometric remainder. It yields the bounds in \eqref{unit:kappadef}.

\subsection{Timestamps at the boundary}\label{unit-s8}\label{unit:times}

Discarding a few entries of an order is cheap. The same step
for exact real values requires an argument. The following fine
mesh is for this purpose only.

\begin{lemma}\label{unit:fine}
For ${O_1}=T$ or $R$, and $D^\circ$ the interior kept in
Section~\ref{unit:stationary},
\[
 \mi({O_1};D)-\mi({O_1};D^\circ)=o(m).
\]
\end{lemma}
\begin{proof}
Bin each signed threshold $b_j$ in half-open intervals with
endpoints in $\delta\mathbb Z$, $\delta=n^{-20}$. Replace the
vector by independent uniform entries in the indicated bins
conditionally on its bin vector. We first show this changes the
law in total variation by $O(n^{-3})$.

With probability $1-O(n^{-4})$ we have $\max|y_a|\le n$,
all candidate slopes have absolute value exceeding $n^{-12}$,
and any two different candidate slopes differ by more than
$n^{-12}$. Indeed, for two distinct label pairs there is an
endpoint used just once, with coefficient of magnitude at least
$1/n$. Condition on the other variables and use the bounded
one-point density and $O(n^4)$ pairs of pairs. The log-clock
tails give the first bound.

Throughout a bin box containing such a point, keep its witnesses.
Their $N$ equations are independent by Lemma~\ref{unit:coordinates}.
The witness edges thus form a spanning tree of labels, since
an incidence matrix with a cycle would have dependent rows.
Changing each $b_j$ by at most $\delta$ and pinning one $y$
changes each $y_a$ by at most $n^2\delta$ by summing on a tree
path. This verifies all witness inequalities with the same
choices, and the signs and order stay fixed. The log density
\eqref{unit:density} varies by at most $2n^3\delta$ on the box.
Consequently uniform replacement there changes the conditional
law by $O(n^3\delta)$. The boxes not covered by this argument
have total probability $O(n^{-4})$.

Write $D_\delta$ for the componentwise bin indices of the
clamped maxima. In the replaced law, outside an event of
probability $O(n^{-3})$ determined by the signed bin vector,
all signed bins are distinct and avoid the two bins adjoining
zero. The ordinary record ${O_1}$ then depends only on the bins.
Given the full bin vector, positive folded values are independent
uniform within their bins and the others are fixed at zero.
Their conditional law depends only on $D_\delta$. Adding the
exception flag thus bounds the extra information beyond
$D_\delta$ by its binary entropy plus the exceptional probability
times $\log(N!)$. Returning to the original law costs $o(1)$
by the conditional surprise bound after \eqref{unit:l1ent}, applied
to either conditioning using a maximal coupling.
Finally each bin index has entropy $O(\log n)$ by the bounded
mean of the positive heights and the geometric entropy bound.
The omitted $2r$ bin indices therefore cost $O(r\log n)=o(m)$,
and $D^\circ$ already gives the other indices.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{unit:introinfo}]
Lemma~\ref{unit:fine} also gives $o(m)$ cost in $L^1$ for the
information density by the restriction observation after
Lemma~\ref{unit:block}. With only $D^\circ$ as conditioner we can
switch to the stationary maxima on the interior by the coupling
in Section~\ref{unit:stationary} and the conditional surprise bound
there. Replace $T$ by $O_M$ or $R$ by $L_M$ using
\eqref{unit:seam} and \eqref{unit:l1ent}. Equations~\eqref{unit:markrates}
and \eqref{unit:const}, and Proposition~\ref{unit:spacingresult} apply.
Here $M=m-2r$ and $\log(m!)-\log(M!)=o(m)$. This finishes the
two remaining likelihoods.

For any nonsingular entry with the stated $L^1$ estimate, take
the event $\imath_n\ge L-\xi m$ for fixed $\xi>0$. Its shared
probability tends to one and its size is at most $e^{-L+\xi m}$.
Conversely any test with power at least $1-\epsilon$ still
has shared mass at least $1-\epsilon-o(1)$ below $L+\xi m$,
forcing size at least $(1-\epsilon-o(1))e^{-L-\xi m}$.
Let $\xi\downarrow0$.

For two time vectors, equality to the deterministic fold is
a null event under independence except at the all-zero folded
vector. Its marginal atom has mass $p_0$, since at slope zero
the order must be the identity with only the middle pair free
to swap for even $n$. Each positive coordinate has a continuous
law away from zero. On the part of the graph at the atom,
$Q$ equals $p_0 P$. Taking the free part first, and randomizing
at the atom as needed, proves the formula.
\end{proof}

\FloatBarrier
\section{Reliability and exceptional clocks}\label{sec-3}

A typical likelihood says little about a test that can
rarely afford a miss. We now ask what a single exceptional
clock can do to a positive fraction of the ranking. We
separate loss of the leading factorial term from loss of
its linear correction.

\subsection{The cost of insisting on a match}\label{unit-s9}\label{unit:reliability}

At fixed miss probability the two orders give nearly $\log(m!)$
nats. At zero misses even a rare common order must be accepted.
We estimate what happens in between.

\subsubsection*{A density bound outside a small exceptional set}
It is convenient to change each signed coordinate to
\[
 V_j=\lambda(b_j),\qquad
 \lambda(x)=\tfrac12\big(1+x/(1+|x|)\big).
\]
The Jacobian cost obeys a deterministic bound,
\begin{equation}\label{unit:jac}
 \sum_j\log(1+|b_j|)\le N\log2+4\sum_i |y_i| .
\end{equation}
Indeed if $|b_j|>x$ one endpoint of its witness has
$|y_i|>x w_j/2$, so for each $i$ at most $4|y_i|/x$
gaps can use that endpoint in this way. Integrate the count
against $\dd x/(1+x)$ above one.
By \eqref{unit:density} and $\lambda'(x)=1/(2(1+|x|)^2)$,
\begin{equation}\label{unit:costunit}
 \log f_V(V)\le \sum_j\log w_j+O(n+\textstyle\sum_i|y_i|).
\end{equation}

\begin{lemma}\label{unit:short}
For $1\le t\le n$ there is an event of probability at least
$1-e^{-t}/4$ on which
\[
 \sum_j\log w_j\le C(n+t\log n),\qquad
 \#\{j:b_j\le0\}\le C(t+\sqrt n),\qquad
 \sum_i|y_i|\le Cn
\]
for an absolute constant $C$.
\end{lemma}
\begin{proof}
We first prove a bound at one scale $L\ge2$ integral. Except
with probability at most $2e^{-3(t+L)}$, at most
\begin{equation}\label{unit:scalebound}
 C(t+L+n e^{-cL})
\end{equation}
gaps fail $b_j>0,\ w_j\le 4L(L+1)$. Constants are absolute
and may be enlarged from line to line.

List the sites with $M_i=\lceil |y_i|\rceil\ge L$, together with
their $M_i$, and let $A$ be the sum of the listed values. Since
$\E\exp(3M_i/4)<\infty$,
$\log\E\exp(M_i\ind_{\{M_i\ge L\}}/2)\le C e^{-L/4}$.
Thus $A\le C'(t+L+n e^{-L/4})=:A_*$ except with probability
$e^{-3(t+L)}$. There are at most $\exp(A_*+Cne^{-L})$
such lists, by summing the weight $e^{-A}$ over all lists.

Ignore the $2L$ boundary gaps. A failure with $b_j>1$ requires
a listed witness endpoint within $2M_i$ of the gap. Indeed
one endpoint has magnitude at least $w_j b_j/2$. There are
at most $6A$ such gaps. For a remaining failure use radius
\[
 h=\min(L,\lfloor1/b_j\rfloor)\quad\text{if } b_j>0,
 \qquad h=L\quad\text{otherwise}.
\]
If $h<L$, a long witness at slope $>1/(h+1)$ has a listed
endpoint within $2(h+1)M_i$. Thus for any fixed list there are
at most $N_h=6(h+1)A$ candidate centers at radius $h<L$.
Take $N_L=n$. At each such center $b_j\le1/h$. This requires
$h$ disjoint pairs, matching the $h$ labels immediately to the
left to those immediately to the right, all to have slopes
at most $1/h$. Their lengths are at most $2h$, so this costs
probability at most $e^{-\gamma h}$ with
$\gamma=-\log(1-1/(1+e^2))$.

If there are at least $q$ such failures, take disjoint intervals
of $2h$ labels greedily, in decreasing order of radius. Each
retained interval accounts for at most $5h$ centers, including
its own, since any discarded interval it meets has no larger
radius. Thus the sum of retained radii is at least $q/5$.
For a fixed candidate list, take a union bound over disjoint
selections using the \emph{unconditional} pair bounds on
disjoint intervals. The list merely restricts possible centers.
Using half the exponent to pay for the required sum of radii
and dropping disjointness in the remaining sum gives
\[
 e^{-\gamma q/10}\prod_{h=1}^L(1+e^{-\gamma h/2})^{N_h}
 \le \exp(-\gamma q/10+C'' A_*+n e^{-\gamma L/2}).
\]
Sum over lists and take $q$ a sufficiently large multiple
of $A_*+n e^{-\gamma L/2}$. Together with the boundary and
large-slope cases this proves \eqref{unit:scalebound}.

Use the powers of two from 2 through the first one at least
$\sqrt n$. The last bound controls nonpositive births. Each
$\log w_j$ costs a constant plus a constant per exceeded scale
since successive cutoffs have bounded ratio. Summing
\eqref{unit:scalebound} gives $O(n+t\log n)$. Also the sum of
absolute log clocks exceeds a sufficiently large multiple of
$n$ with probability at most $e^{-3n}$ by the same exponential
moment. The sum of failure probabilities is at most $e^{-t}/4$
for $n$ sufficiently large. Enlarging the constants covers
smaller $n$ using the moment bound directly.
\end{proof}

Write $S^\pm$ for the order of $\max(b_j,b_{n-j})$ before
clamping. Under independent uniform coordinates on the unit
cube for $V$, $S^\pm$ is uniform. By \eqref{unit:costunit} and
Lemma~\ref{unit:short}, the true probability of any one such order
\emph{on the good event} is at most $e^{C(n+t\log n)}/m!$.
For a given $S$ it suffices to sum this estimate over reorderings
of an initial segment of length at most $C(t+\sqrt n)$.
This only changes the constant $C$.

Let $B_*$ denote this last bound for one $S$. Discard all
orders whose \emph{unconditional} marginal probabilities exceed
$4e^t B_*$. There are at most $1/(4e^t B_*)$ of them. Their
combined probability is at most $e^{-t}/2$ by adding back
the exceptional set. Accept exactly the retained orders
consistent with the ordinary order, allowing the $m+1$ possible
prefix corrections described before \eqref{unit:clamp}. Under
independence this costs at most $(m+1)4e^t B_*$. This test
works with either order refined to times. For $t<1$ use the
test at one, and for $t>n$ the right side of \eqref{unit:loss}
is trivial. This proves the upper bound on loss. The proof
need not give an efficient way of finding the discarded orders.
\subsubsection*{Coding the extra precision under a rare event}

We need an upper bound even if the observer of the fold knows
the times. The much finer mesh of Section~\ref{unit:times} is of
little use when conditioning on an exponentially unlikely event.
Subscripts $E$ denote conditioning on an event $E$ of the clocks
in the common experiment.

\begin{lemma}[Two stacks]\label{unit:stacks}
The full list of witness pairs costs at most $4n$ bits to specify.
\end{lemma}
\begin{proof}
Draw the arcs $[j,c_j]$ above the labels and $[a_j,j+1]$ below.
On each side the interiors can nest, but the arcs cannot cross.
For instance $j<k<c_j<c_k$ implies $b_k>b_j$ because the
witness at $j$ crosses gap $k$. At slope $b_j$ the score of
$c_j$ is at most that of $c_k$, since $c_j$ is the right
minimum. At $b_k$ it is strictly less. This contradicts the
right minimum at $k$. Reverse the labels and negate the log
clocks for the other side.

For the upper arcs give the number ending at each label.
Scan from left to right, closing that many arcs, most recently
opened first, before opening the arc for the next gap. Use the
reverse scan for the lower arcs. Each count list sums to $N$,
so both can be sent in unary with separators in $4n$ bits.
The unsplit witnesses themselves can cross (Figure~\ref{unit:arcfig}).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.25cm,y=1.05cm,font=\small]
\begin{scope}
\node[anchor=west] at (-.26,1.86){\panel{A\quad Full witnesses}};
\draw[deep!40] (0,0)--(3,0);
\draw[deep,very thick] (0,0) to[out=82,in=98] (2,0);
\draw[rust,very thick] (1,0) to[out=82,in=98] (3,0);
\draw[pine,thick] (1,0) to[out=-75,in=-105] (2,0);
\foreach \x/\name in {0/1,1/2,2/3,3/4}
 \node[circle,fill=white,draw,inner sep=2pt] at (\x,0) {$\name$};
\end{scope}
\begin{scope}[xshift=6.7cm]
\node[anchor=west] at (-.26,1.86){\panel{B\quad Two stacks}};
\draw[deep!40] (0,0)--(3,0);
\foreach \x/\y/\c/\z in {0/2/deep/1,1/2/pine/2,2/3/rust/3}{
 \draw[\c,very thick] (\x,0) to[out=82,in=98] (\y,0);
}
\foreach \x/\y/\c in {1/3/rust,0/1/deep,1/2/pine}{
 \draw[\c,very thick] (\x,0) to[out=-82,in=-98] (\y,0);
}
\foreach \x/\name in {0/1,1/2,2/3,3/4}
 \node[circle,fill=white,draw,inner sep=2pt] at (\x,0) {$\name$};
\end{scope}
\end{tikzpicture}
\caption{For log clocks $(0,2,-2,-1)$ the three gaps have
thresholds $1,4,3/2$. The upper arcs end with counts
$(0,0,2,1)$ and the lower arcs start with counts $(1,2,0,0)$.
The pair of lists recovers the crossing edges at left.}
\label{unit:arcfig}
\end{figure}

\begin{lemma}\label{unit:coarse}
If $P(E)\ge e^{-Cn}$, then
\[
 \mi_E(R;D)\le \ent_E(S^\pm)+O_C(n).
\]
\end{lemma}
\begin{proof}
First $\E_E\sum_i |y_i|=O_C(n)$, by applying Jensen's
inequality to the exponential of half the sum. Use bins of
width $1/(2N)$ on $V$, so zero in signed coordinates is a bin
boundary. Put $J_j=\lfloor 2N V_j\rfloor$. By \eqref{unit:costunit}
the conditional differential entropy satisfies
\begin{equation}\label{unit:code1}
 \dif_E(V)\ge -O_C(n)-\E_E\sum_j\log w_j,
\end{equation}
since conditioning increases the density by at most $1/P(E)$.

To describe $J$ first give the integer parts $\lfloor y_i\rfloor$
at entropy cost $O_C(n)$, by comparison with a two-sided geometric
law. Give the witness endpoints by Lemma~\ref{unit:stacks}. Computing
their slopes with the rounded clocks gives each $b_j$ with
error at most $1/w_j$, hence $V_j$ with error at most $1/(2w_j)$.
Thus only $O(N/w_j)$ bin indices are possible. In particular
\[
 \ent_E(J)\le N\log(2N)-\E_E\sum_j\log w_j+O_C(n).
\]
The same lengths occur in both estimates. For the reference
$Q'$ keep the law of $J$ conditional on $E$, then fill the bins
independently and uniformly. Cancellation with \eqref{unit:code1}
gives
\begin{equation}\label{unit:code2}
 \KL(P_{V\mid E}\Vert Q')
    =\ent_E(J)-N\log(2N)-\dif_E(V)=O_C(n).
\end{equation}

Let the message $H$ consist of the histogram of $J$, the order
$S^\pm$, and the subset of positions occupied by the winning
members in the full signed order. The histogram costs at most
$3N$ bits in unary, the subset at most $N$ bits. Let $W$
be the vector of residuals $2N V_j-J_j$ listed in that full
order. Then $H,W$ recover $D$ by reading the selected positions
in $S^\pm$ order, inverting $\lambda$ and clamping. Under $Q'$,
given $J$ and the full signed order, $W$ has the product law
of uniform order statistics in each bin. This law depends only
on the histogram. Since $H,R$ are both functions of $J$ and
the full signed order, under $Q'$ the conditional law of $W$
given $H,R$ depends only on $H$. By the relative entropy chain
rule, \eqref{unit:code2} bounds $\mi_E(R;W\mid H)$ from above.
Indeed the divergence of the residual law given $H,R$ from
this reference, averaged under the conditioned law, equals
that information plus the averaged divergence given $H$ alone.
Now use $\mi_E(R;D)\le\ent_E(H)+\mi_E(R;W\mid H)$.
\end{proof}

The estimate also holds on two disjoint equal-length lines
of independent clocks, with thresholds computed separately,
a pooled ordinary order and layers paired by reflection.
Use the total numbers of labels and gaps for $n,N$. The
density bound is a product, \eqref{unit:jac} adds, and each line
uses its own two stacks. Tie orders are fixed in advance.
The rest of the argument applies verbatim.
\subsubsection*{One exceptional clock}

For $1\le k\le m$, consider the event
\begin{equation}\label{unit:sink}
 -4k-1\le y_n\le-4k,\qquad
 |y_i|\le \tfrac12+\pos{\min(i-k,n-k-i)}
                   \quad(1\le i<n).
\end{equation}
It has probability $p\ge e^{-C_1 k}$ for an absolute $C_1$.
The last-clock interval costs at most $O(k)$ in negative log
probability, as do all the fixed-width restrictions together.
The rest cost $O(1)$ by the summable tails, with at most two
sites at each further distance.

Write $L=-y_n$. For $1\le h\le k$ both the signed and clamped
folded maxima are
\[
 D_h=(L+y_{n-h})/h .
\]
These are strictly decreasing. In fact a competitor reaching
the last clock at distance $h+d$, $d\ge1$, is bounded by
$(L+1/2+d)/(h+d)<(L-1/2)/h$ since $L>2h+1/2$.
A competitor across either gap avoiding the last clock has
slope at most two. One endpoint has absolute value at most
$1/2$ and the other has bound $1/2$ plus at most the length.
The asserted maximum exceeds two. This proves the formula and
the order, including comparisons with longer edges to the last
clock from the left arm.

\begin{proof}[Completion of Theorem~\ref{unit:introrel}]
Take $E$ as in \eqref{unit:sink}. For the observations ${O_1},{O_2}$,
relative entropy to the independent experiment is
\[
 \KL(P_{{O_1},{O_2}\mid E}\Vert Q_{{O_1},{O_2}})
 = \mi_E({O_1};{O_2})
    +\KL(P_{{O_1}\mid E}\Vert P_{O_1})+\KL(P_{{O_2}\mid E}\Vert P_{O_2}).
\]
The last two terms together are at most $2\log(1/p)$.
Both $S$ and $S^\pm$ have at most $m!/k!$ possible values on
this event. For either observation against $S$ use its entropy
bound, and for $(R,D)$ apply Lemma~\ref{unit:coarse}. A test with
miss probability at most $\epsilon<p$ has conditional power at
least $1-\epsilon/p$. Mapping to its binary output therefore
gives, for these three entries,
\[
 -\log\alpha_n^{{O_1},{O_2}}(\epsilon)
 \le
 \frac{\log(m!/k!)+O(n)+2\log(1/p)+\log 2}
      {1-\epsilon/p}.
\]
For $t\ge 4\log n$, take $k=\lfloor u/(2C_1)\rfloor$
with $C_1$ increased to at least two. Then
$\epsilon/p\le e^{-t/2}\le n^{-2}$. Since
$\log(k!)\ge k\log n-n$ by the exponential series, this gives
the lower bound on loss in \eqref{unit:loss}. For smaller $t$, use
monotonicity and Theorem~\ref{unit:introinfo} at tolerance $1/2$,
as $t\log n=O(n)$. Equation~\eqref{unit:iff} follows by dividing
\eqref{unit:loss} by $\log(m!)$.

Finally for $t$ at least a sufficiently large multiple of $n$,
Theorem~\ref{unit:finitebound} supplies the
linear lower bound on the negative log size in every experiment.
If either observer has only a tree, its entropy is at most
$N\log4$ by the binary tree count, so the negative log size is
at most linear by data processing, since power is at least
$1/2$. For the remaining three
discrete or mixed experiments take $y_n\in[-4n-1,-4n]$ and
$|y_i|\le1/2$ at every other site. This still costs $O(n)$
in negative log probability. The same comparisons now fix the
entire ordinary order as well as the folded one, so at least
one observation is deterministic on this event. The conditional
information is zero and the two marginal costs are $O(n)$.
Take $t$ large enough that the conditional power is at least
$1/2$. This includes zero misses and proves the assertion.
\end{proof}

\subsection{Looking inside a rare event}\label{unit-s10}\label{unit:rare}

We turn to Theorem~\ref{unit:accuracy}. This calls for control finer
than the linear remainder in \eqref{unit:loss}. The question is which
observations can still be typical on \emph{every} event of a
given probability.

\subsubsection*{A testing criterion}
Let $E$ be an event in the common clock sample and put
$\tau=-\log P(E)$. For any pair of observations in the table
with a discrete member,
\begin{equation}\label{unit:change}
 \E_E\imath_n
 =\mi_E({O_1};{O_2})-\KL(P_{{O_1},{O_2}\mid E}\Vert P_{{O_1},{O_2}})
   +\KL(P_{{O_1}\mid E}\Vert P_{O_1})+\KL(P_{{O_2}\mid E}\Vert P_{O_2}).
\end{equation}
Each divergence is at most $\tau$. Thus to preserve an entry
$L$ to $o(m)$ for all $t_n=o(v_n)$, where $v_n\to\infty$ and
$v_n\le n$, it suffices to show
\begin{equation}\label{unit:underE}
             \mi_E({O_1};{O_2})\ge L-o(m)
\end{equation}
for every sequence of events of cost $\tau=o(v_n)$.
Indeed if the shared mass below $L-\xi m$ exceeded $\epsilon_n$
on a subsequence, use that event in \eqref{unit:change}, taking the
whole space at the other indices. This gives a contradiction for
each $\xi>0$. The likelihood threshold then supplies the test,
and the fixed tolerance $1/2$ the opposite inequality.

\subsubsection{Local laws survive sublinear costs}\label{unit:localrare}
Suppose $\tau=o(n)$. A uniformly chosen block of fixed length
$h$ in the paired array of signed births, with rows read from
the two ends, converges in total variation under $P_E$ to the
stationary block in \eqref{unit:xy}. This holds also when choosing
uniformly among nonoverlapping blocks with any fixed stride,
leaving out a bounded remainder. We also have convergence of
the average of the individual total variation distances.
One may include witness lengths and clamp the observations.

Here and below a witness length in the stationary process means
the length of the attaining edge. To prove the local assertion,
first restrict every maximum to a fixed radius $4L(L+1)$.
The total divergence of the raw clocks under $P_E$ from the
independent law is $\tau$. For a disjoint collection of windows
the sum of their marginal divergences is at most this much by
the product reference. For fixed $h,L$ a bounded number of such
collections suffice after discarding $O_{h,L}(1)$ boundary
blocks. Pinsker and averaging give vanishing mean variation
distance for the restricted windows. For the original sample,
apply \eqref{unit:scalebound} with parameter $t=\tau+\sqrt n$,
dividing the exceptional probability by $P(E)$. Outside a set
of conditional probability tending to zero, the proportion of
sites needing a longer witness or having nonpositive threshold
is at most $C e^{-cL}+o(1)$. A block error costs at most a
constant times $h$ times this proportion. Lemma~\ref{unit:loc}
controls the stationary truncation. Now let $L$ grow.

\subsubsection*{All observations involving a tree}
Partition the folded array into blocks of length $h$. On each
physical arm compute thresholds using only the $h$ labels
in the block (the labels indexed like the gaps, reflected on the
second arm). Use the gaps internal to those labels after dropping
$\lceil\log^4 h\rceil$ labels from each end. Denote the number
of retained gaps per arm by $l=h-O(\log^4 h)$.
The two records restricted to those gaps are readable from
the actual observations, using interval minima for trees.
For exact time observations here use their orders.
The versions computed internally from the labels on each block
form iid block pairs before conditioning on $E$.

For fixed large $h$ the mean mismatch probability between
these block pairs and the restrictions of the actual observations
under $P_E$ is at most $\eta_h+o_n(1)$, where $\eta_h$ decreases
faster than every power of $1/h$. Indeed the local assertion
above holds jointly with the raw clocks in any fixed window by
the same proof. In the stationary comparison Lemma~\ref{unit:loc}
bounds disagreements by $C h\exp(-c\log^2 h)$, allowing for
the margins. The internally computed single-block law before
conditioning is also this close to the stationary one.
These comparisons include the physical right-hand order,
reversed in the indices, with ties absent in the stationary
array.

For the internally computed blocks, the joint entropy of the
block sequence, or of either of its marginal sequences, differs
under conditioning from its unconditioned value by $o_n(n)$
at fixed $h$. In fact divergence to the corresponding product
law is at most $\tau$, and the average change in expected
negative log block probability tends to zero by the finite
alphabet and the mean variation bound. Passing to the actual
restrictions changes each entropy per block by at most
\[
 2H_2(\eta_h)+O(\eta_h h\log h)+o_n(1)
\]
using the error indicators and the alphabet sizes. The same
bound compares one internal block with the stationary one.
Mutual information of the original records dominates that of
their restrictions. Divide by $m$, take $n$ large and then let
$h$ grow. The stationary single-block limits in \eqref{unit:const}
give \eqref{unit:underE} for the three entries of the first row and
the two others in the first column. For the latter the pooled
order on the block determines its folded tree. This proves
the tree assertion with $v_n=n$.

\subsubsection*{Relative entropy per pair}
For the orders we now assume
\begin{equation}\label{unit:rarecondition}
                    \tau=o(n/\log n).
\end{equation}
Use the signed unit coordinates $V$ of \eqref{unit:costunit}.
Write $W_j=(V_j,V_{n-j})$ and $Z'_j=\max W_j$, $1\le j\le m$.
Their stationary versions are
$(\lambda(X_j),\lambda(Y_j))$ and $\lambda(Z_j)$.
Use $\omega$ for the common stationary one-point law of the
two arms in unit coordinates, and $\omega_2$ for its maximum law
from two independent draws. Use $U_1$ for uniform measure on
$(0,1)$ and $U_2$ for the law with density $2v$ there.
In this subsection $\mathcal D_E$ of a vector denotes divergence
of its conditioned law to the reference induced by independent
uniform coordinates $V$. For a stationary sequence of pairs
or maxima denote the corresponding stationary divergence per
site by $r_W$ or $r_Z$. These limits exist by superadditivity.

\begin{proposition}
Under \eqref{unit:rarecondition},\label{unit:conditionalrate}
\[
\begin{aligned}
 \frac{\mathcal D_E(V)}m,\quad \frac{\mathcal D_E(W)}m,\quad
 \frac{\mathcal D_E(\max(V,1/2))}m &\longrightarrow r_W<\infty,\\
 \frac{\mathcal D_E(Z')}m &\longrightarrow
 r_Z=d+\KL(\omega_2\Vert U_2).
\end{aligned}
\]
Here the first maximum is coordinatewise and includes the seam.
\end{proposition}

\begin{proof}
We give details because an error $o(n\log n)$ could erase the
whole spacing gain. For a lower bound on any of the divergences,
partition the paired vector into blocks of fixed size $h$.
Divergence to a product dominates the sum on these blocks.
By convexity and the local convergence above, the liminf per
pair is at least the stationary divergence on one such block
divided by $h$. Take the supremum in $h$. For clamping use
the induced reference, with an atom at $1/2$. The stationary
values are above $1/2$ almost surely, so its divergence is
unchanged by this operation.

For the matching bound on the full vector compare to the
unconditioned density. We have
\[
 \mathcal D_E(V)=\E_E\log f_V(V)+O(\tau).
\]
The limit of this expression divided by $n$ is the same as
without conditioning. Indeed \eqref{unit:density} gives, writing
$\overline E=n^{-1}\sum E_i$,
\begin{align*}
 \frac1n\log f_V(V)
 &=\frac{\log((n-1)!)}{n}-\log n
    +\frac1n\sum_i y_i-\log\overline E\\
 &\quad+\frac1n\sum_j
     \big\{\log w_j+\log 2+2\log(1+|b_j|)\big\}.
\end{align*}
The averages of the raw clocks and their logarithms converge
in conditional $L^1$ to their ordinary means by exponential
moments on a neighborhood of zero. For example, fixed deviations
cost $e^{-c n}$ and the two tails beyond a sufficiently large
constant $A$ are bounded by $2e^{-c n A}$ even after paying
$e^\tau$. The log of the average is trapped between the
average log and the average itself, giving uniform integrability.

The last line converges in conditional mean to the single-gap
stationary expectation. For the logarithms of heights, the
count in \eqref{unit:jac} gives expected tail per site above height
$K$ of order $(1+\log K)/K$. For the lengths, sum
\eqref{unit:scalebound} at dyadic $L$ as in Lemma~\ref{unit:short},
starting from any large fixed power $L_0$ and using
$t=\tau+\sqrt n$. The expected excess per gap in log length
above $\log(4L_0(L_0+1))$ is at most
\[
 C\left(e^{-cL_0}+
          \frac{(\tau+\sqrt n)\log n}{n}\right)+o(1).
\]
Indeed the exceptional conditional probability times $\log n$
is negligible. The remaining bounded terms use local convergence.
This proves the claimed equality of limits and finiteness.

To identify the unconditioned limit, use equal bins of width
$n^{-24}$ in unit coordinates. The divergence of the bin
vector loses $o(n)$ relative to that of $V$. To see this use
the good points in Lemma~\ref{unit:fine}. Since $|b_j|\le 2n$
there, varying $V$ within a bin box varies each $b_j$ by
$O(n^{-22})$. The same witness argument, now including the
log Jacobian of $\lambda^{-1}$, gives $o(1)$ variation of
$\log f_V$ on any box meeting those points. On all other boxes
of total probability $O(n^{-4})$, the positive part of
$\log f_V$ contributes $o(n)$ by \eqref{unit:costunit},
$w_j\le n$ and Cauchy--Schwarz. The negative part of the
log likelihood of the bins has expectation at most one.
This proves the bin assertion.

Drop the seam and outer layers as in \eqref{unit:seam}. The loss
in bin divergence is $O(\log^5 n)$, since the uniform bin
cost of each coordinate is $24\log n$. On the retained layers
the stationary coupling changes the bin entropy by $o(1)$,
using the error flag and the alphabet size. The stationary
bin divergence is at most the full stationary divergence on
those layers, bounded by their number times $r_W$.
This gives the opposite inequality for $V$. Dropping the
seam, or clamping, cannot increase divergence.

Finally take the difference between paired and maximum
divergences. This is the conditional divergence of pairs given
the maxima, with reference the product of the corresponding
independent uniform conditional laws. It too dominates the
sum of the conditional divergences on disjoint blocks.
Condition on all maxima, use the product reference, then
forget the other maxima by convexity. The functional on a
fixed block is convex and lower semicontinuous for total
variation convergence. Indeed it is the divergence of the
joint law to the law with the same maximum marginal and the
fixed reference conditional kernel, both continuous in total
variation. As above, block averaging makes the liminf of the
difference per pair at least $r_W-r_Z$. This gives the
remaining upper bound. The formula for $r_Z$ follows by
factoring through $\omega_2$ at every site and applying
Lemma~\ref{unit:rankrate}.
\end{proof}

\subsubsection*{The conditional spacing calculation}
Let $\bar P$ be the law of $W$ under $P_E$ after a uniform
permutation of the $m$ pairs. Write $\nu_n$ for the average
one-coordinate law over all $2m$ entries. Then
\begin{equation}\label{unit:consym}
          \KL(\bar P\Vert\nu_n^{2m})=o(m).
\end{equation}
Here powers of measures denote independent products.
To verify this, partition the unit interval into a fixed
number of equal dyadic bins. The empirical pair frequencies
converge in conditional probability to the binned law of
$\omega^2$. Indeed use fixed truncations from
Section~\ref{unit:localrare}. The averages of the truncated
indicators have exponentially small probabilities of fixed
deviations under the original law by splitting into finitely
many independent sublists and using bounded differences.
Conditioning costs $e^\tau$. The witness estimate controls
the remaining fraction of discrepancies as the truncation
grows. All fixed bin blocks converge in mean law as well.

For this partition the binned divergence of $\bar P$ relative
to independent uniform bins, per pair, thus tends to
$2\KL(\omega^{\rm bin}\Vert U_1^{\rm bin})$, by the multinomial
histogram calculation of Lemma~\ref{unit:rankrate}. The conditional
cost beyond bins cannot increase under the permutation. Its
limsup per site is bounded by $r_W$ minus the stationary
binned divergence rate, using Proposition~\ref{unit:conditionalrate}
and the fixed-block lower bound. As the bins refine this
difference tends to zero by the same interchange of suprema as
in Lemma~\ref{unit:rankrate}. Thus
\[
 \limsup \KL(\bar P\Vert U_1^{2m})/m\le 2\KL(\omega\Vert U_1).
\]
Changing the reference to $\nu_n^{2m}$ subtracts exactly
$2m\KL(\nu_n\Vert U_1)$. Its per-coordinate liminf is at least
$\KL(\omega\Vert U_1)$ by local convergence. This proves
\eqref{unit:consym}.

Now take the iid reference with one-coordinate law $\nu_n$,
writing $\nu_{n,2}$ for the law of its pair maximum. The
marginal law $\theta_n$ of the first maximum under $\bar P$
satisfies
$\KL(\theta_n\Vert\nu_{n,2})=o(1)$ by \eqref{unit:consym},
data processing and the product bound. Also $\theta_n$ converges
in variation to $\omega_2$. Consequently
\begin{align}
 \KL(P_{Z'\mid E}\Vert\nu_{n,2}^m)
 &=\mathcal D_E(Z')-m\KL(\theta_n\Vert U_2)
                       +m\KL(\theta_n\Vert\nu_{n,2})\nonumber\\
 &\le dm+o(m).\label{unit:zminus}
\end{align}
The identity follows by averaging the log density ratios over
the $m$ coordinates. The measures $\nu_n$ are nonatomic by the
finite density.

Write $L^\pm$ for the pooled signed order without the seam.
Relative to the new iid reference the information density
for $(L^\pm,Z')$ in the reference law is exactly
\eqref{unit:ref}, with $\nu_n$'s cdf as transform. It is invariant
under permutations of pairs. Therefore \eqref{unit:consym} transfers
its expectation just as in Proposition~\ref{unit:spacingresult}.
All reference estimates there hold uniformly since the transform
gives independent uniforms. In converting this expectation to
$\mi_E(L^\pm;Z')$, the joint likelihood correction less the
order correction is nonnegative by data processing. Subtracting
\eqref{unit:zminus} gives
\[
        \mi_E(L^\pm;Z')\ge\log(m!)+(\kappa_{\rm sp}-d)m-o(m).
\]
For the two orders, decompose the divergence on the left of
\eqref{unit:zminus} by the order of $Z'$, uniform under its reference.
Thus $\ent_E(S^\pm)\ge\log(m!)-dm-o(m)$. The pooled order
determines $S^\pm$ exactly.

\subsubsection*{Removal of the negative values}
It remains to recover the same lower bounds after clamping.
By Lemma~\ref{unit:short} with $t=\tau+\sqrt n$, the conditional
expected number of negative entries times $\log n$ is $o(n)$.
At this entropy cost send their positions $K$ and their signed
order. Then $R$ gives $L^\pm$ and $S$ gives $S^\pm$. This
handles both $(R,S)$ and $(B,S)$.

For $(R,D)$, write $V^+,V^-$ for the entries above and below
$1/2$ respectively, in site order. By the chain rule, the
conditional information
\[
 \mi_E(V^+;V^-\mid K)\le
     \mathcal D_E(V)-\mathcal D_E(\max(V,1/2))=o(m).
\]
Indeed under the uniform reference, given the clamped values,
the missing entries are independent uniforms on $(0,1/2)$
at the specified positions. Given $K$, $D$ is a function of
$V^+$ and the extra values needed for $Z'$ are functions
of $V^-$. Also $L^\pm$ needs only $V^+$ and the signed order
of the missing entries. Hence
\[
 \mi_E(L^\pm;Z'\mid D)
 \le \ent_E(K)+\E_E\log(|K|!)
           +\mi_E(V^+;V^-\mid K)=o(m).
\]
Here conditioning further on $D$ cannot increase the last
mutual information since $D$ is determined by one side given
$K$. Together with $\ent_E(L^\pm\mid R)=o(m)$ this proves
\eqref{unit:underE} for the last case. The sufficient part of
Theorem~\ref{unit:accuracy} follows.

\subsection{Localizing the exceptional clock}\label{unit-s11}\label{unit:sharp}

Suppose along a subsequence that $t_n\ge b n/\log n$ for
some $b>0$. In \eqref{unit:sink} choose
\[
 k=\lfloor\delta n/\log n\rfloor,\qquad
 q=\lceil k\sqrt{\log n}\rceil,\qquad
 0< C_1\delta<b/2 .
\]
We use $E$ for this event and $p$ for its probability.
The order constraint on the outermost $k$ layers now costs
$\log(k!)=\delta n+o(n)$ nats.
To show this cost is additional to the linear corrections in
the table we must recover those corrections in the middle.

\subsubsection*{Three independent intervals}
Cut the sample of labels into consecutive intervals of lengths
$q,n-2q,q$. Under $P_E$ the log clocks are independent, truncated
on their respective intervals in \eqref{unit:sink}. Compute thresholds
separately within the three blocks. The two outer lists of gaps
pair by reflection, and the middle one folds as a sample of
size $n-2q$. This omits two ordinary gaps and one layer.
The middle block has total variation distance from its ordinary
unconditioned law at most $C n e^{-(q-k)}$, by the bounds on
the omitted tails.

We claim that among all retained sites the expected number of
signed births changed by this operation under $P_E$ is
$o(n/\log n)$. Set $s=6k/q$. Except at $O(\log^4 n)$ sites
within $\lceil\log^4 n\rceil$ of block edges we can find
$\lfloor1/(10s)\rfloor$ disjoint crossing pairs locally, with
lengths at most $1/(5s)$. The chance that each given pair beats
slope $s$ is bounded below uniformly. For example require the
left log clock in $(1/4,1/2)$ and the right in $(-1/2,-1/4)$.
Both intervals are allowed for all clocks away from $n$.
Failure of all pairs has probability at most $e^{-c/s}$,
which is $o(1/\log n)$.

Any competing edge across blocks covering such a site has length
at least $\lceil\log^4 n\rceil$. Apart from the last clock the
conditional tails are bounded by $C e^{-u}$ at absolute height
$u$. With probability at least $1-Cn^{-3}$ all these clocks
have absolute value at most $4\log n$. Their cross-block edges
then have slopes below $s$. An edge ending at $n$ and starting
outside the right block has length at least $q$ and numerator
at most $4k+1+4\log n<6k$. This proves the claim, and it
also bounds the number of changed folded values.

\subsubsection*{An entropy budget for the comparison}
For orders, the cost in either direction of describing the
changes is $o(n)$. Specify each affected site and its insertion
position, allowing also for the missing boundary gaps. For the
pooled ordinary order or the folded order the interleaving of
the outer and middle lists costs $o(n)$, since $q=o(n)$ and
the logarithm of the corresponding binomial coefficient is
$o(n)$. Pool the two outer ordinary pieces into one list here.

For folded times use the bins of width $n^{-20}$ from
Lemma~\ref{unit:fine}. Under $E$ every bin index costs $O(\log n)$
bits by the deterministic bounds on the clocks. Consequently
the entropy of the edits of this bin vector is also $o(n)$.
We justify that binning the original times suffices under this
conditioning:
\begin{equation}\label{unit:sinkmesh}
 \mi_E(R;D)\le\mi_E(R;\lfloor n^{20}D\rfloor)+o(n).
\end{equation}
The density proof of Lemma~\ref{unit:fine} can be used with one
additive coordinate retained. Namely use $(y_1,b)$ and keep
$y_1$ fixed during the uniform replacement within signed bins.
Every truncated one-point density is bounded by an absolute
constant, including that of $y_n$, by its explicit density on
the unit interval near $-4k$. The same union bound for distinct
slopes and their distance from zero therefore applies. Also,
except with probability $O(n^{-4})$, every log clock lies more
than $2n^{-18}$ from its truncation endpoints and the largest
is at most $3\log n$. This uses the density bound at the
endpoints and the original double-exponential right tail.
On a bin box meeting this event and the separation constraints,
the witness reconstruction changes each clock by at most
$n^{-18}$. Thus all truncations are respected. The determinant
is constant and the log density varies by $O(n^{-14})$,
using the derivative $1-e^y$ of each log density.
Uniform replacement again costs $O(n^{-3})$ in variation.
The bin flag and conditional surprise argument of
Lemma~\ref{unit:fine} now gives \eqref{unit:sinkmesh}.

\subsubsection*{The loss at the threshold}
For the pairs with $S$, bound $\mi_E({O_1};S)$ by $\ent_E(S)$.
The preceding edits reduce this to the sum of the two order
entropies, outer and middle, plus $o(n)$. For $(R,D)$ use
\eqref{unit:sinkmesh}, the same edits and independence of the two
experiments obtained after splitting. This bounds the information
by the sum of the two corresponding mutual informations plus
$o(n)$, allowing full precision in each resulting experiment.
Indeed replacing either discrete variable costs at most the two
conditional entropies of the edit. The middle can be returned
to its unconditioned law at negligible cost by the variation
estimate and \eqref{unit:l1ent} with the subsequent flag bound.

The first $k$ maxima on the outside are still strictly decreasing
and positive. The winning edges in \eqref{unit:sink} are all internal
to the right block, and restricting the other competitors cannot
raise their slopes. There are $q-1$ outer layers. Thus the outer
order entropy is at most $\log((q-1)!/k!)$. In the time case
Lemma~\ref{unit:coarse} on disjoint lines gives this same upper bound
plus $O(q)$, since the outer restrictions have probability
at least $p\ge e^{-C_1 k}$ and the signed order obeys the same
constraint. Put $\kappa_{\rm sp}'=0$ for the order cases and $\kappa_{\rm sp}'=\kappa_{\rm sp}$
for $(R,D)$. In the middle the number of layers is exactly
$m-q$, so by Theorem~\ref{unit:introinfo} and the order entropy limit,
\begin{align*}
 \mi_E({O_1};{O_2})
 &\le\log((q-1)!/k!)+\log((m-q)!)
                       +(\kappa_{\rm sp}'-d)(m-q)+o(n)\\
 &\le L-\delta n+o(n).
\end{align*}
The two marginal divergences in the binary testing bound of
Section~\ref{unit:reliability} cost $O(k)=o(n)$ and
$\epsilon_n/p\le e^{-b n/(2\log n)}$.
Therefore $-\log\alpha_n^{{O_1},{O_2}}(\epsilon_n)\le L-\delta n+o(n)$
on this subsequence. This proves necessity in
Theorem~\ref{unit:accuracy}.

\FloatBarrier
\section{The support transition under grouping}\label{sec-4}

\subsection{First cuts and first completed pairs}\label{groups-s1}

We now vary the number of layers within a group.
Keep the signed slopes and births of Section~\ref{unit-s1}
and put $N=n-1$, $m=\lfloor N/2\rfloor$.
The ordinary cells
$I_v$ are disjoint nonempty subsets of the $N$ gaps. The
folded cells $F_f$ are disjoint nonempty subsets of the $m$
layers. Their observed times are
\begin{equation}\label{groups:lists}
 A_v=\min_{j\in I_v} B_j,\qquad
 C_f=\min_{j\in F_f}D_j.
\end{equation}
If $n$ is even the unpaired seam occurs only on the line.
We allow omissions. Each family has its own fixed indexing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\label in {0/{Group 1},3.95/{Group 2}} {
 \fill[fog,rounded corners] (\x,0) rectangle ++(3.46,2.72);
 \node[deep,font=\small\sffamily\bfseries] at (\x+1.73,2.43) {\label};
}
\foreach \x/\a/\b/\c/\d in {0/1/8/7/2,3.95/3/6/4/5} {
 \foreach \u/\v/\w in {.97/\a/\c,2.49/\b/\d}{
  \draw[thick,deep!35] (\x+\u,1.79)--(\x+\u,1.03);
  \foreach \z/\num in {1.79/\v,1.03/\w}
   \node[circle,draw=deep,fill=white,minimum size=5.9mm,inner sep=1pt] at (\x+\u,\z) {\num};
  \node[deep] at (\x+\u,.35) {\pgfmathparse{int(max(\v,\w))}\pgfmathresult};
 }
}
\node[anchor=east] at (-.17,1.79) {Left};
\node[anchor=east] at (-.17,1.03) {Right};
\node[anchor=east] at (-.17,.35) {Later time};
\foreach \x/\y in {.97/1.79,2.49/1.03,4.92/1.79,4.92/1.03}
 \draw[pine,line width=1.1pt] (\x,\y) circle[radius=3.55mm];
\foreach \x in {.97,4.92}
 \draw[rust,line width=1.15pt] (\x-.21,.14)--(\x+.21,.14);
\node[anchor=west,pine] at (7.58,1.79) {$1<3$};
\node[anchor=west,pine] at (7.58,1.03) {$2<4$};
\node[anchor=west,rust] at (7.58,.35) {$7>4$};
\end{tikzpicture}
\caption{Layer order on both arms, with arbitrary admissible
positive birth times. Both ordinary minima favor group 1.
Its early cuts are on different layers. Group 2 wins on the
fold and its winning time $4$ is shared with the right arm.}
\label{groups:pic}
\end{figure}

The rank of a list is the sequence of indices from first
to last. Within each list a tie goes to its smaller index.
The tree is the minimum Cartesian tree, rooted at the first
index, with the intervals on either side treated recursively.
It retains the first index in every consecutive interval
\cite{vui,rmq}. Write $T,R,A$ for the ordinary tree, rank
and times, and $U,S,C$ for their folded counterparts.
Inorder is given. The ordinary rank orders both arms together.
Tree or rank observers cannot compare times between lists.

\subsubsection*{Layouts and support}
On a regular layout of width $k$ let $q=\lfloor m/k\rfloor$.
Use successive groups of $k$ layers from the outside in,
leaving any remainder unobserved. Each gives two separate
ordinary cells in physical order and one folded cell.
For $q\ge2$ the change from $k=1$ to $k=2$ gives the following
dichotomy.
\begin{theorem}\label{groups:all}
For groups aligned in this way, with possibly unequal widths,
all pairs of ranks have positive probability under common
clocks if every width is at least two. Strictly positive
births suffice. If any width is one, some pairs even of trees
are impossible, including with the prescribed ties at zero.
\end{theorem}
Sections~\ref{groups:universal}--\ref{groups:complexity} give the general
criterion, an algorithm linear in $N$ for individual
observations when the ordinary rank is given, and a search
over the tree components of a graph otherwise. With the
ordinary tree on singleton gaps and a folded rank, contiguous
folded cells of arbitrary size give a polynomial problem.
For arbitrary sets, size two still suffices for a polynomial
algorithm but size three allows an NP-complete problem.

\subsubsection*{What remains visible}
Let $P$ be the law with shared clocks and $Q$ the product of
its actual marginals. For a chosen pair of records write
\[
 \alpha_n(\epsilon)=
 \inf\{\E_Q\varphi:0\le\varphi\le1,\quad\E_P\varphi\ge1-\epsilon\},
 \qquad L_n(\epsilon)=-\log\alpha_n(\epsilon).
\]
Reporting sharing has probability $\varphi$. The miss
tolerance is $\epsilon$ and the smallest false positive
probability is $\alpha_n$. Take natural logarithms.
The following statements concern regular layouts at fixed
$k\ge2$, as $q\to\infty$.

\begin{theorem}\label{groups:rate}
For fixed $0<\epsilon<1$, the table gives the leading terms
of $L_n(\epsilon)$ and of the information density
$\log(\dd P/\dd Q)$ in $L^1(P)$, with error little-oh of the
indicated scale. They therefore also give the leading
mutual information. The last entry is singular and described
separately.
\[
\begin{array}{c|ccc}
 & U & S & C \\
\hline
 T & i_k q & j_k q & j_k q\\
 R & l_k q & \rho_k q\log q & \rho_k q\log q\\
 A & l_k q & \rho_k q\log q & \text{see Theorem~\ref{groups:times}}
\end{array}
\]
Here $0<i_k\le\min(j_k,l_k)$, the three finite tree rates
are specified in Section~\ref{groups:tree}, and $0<\rho_k<1$ is
the stationary probability of a shared winning time in a
group. In particular
\[
 0.7097281\le\rho_2\le0.7098527,\qquad
 \rho_k=\frac{2}{k}\left(1+\frac{\kappa}{\log k}
                      +o(1/\log k)\right),
\]
with $\kappa$ the single-cut cost in \eqref{groups:saddle}. The
expansion takes the population limit first.
\end{theorem}

\begin{theorem}\label{groups:reliability}
Let $0\le\epsilon_n\le1/2$ and $t_n=\log(1/\epsilon_n)$,
possibly infinite. The eight nonsingular size estimates of
Theorem~\ref{groups:rate} still hold if $t_n=o(n)$. For the two
trees, and also for the three entries of order $q\log q$,
this condition is necessary. For these four entries, if
$t_n/n\to\infty$ then $L_n$ divided by the stated leading
term tends to zero.
\end{theorem}

The necessity for two trees is the main reason to distinguish
support from dependence. A typical block carries information.
Yet one can make a positive fraction of the line imitate two
independent records at finite log probability cost per site.
Section~\ref{groups:surgery} constructs actual clocks for this purpose.

\begin{theorem}\label{groups:times}
For $(A,C)$ the smallest size is zero exactly when the miss
tolerance is at least the shared probability of no common
positive time. This probability is $e^{-\Theta(n)}$.
At zero tolerance $\alpha_n(0)=e^{-\Theta(n)}$ for this
entry. For the other eight entries $\alpha_n(0)=1$ if the
folded record is discrete, and $\alpha_n(0)\to1$ otherwise.
\end{theorem}

We use regeneration at cuts \cite{PT,Comp} to compute the
shared fraction. At unit width an ordinary rank determines
essentially the whole folded rank. Under grouping it matters
which cut won each cell. The following graph separates this
support question from the probabilities of the winning events.

\subsection{A graph for all pairs}\label{groups-s2}\label{groups:universal}

The first step removes the distribution from the feasibility
problem.

\begin{lemma}[Signed coordinates and zeros]\label{groups:lift}
Every strict order of the $N$ sites, with any initial segment
replaced by zeros, has positive probability. The signed vector
has a positive density almost everywhere. In particular,
distinct sites with positive times do not tie, almost surely.
\end{lemma}
\begin{proof}
By Lemma~\ref{unit:coordinates} the signed slopes have positive
density almost everywhere. Give sites in the initial segment
distinct negative values in the chosen order and all remaining
sites distinct positive values in their order. An open
neighborhood preserves these signs and inequalities. Clamping
then replaces precisely the prescribed segment by zeros.
The density also excludes a tie at positive times.
\end{proof}

A witness can therefore consist of a set of zero sites and a
list of the rest. A site \emph{opens} at its turn. An ordinary
cell opens on its first site. A folded cell opens on the first
of its layers to have both sites open.

\subsubsection*{The graph}
Make a vertex for each ordinary cell. For each observed layer
with both sites observed on the line, draw an edge between
their vertices, colored by its folded cell. Keep loops and
parallel edges. A vertex is \emph{anchored} if it has any site
that is not the end of an edge, including a site whose partner
is unobserved. Call a connected component \emph{tight} if it
is a tree with no anchor. Such a component has at least one
edge. A color is \emph{free} if some layer of that color has
neither site observed on the line.

\begin{lemma}\label{groups:rep}
Choose one site at each vertex as its representative.
In every tight component some edge must have both ends
chosen. Any specified edge can be the only one there.
In every other component double choices can be avoided.
\end{lemma}
\begin{proof}
In a tight component $v$ representatives use the ends of only
$v-1$ edges. To realize a specified double choice, point the
two resulting trees towards its ends, each other vertex using
the site towards the root. With an anchor use its extra site
at the root of a spanning tree. Otherwise reserve a cycle
edge, use one end of it at its vertex and point a spanning
tree of the remaining graph towards that vertex. This includes
a loop and a cycle of length two.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Latex]
\foreach \x/\s in {0/{One layer},4.25/{Two layers},8.5/{Offset cells}}{
 \fill[fog,rounded corners] (\x,0) rectangle ++(3.95,2.55);
 \node[font=\sffamily\bfseries,deep] at (\x+1.975,2.2) {\s};
}
\tikzset{vertex/.style={circle,draw=deep,fill=white,inner sep=2.5pt,minimum size=6.5mm},
 choice/.style={->,line width=1pt,pine},twice/.style={<->,line width=1.1pt,rust}}
\node[vertex] (L) at (1.08,1.36) {$a$};
\node[vertex] (R) at (2.87,1.36) {$b$};
\draw[twice] (L)--(R);
\node[rust] at (1.975,.42) {forced pair};
\node[vertex] (L2) at (5.32,1.36) {$a$};
\node[vertex] (R2) at (7.1,1.36) {$b$};
\draw[choice] (L2) to[bend left=32] (R2);
\draw[choice] (R2) to[bend left=32] (L2);
\node[pine] at (6.225,.42) {no pair yet};
\foreach \x/\s in {9.03/a,9.99/b,10.95/c,11.91/d}
 \node[vertex] (\s) at (\x,1.36) {$\s$};
\draw[choice] (a)--(b);
\draw[twice] (b)--(c);
\draw[choice] (d)--(c);
\node[rust] at (10.475,.42) {one pair suffices};
\end{tikzpicture}
\caption{An arrow points from the cell choosing a site across
its layer to its partner. The middle component can open both
ordinary cells without completing a layer. The path on the
right needs one layer, with a choice of which one.}
\end{figure}

\begin{theorem}\label{groups:criterion}
Every pair of ranks has positive probability if and only if
every tight component contains an edge of every nonfree color.
In this case all pairs occur with all sites positive.
If both families consist of intervals indexed in their
respective orders, with every site of each observed layer
observed on the line, the same criterion characterizes full
support for pairs of trees and for either mixed pair of tree
and rank.
\end{theorem}
\begin{proof}
First open any initial run of free colors in the desired
folded order, using wholly unobserved pairs. If a nonfree
color remains, choose a double edge of its first such color
in each tight component. Otherwise use any edge there.
Open the ordinary vertices in the prescribed order by just
their representatives. The only possible new color is the
next one. Complete the folded order by opening both sites
of one layer per remaining color, then open all unused sites.
Each site belongs to at most one layer, so no unwanted color
is introduced. Any tree can be specified by a suitable rank.

Conversely suppose a tight component misses a nonfree color
$f$. Put all its vertices first in the ordinary order, the
first two in decreasing index order. This forces the second
to have positive time, so every outside vertex is strictly
later than the component. By Lemma~\ref{groups:rep} a layer completes
inside it. Every layer of color $f$ needs at least one outside
vertex. Asking for $f$ first is impossible.

For the interval assertion, a vertex of this component cannot
straddle the middle. It would include a seam, a loop or a
site of an omitted layer. Project both arms to layer indices.
The union of the component's projected intervals is an
interval $J$ by connectedness. Every site there has its
partner in the component, so both copies of $J$ consist of
whole cells in the component. The missed interval $F_f$
lies entirely outside $J$, either nearer the ends or nearer
the middle. In the former case every left endpoint it needs
is strictly to the left of the component in physical order.
Put the component vertices first, in decreasing physical
order. All the required left endpoints are below the last
of them in the resulting tree. In the latter case take the
right vertices in decreasing order and then the left vertices
in increasing order. The interval between the arms lies below
all of them. In each construction complete the rank arbitrarily
and keep only its Cartesian tree. The first two vertices on
the specified chain decrease in index and must split at strictly
different times. Thus a layer of the component must finish
strictly before $f$, contradicting the folded root $f$.
\end{proof}

In particular a matched pair of ordinary cells of width at
least two gives parallel edges. A singleton gives a tight
component of one edge, missing every other color. This proves
Theorem~\ref{groups:all}.

\subsection{Testing one pair of records}\label{groups-s3}\label{groups:algorithm}

Direct the edges of a recorded tree from parent to child.
For a rank use a chain in that order. An opening order
gives the specified record exactly when it respects these
arcs. Ancestors are strict, including all earlier entries
in the case of a rank.

\subsubsection*{An ordinary rank}
Let $r_v$ be the position of cell $v$, starting at one.
Use position zero for sites outside the ordinary record.
For each observed layer $e$ let $d_e$ be the larger position
of its two sites, and define
\[
 h_f=\min_{e\in F_f}d_e,\qquad
 a_f=\max_{g\text{ ancestor of }f} h_g,\qquad \max\varnothing=0.
\]
Call a cell increasing if the entire path from its root to it
increases in index. Roots qualify. Let $z_*$ be the length of
the longest increasing initial segment of the ordinary rank,
zero for the empty list.

\begin{theorem}\label{groups:rank}
Exactly $z$ ordinary cells can be at zero if and only if
$0\le z\le z_*$ and every tight component contains an edge
$e$ of color $f$ satisfying one of
\begin{align}
 & z<d_e,\qquad a_f<d_e, \label{groups:early}\\
 & d_e\le z,\qquad a_f\le z,\qquad f\text{ increasing}.\label{groups:zero}
\end{align}
The full set of possible counts and one witness, if any,
can be found in $O(N)$ time and space. For strictly positive
sites test $z=0$ and do not open any site at zero.
\end{theorem}
\begin{proof}
In any realization choose one first site of each vertex.
Take a double edge from Lemma~\ref{groups:rep}. It is complete
by the later of those two first times. If that time is positive,
all ancestors of its color must be strictly earlier than this
time. An ancestor cannot be born on this same site, which
belongs to a different color. This proves \eqref{groups:early}.
If the later time is zero, that color and all its ancestors
must be at zero. This requires \eqref{groups:zero}.

Choose one such double edge per tight component and orient
the representatives as in the lemma. At zero open the
representatives of the ordinary prefix. Also complete one
available layer of every increasing color with
$\max(h_f,a_f)\le z$, using sites only of those vertices or
unobserved sites. These colors form an ancestor-closed set
and include every forced double color at zero. No other layer
can complete inadvertently, since extra sites used to complete
a layer belong only to it. For the strictly positive variant
start with no openings.

After the prefix, and again after every ordinary opening,
complete all remaining folded cells whose ancestors have
opened and that have an available layer, iterating to exhaustion.
A layer is available when each of its sites is unobserved
or belongs to an open vertex. Complete it by opening any
missing sites in succession. Then open the next ordinary
representative. If this forces a new color at position $d_e$,
its partner must be another representative, as an extra site
would already have completed that color. By \eqref{groups:early}
all ancestors could and did finish by position $d_e-1$.
Finish by opening unused sites.

For each tight component \eqref{groups:early} gives a union of
initial intervals of $z$ and \eqref{groups:zero} a union of final
intervals. Hence at most one forbidden interval per component.
Add one at its left endpoint and subtract one just beyond
its right endpoint. A prefix sum counts obstructions at
each $z$. Compute $h_f$ by scanning layers and $a_f$ and
path flags in a root-first traversal. For realization a queue
needs only one notification per layer end and precedence arc.
The anchored or cyclic components use a spanning tree found
in one pass, excluding a reserved cycle edge. This proves
the bounds, including constructing the witness in site
coordinates.
\end{proof}

\subsubsection*{An ordinary tree}
There is also a search whose nonlinearity is confined to
the tight components. For each such component $K$ designate
one double edge $e$ of color $f$ and one of three cases.
\begin{enumerate}
\item Both representatives are at zero.
\item The first endpoint must open at a positive time after
the parent of $f$, if any.
\item Require the same of the second endpoint.
\end{enumerate}
In the last two cases call that endpoint delayed. It need not
be the later endpoint. Choose all other representatives as
in Lemma~\ref{groups:rep}.

\begin{proposition}\label{groups:branch}
With $b_K$ edges in component $K$, feasibility and a witness
take time
\[
 O\left(N\prod_{K\ {\rm tight}}3b_K\right)
\]
and linear working space. A positive-only search uses two
choices instead of three.
\end{proposition}
\begin{proof}
Open at zero the largest ancestor-closed set of increasing
ordinary vertices excluding delayed vertices. Equivalently
admit a vertex if its path increases and avoids all delayed
vertices. Take the largest analogous folded set with a layer
available at every vertex on the path. If a case 1 demand
fails, discard this branch. Otherwise realize both sets as
in Theorem~\ref{groups:rank}. For positive-only use two empty sets.

The remaining rules are monotone. An ordinary vertex requires
its parent and any delay condition. A folded vertex requires
its parent and at least one available layer. Apply any
enabled rule until all are open or the process stalls.
Open a representative at each ordinary rule, complete an
available layer at each folded rule. Any extra physical
completion before its folded rule is harmless. It can first
occur only on a double edge whose color's parent is already
open by the delay condition. Processing this color's rule
later can only delay its descendants.

Conversely, take first sites from a solution, and in each
tight component choose one double edge among them. Pick case
1 if both sites are zero and otherwise delay the later endpoint.
Both maximal zero sets in that branch include all corresponding
actual zero vertices. Starting from these supersets, the rules
can follow the positive openings of the solution, processing
an ordinary opening before a simultaneous folded one.
Any maximal run includes every such enabled vertex by
monotonicity. This proves completeness. A queue as before
takes linear work per branch.
\end{proof}

A universal layout needs no search. Take an arbitrary linear
extension and apply the rank test. For all singleton gaps and
layers the reverse rule of Section~\ref{unit-s2} is also linear,
regardless of how many components are tight.

\subsection{The complexity of forgetting an order}\label{groups-s4}\label{groups:complexity}

Suppose the ordinary tree uses every gap individually.
The other observer reports a folded ranking, possibly omitting
some layers.

\begin{theorem}\label{groups:sat}
For interval folded cells of arbitrary width, and also for
arbitrary disjoint folded cells of size at most two, the
support problem takes $O(N^3)$ time and $O(N^2)$ space.
With arbitrary cells of size at most three it is NP-complete.
Both statements hold for clamped and for strictly positive
births. The hardness holds also for a folded tree that is
a single chain.
\end{theorem}

\subsubsection*{An ordered choice}
Choose one witnessing layer $e_f$ per folded cell $f$.
Its requirement $D(e_f)$ is the union of the paths from the
ordinary root to its two physical endpoints, including them.
Try each possible length $z$ of an increasing folded prefix
at zero, including zero. For positive births take just zero.
The following two rules are necessary and sufficient.
\begin{itemize}
\item For a prefix witness all of $D(e_f)$ must be increasing
in the ordinary tree.
\item For each later cell $g$, the union of $D(e_f)$ for
strictly earlier cells $f$ cannot contain both sites of
\emph{any} layer of $g$.
\end{itemize}
Necessity uses one layer attaining each minimum. For
sufficiency open the prefix requirements at zero. Then,
stage by stage, open all still missing sites in the next
requirement, parents first, in any such order. The second
rule prevents opening any future cell. Complete the unused
sites in tree order. The witness may be preceded by another
layer of its own cell at the same stage, which does not
change the observation.

Order each cell's choices by layer. Use Boolean variables
encoding that the choice index is at least $j$, with
implications to the preceding thresholds and the two sentinel
values fixed. An arbitrary single choice can be excluded by
a two-literal clause, taking care of the prefix rule.

For the second rule give each observed layer endpoint $v$ a
flag meaning it is required by an earlier stage. For each
earlier cell the choices forcing $v$ form a prefix and/or a
suffix. Indeed the subtree rooted at $v$ is a physical interval
containing $v$. It can meet either copy of the earlier interval
only from one side or throughout, since $v$ is outside both
copies. Reflection reverses the direction on the second
copy. For a set of size at most two the prefix or suffix
description always holds. Thus each forcing condition implies
the flag by at most two binary clauses. For every layer after
the prefix forbid the two flags together. Only implications
into the flags are needed, since they may always be set exactly.

Subtree endpoints and path tests are obtained by two tree
traversals. Scanning all choices for each flag takes $O(N^2)$
time. The resulting 2-SAT instance takes linear time in
its size by implication components \cite{apt}. There are
at most $N+1$ prefix lengths. For positive-only observations
one instance suffices. More generally, fixing a choice for
each noninterval cell of size above two reduces to this case.

\subsubsection*{Separated groups of three}
We reduce satisfiability with at most three literals per
nonempty clause \cite{karp}. Use at least one variable and one
clause. Allocate the following consecutive layers per variable
$i$, in variable order from the outside toward the middle.
\[
 \underbrace{\text{positive occurrences}}_{\text{reverse clause order}}
 \quad v_i\quad
 \underbrace{\text{negative occurrences}}_{\text{clause order}}
 \quad g_i .
\]
Call the left site of $v_i$ the positive literal, the right
site the negative literal. Use exactly twice the number of
layers as physical gaps. The prescribed ordinary tree has
the connector sites on a chain starting at the root,
\[
 g_1^{L},g_1^{R},g_2^{L},g_2^{R},\ldots .
\]
Hang the sites before each connector in its arm's block
as a chain on the outward side of that connector. On the
left, visit the negative positions from the inside out,
then the positive literal and finally the positive occurrences
in clause order. On the right, visit the positive positions
from the outside in, then the negative literal and finally
the negative occurrences in clause order. These are valid
inorder subtrees. Each step removes an extreme of the
remaining interval. Occurrences before a literal on its
chain are dummies.

On the fold, ask for the individual connectors first in
variable order, then the clause cells in clause order,
then the individual variable layers $v_i$ in variable order.
A clause cell consists of its occurrence layers. Number the
cells in reverse of this ranking, so the same requirement is
expressed by a left chain. The variable layers must then be
positive even with clamping.

A satisfying assignment opens all connector pairs in order,
then all dummies and the chosen literal per variable.
Visit the chosen chains by clause, opening every true
occurrence with its dummy already open. This completes each
clause in turn. Open the opposite literals in variable order
and finish the chains. Conversely each clause must have
completed a layer before the first variable pair completed.
Its nondummy endpoint requires the corresponding literal
site. At most one literal site per variable can have opened
by then, so these literals extend to a satisfying assignment.
The reduction is linear with occurrence lists. Membership
in NP follows from Lemma~\ref{groups:lift}. This proves
Theorem~\ref{groups:sat}.

\subsubsection*{Why zeros matter}
For ordinary widths $(2,1,1,2)$ and folded widths $(2,1)$
there are 36 strictly positive rank pairs out of 48. Allowing
zeros gives a 37th. One can obtain these counts by choosing the
unordered set of sites born at zero and permuting the remaining
sites. With width two on both lists at eight gaps, all 48 rank
pairs and all 28 tree pairs occur.

\FloatBarrier
\section{Optimal exponents at fixed width}\label{sec-5}

\subsection{How often the two lists share a time}\label{groups-s5}\label{groups:share}

We now return to the probability law. On two independent
bilateral arrays $x,z$ of log clocks put
\begin{equation}\label{groups:stationary}
 X_j=\sup_{a\le j<b}\frac{x_a-x_b}{b-a},\qquad
 Y_j=\sup_{a\le j<b}\frac{z_b-z_a}{b-a}.
\end{equation}
The sign in $Y$ is due to reading the right arm backwards.
For each successive group of $k$ sites write
\[
 L=\min X_j,\qquad W=\min Y_j,\qquad
 Z=\min\max(X_j,Y_j).
\]
The last minimum runs over the same group. This process
is stationary and mixing under block shifts as a factor of
independent clocks. Let $p(s)=\PP(X_j\le s)=\PP(Y_j\le s)$.

Here and in what follows we use the following bounds from
Sections~\ref{unit-s4}, \ref{unit-s9} and~\ref{unit-s10}. We give the details of
their use to make clear the scales of the errors.
\begin{enumerate}
\item The suprema are attained, finite and positive, with
distinct continuous values within either row. On either
a finite or a bilateral row, at a site with $r$ labels on
either side, restricting the maximum to these labels fails
with probability at most $C e^{-c\sqrt r}$. Indeed, compare
$\lfloor\sqrt r\rfloor$ disjoint pairs straddling the site
at slope $1/\sqrt r$, then bound the chance of an omitted
inversion by $\sum_{a\ge r}a e^{-a/\sqrt r}$. Lemma~\ref{groups:lift}
on the stabilizing windows gives the assertion about ties.
\item Write $w_j$ for the length of the edge attaining $b_j$.
At any integer $h\ge2$, except with probability at most
$2e^{-3(t+h)}$, at most
\begin{equation}\label{groups:short}
 C(t+h+n e^{-ch})
\end{equation}
sites fail $b_j>0,\ w_j\le4h(h+1)$ for $1\le t\le n$.
This is the single-scale bound of Section~\ref{unit-s9},
on the original physical sites, before grouping. Its proof
lists the large absolute log clocks, covers failures with
disjoint intervals of radii up to $h$, and pays for them
with the independent crossing pairs. We need the exponential
exception there, beyond the single-site locality estimate.
\end{enumerate}

\begin{lemma}[Local comparisons]\label{groups:local}
Under conditioning on any events in the raw sample of
negative log probability $o(n)$, the mean total variation
distance of the laws of fixed-length paired blocks from
\eqref{groups:stationary} tends to zero. Blocks may be taken at
any fixed stride. Include any fixed raw neighborhoods and
the grouping operations in the comparison. For independent
races the analogous statement holds with independent
stationary copies. In each case a bounded function of a
fixed block, averaged over disjoint repeated blocks, deviates
from its stationary expectation by a fixed positive amount
with probability at most $e^{-c n}$ for large $n$.
\end{lemma}
\begin{proof}
For a fixed restriction radius, split the windows into
boundedly many disjoint classes, ignoring a bounded number
near ends and seam. Within a class the sum of the conditioned
marginal divergences is at most the event cost, by the
unconditional product law. Pinsker's inequality gives
vanishing mean distance. For an event of cost $\tau=o(n)$
use \eqref{groups:short} with $t=\tau+\sqrt n$, dividing the
exception probability by $e^{-\tau}$. At fixed $h$, only a
proportion $O(e^{-ch})+o(1)$ of physical gaps can now differ
from the radius $4h(h+1)$ version in conditional mean.
A fixed block multiplies this bound by a constant. Let $h$
increase and use stationary locality. This works for two
races by a union bound. For the exponential assertion,
a violating subsequence would give one-sided deviation
events of cost $o(n)$, contradicting the conditional mean
statement.
\end{proof}

\subsubsection*{A probability of equality}
With continuous independent arms the only way $Z=L$ is
for the other arm at the unique minimizer of $X$ to have
already opened. By reflection the analogous event for $W$
has the same probability, and the two events are disjoint
almost surely. Thus
\begin{equation}\label{groups:rho}
 \rho_k:=\PP\{Z\in\{L,W\}\}
       =2\E\,p(L)=2\int_0^1 r_k(v)\,\dd v,
 \qquad r_k(v)=\PP\{p(L)>v\}.
\end{equation}
The one-point probability transform $p(X_1)$ is uniform.
Adding a site strictly decreases the expected minimum.
For example, at a fixed positive slope the new site can be
clean with all earlier sites in the group dirty. Prescribe
decreasing tilted scores on the finite left group, put
all later scores strictly above them, and separate the
outside clocks on both sides. The two infinite tail
conditions have positive probability by summability.
This gives a strict change on a set of positive probability.
Consequently $\rho_1=1$ and $0<\rho_k<1$ for $k\ge2$.

\subsubsection*{Regeneration and the first correction}
Set $x=e^{-s}$ for this expansion and $\lambda=x/(1-x)$.
Condition on the first finishing time to the right of the
cut at zero. In the units of that cut,
\begin{equation}\label{groups:product}
 p(s)=u_\infty,\qquad
 u_h=\int_0^\infty\lambda e^{-\lambda t}
              \prod_{a=0}^{h-1}(1-e^{-t x^{-a}})\,\dd t .
\end{equation}
Conditionally on a clean cut, subtract the last finishing
time on its left from all finishing times on its right.
By exponential memorylessness these residuals are independent
with the original rates. This can be checked on every finite
set given the left clocks. Thus the probability that a second
cut at distance $h$ is clean given the first is $u_h$.
The argument iterates \cite{PT,Comp}. In particular the
chance of simultaneous cuts at any ordered list of sites
is $p(s)$ times the product of the $u_h$ at successive spacings.

We record the scale of $s$ for small $v=p(s)$. The change of
variable $t=E/\lambda$ for a unit exponential $E$ shows
continuity and strict increase of $p$ from zero to one.
Moreover
\begin{equation}\label{groups:saddle}
 -s\log p(s)\ \longrightarrow\
 \kappa=\log 2-\int_{\log 2}^{\infty}\log(1-e^{-u})\,\frac{\dd u}{u}
 \qquad (s\downarrow0).
\end{equation}
This is the single-cut estimate of \cite[Proposition~3.1(v)]{Comp}.
Here $\kappa$ is the small-slope cost. The constant
$\kappa_{\rm sp}$ in \eqref{unit:kappadef} concerns the information
in spacings at width one.

Let $w_h=u_h-v$ in this calculation only. These differences
are positive and
\begin{equation}\label{groups:excess}
 \sum_{h\ge1}h w_h=s+O(s^2),\qquad
 \sum_{h\ge1}w_h=s+O(s^2).
\end{equation}
Indeed $u_1=1-x$. Through $b=\lfloor s^{-1/2}\rfloor$ use
$u_h\le e^{sh(h-1)/2}h!\lambda^{-h}$. The successive ratios
of this bound are $O(\sqrt s)$. From $b$ to $\lceil s^{-2}\rceil$
use $u_b$. Beyond that use the product tail
$w_h\le\sum_{a\ge h}\lambda x^a$.

Write $G_j$ for the probability of no further success for
$j$ sites just after a success, $G_0=1$. Conditioning on the
last success gives
\[
 G_j=1-\sum_{i=1}^j u_i G_{j-i},
 \qquad r_k(v)=1-v B_k(x),\qquad B_k(x)=\sum_{j=0}^{k-1}G_j.
\]
Put $H(z)=1+\sum_{h\ge1} w_h z^h$, $D=H(1)$ and
$R(z)=\sum_{k\ge0}r_k(v)z^k$ with $r_0=1$. Summing gives
\[
 R(z)=\frac{H(z)}{(1-z)H(z)+vz}.
\]
It follows that
\begin{equation}\label{groups:void}
 \left|r_k(v)-(1-v/D)^k\right|\le
                2v\sum_{h\ge1}h w_h .
\end{equation}
Indeed the difference of the series is the product
\[
 \frac{v z}{D}\,
 \frac{H(z)-D}{1-z}\,G(z)\,
 \frac{1-z}{1-(1-v/D)z}.
\]
Here $G(z)=\sum_{j\ge0}G_j z^j=1/((1-z)H(z)+vz)$ has
coefficients bounded by one. The two factors flanking $G$
after the monomial have absolute coefficient sums $\sum h w_h$
and at most two.

For $v=k^{-2/3}$ take disjoint tests for a cut every
$3r$ sites with $r=\lceil C\log^2 k\rceil$. Their truncated
success probabilities are at least $v$ and the total error
of using them is $O(k^{-4})$ by locality with $C$ large.
Thus $r_k(v)=O(k^{-4})$ there and for larger $v$.
Below that cutoff the integrated error in \eqref{groups:void}
is $O(k^{-4/3})$. Put $u=kv$. Uniformly in this range
$D=1+O(1/\log k)$, with $(D-1)\log k\to \kappa$ at each
fixed $u>0$ by \eqref{groups:saddle}--\eqref{groups:excess}. The derivative
of $(1-u/(kD))^k$ in $D$ is bounded by $C u e^{-u/3}$
for large $k$, and tends to $u e^{-u}$ at $D\to1$.
Its integral at $D=1$, before differentiation, is
$k/(k+1)$ up to an exponentially small tail.
Dominated convergence in \eqref{groups:rho} proves the expansion
in Theorem~\ref{groups:rate}.

\subsubsection*{A finite enclosure}
The residual experiment defining $G_j$ uses just the
one-sided sequence of clocks. Decreasing the drift can only
remove clean cuts, so $G_j$ and $B_k$ are nondecreasing
in $x$. We have $B_k(0)=1$, $B_k(1)=k$. Integration by parts
in \eqref{groups:rho}, writing $v(x)=p(-\log x)$, gives
\begin{equation}\label{groups:stieltjes}
 \rho_k=1-\int_0^1 v(x)^2\,\dd B_k(x).
\end{equation}
This also gives $\rho_k>2/(k+1)$ for $k>1$ by the following
comparison using the same recurrence. The identity
\[
 r_j-(1-v)r_{j-1}
   =\sum_{h=1}^{j-1}w_h(r_{j-1-h}-r_{j-h})
\]
has positive right side for $j\ge2$ and $0<v<1$.
Compare with independent gaps and integrate.

\begin{figure}[ht]
\centering
\begin{minipage}{.51\linewidth}
\begin{tikzpicture}[x=.49cm,y=4.6cm,font=\scriptsize]
\foreach \y/\lab in {0/0,.25/25,.5/50,.75/75,1/100}{
 \draw[deep!17] (1,\y)--(12,\y);
 \node[anchor=east] at (.88,\y) {\lab\%};}
\foreach \x in {1,2,...,12} \node[anchor=north] at (\x,-.01){\x};
\node[deep] at (6.5,-.145){layers in each group};
\draw[rust,dashed,thick] plot [domain=1:12,samples=12] (\x,{2/(\x+1)});
\draw[deep,thick] plot[mark=*,mark size=1.25pt] coordinates{
(1,1)(2,.70979)(3,.555798)(4,.458548)(5,.39099)(6,.34110)
(7,.30265)(8,.27205)(9,.24710)(10,.22635)(11,.20882)(12,.19380)};
\draw[deep,line width=1pt] (6,.91)--(7,.91);
\node[anchor=west] at (7,.91){Luce};
\draw[rust,dashed,thick] (6,.81)--(7,.81);
\node[anchor=west] at (7,.81){independent gaps};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.47\linewidth}
\centering\footnotesize
\begin{tabular}{@{}rrr@{}}
\toprule
$k$&Lower&Upper\\\midrule
1&1&1\\
2&.7097281&.7098527\\
3&.5556884&.5559077\\
4&.4583999&.4586965\\
5&.3908087&.3911705\\
6&.3408906&.3413090\\
7&.3024124&.3028808\\
8&.2717945&.2723078\\
9&.2468243&.2473784\\
10&.2260560&.2266477\\
11&.2085024&.2091291\\
12&.1934657&.1941251\\\bottomrule
\end{tabular}
\end{minipage}
\caption{Probability of a surviving time equality. The curve
joins approximate midpoints. The dashed comparison takes
independent gap priorities within each arm, giving $2/(k+1)$.
Both curves concern sharing the underlying draws.}
\label{groups:numbers}
\end{figure}

For the values in Figure~\ref{groups:numbers}, divide
$[0,1]$ into 8192 equal intervals. For the integral in
\eqref{groups:stieltjes} use the two endpoint bounds for $v^2$
times the increment of $B_k$, rounded outwards. At interior
nodes expand the product in \eqref{groups:product} for $h\le12$.
Each signed subset term is
\[
 (-1)^{|J|}\left(1+(1-x)\sum_{a\in J}x^{-a-1}\right)^{-1}.
\]
For $h=12$ and $0\le l\le h$,
\[
 0\le u_h-v\le
 \frac{l!\, x^{h(l+1)+1-l(l-1)/2}}{(1-x)(1-x^{l+1})}.
\]
Indeed bound the missing factors' loss by the sum of their
exponentials, keep $l$ initial factors bounded by $t x^{-a}$
and integrate, dropping $e^{-\lambda t}$. Take the least
such bound. Round subset terms down at mesh $2^{-80}$ and add one mesh width
per nonempty term for the upper bound. Propagate intervals
through the recurrence for $G_j$ and round the final answers
out to multiples of $10^{-7}$.

\subsection{Tree information}\label{groups-s6}\label{groups:tree}

\subsubsection*{The rates}
In $M$ stationary groups let $O_M$ consist of the two ordinary
arm trees and $F_M$ of the folded tree. Reverse the second arm
as needed to read it physically. Let $P_M$ be the pooled rank
of the $2M$ ordinary entries and $S_M$ the folded rank. The
three constants are
\begin{equation}\label{groups:treeconstants}
 (i_k,j_k,l_k)=\lim_{M\to\infty}M^{-1}
 \left(\mi(O_M;F_M),\ \mi(O_M;S_M),\ \mi(P_M;F_M)\right).
\end{equation}
The limits exist and agree with the corresponding limits
of normalized information densities in $L^1$. Replacing a
rank in this display by its time vector leaves its limit
unchanged.

We justify this use of the entropy arguments of
Sections~\ref{unit-s4}, \ref{unit-s5} and~\ref{unit-s8}. Scan each stationary row
from left to right. Push each entry on the increasing stack
of suffix minima, first popping larger entries. The pop
counts encode the tree and conversely, since the stack is
the right spine of each prefix. The count at a site increases
weakly as the past grows, with limiting mean at most one
by the bound of $M$ on total finite pops. Thus the finite
code and the stationary word of counts differ by a nonnegative
vector with expected sum $o(M)$. Its entropy is $o(M)$ by
the concave geometric entropy bound
\[
 \psi(a)=(1+a)\log(1+a)-a\log a
\]
at mean $a$. Apply this to any of the rows $L,W,Z$.
Reversal as an operation on the second tree is deterministic.
The entropy rates of words of any combination of these
counts exist by subadditivity.

For a time row, use its one-point law to form a product
reference, using the same law for $L$ and $W$ when pooled.
Its divergence on $M$ groups is $O_k(M)$. Indeed the
stationary signed site law has divergence $O(kM)$ from
independent signed coordinates with density $e^{-|b|}/2$
by Section~\ref{unit-s4}. The same bound applies to the
two independent arms. Grouping locally preserves a product
reference across groups, and replacing the resulting
one-point marginals by the true marginals can only decrease
divergence. For an order the corresponding reference is
uniform. Take counting measure for the tree codes.

For clarity, the log density against these references,
with or without tree codes, divided by $M$, tends in $L^1$
to the supremum of its normalized means. Indeed the product
of block densities on disjoint subwords is a density against
the long reference. Even for ranks, disjoint internal orders
are independent under a uniform permutation. The true log
density minus this block sum has nonnegative expectation
and lower tail at $-t$ at most $e^{-t}$. The means are
superadditive and bounded above linearly. Integrability
follows from the divergence bound and finite code entropy.
At each fixed block length, the average block log density
converges in $L^1$ by mixing and truncation. This bounds
the limiting negative deviation from the supremum by zero,
and convergence of means gives the assertion. Taking the
joint log density minus the two marginal ones gives the
information-density limit. Replacing codes by their finite
trees costs $o(M)$ in $L^1$ since the logarithmic cost in
either direction is bounded in mean by the conditional
entropy of the extra discrete data.

At any fixed finite binning into successive intervals the
pooled rank and bin totals recover the whole bin word.
Totals cost $O(\log M)$ at fixed bin count. Conditional
entropy of the tree codes given the orders or the times is
subadditive, since shorter orders are readable. Divide by
$M$, then take the infimum over block lengths and refining
binnings. Conditional entropy on a fixed block converges to
that given the real values, by finite code entropy. This
proves the assertion about replacing ranks.

\subsubsection*{From stationary to actual records}
Discard $\lceil\log^4 n\rceil$ groups at either end of the
paired list. The interior couples to the stationary array
except with probability smaller than any power of $1/n$ by
locality. In a rank the omitted positions cost $o(q)$ in
entropy. For trees, the mean spine length on each stationary
arm is $o(q)$. Indeed the event of a new record from either
end over a length tending to infinity has probability tending
to zero by ergodicity and continuity. Joining two consecutive
trees only interleaves the touching spines, with one comparison
bit per step. Treat discarded runs as separate trees of
$O(\log^4 n)$ nodes each and join from left to right,
or insert boundary runs at each side before joining the arms.
The touching spines cost $o(q)$ even with these insertions,
since the new spine length is at most the two old lengths
added. Thus these discrete edits change information densities
by $o(q)$ in $L^1$.

For an exact time row, the boundary estimate needs more than
a count of discarded values. The fine-bin argument of
Section~\ref{unit-s8} applies before any grouping. On
half-open bins of width $n^{-20}$ one may replace all signed
entries independently and uniformly inside their bins,
conditionally on the bin vector, with variation error
$O(n^{-3})$. To recall why, outside probability $O(n^{-4})$
all competing slopes are separated from each other and zero
by $n^{-12}$, by conditioning on one unshared endpoint.
The attaining edges form a spanning tree by the recursive
inverse in Lemma~\ref{groups:lift}. On such a box the same witnesses
work throughout, since a log clock relative to a fixed one
moves by at most $n^2 n^{-20}$. The signed density varies
by a factor $1+O(n^{-17})$ by the formula in
Section~\ref{groups:orders} below.

The order and tree records now depend only on bins off the
exceptional boxes. Each time coordinate selects one site or
zero, and selections in that row are disjoint. Thus positive
times have independent uniform positions within their bins
on the good boxes. As in the cited argument, use a flag
for the exceptional boxes and a maximal coupling to return
to the true law. The conditional entropy loss beyond the bins
for a discrete tree is $o(1)$, since its alphabet has log size
$O(n)$ and the flag error is $O(n^{-3})$. A clamped bin
touching zero may be made a separate zero symbol.
Each bin index costs $O(\log n)$ by the geometric bound and
the uniform first-moment bound for positive slopes obtained
from the exponential pair tails. Hence the deleted bin indices
cost $o(q)$. This also gives $o(q)$ loss in $L^1$ for
information densities, since the log density gain from
refining an observation has negative part of mean at most one.
We can now couple on the interior as for the discrete
observations. For a discrete variable conditioned on
coupled observations this costs at most the two error flag
entropies and the error probability times twice its log
alphabet size in conditional surprise, by inserting the flag.
This establishes the transfer at the precision used here.

\subsubsection*{Why the tree rate is positive}
Here is a statistic that requires no timing data. In an
interval of $h=2b+1$ groups ask whether the middle group
wins in \emph{all three} trees, one on each arm and one on
the fold. In the stationary experiment take $v=1/(8kh)$
and $s$ with $p(s)=v$. At any specified site, conditional on
its being clean at $s$, the chance of another clean site in
its arm within this interval is at most
\[
  2khv+2\sum_{a\ge1}(u_a-v)<1/2
\]
for large $h$ by \eqref{groups:excess}. The same pair bound holds
to either side by stationarity. With probability at least
$k(v/2)^2$, on each arm there is just one clean site in the
interval, at the same layer of the middle group. This implies
the desired three wins. Under independent races, the three
stationary rows are independent. Each has middle-win
probability at most $1/(b+1)$, since two such centered wins
cannot be within $b$ groups. Thus the shared lower bound
$1/(256kh^2)$ eventually beats the independent upper bound
$8/h^3$.

Fix one such $h$ and threshold the frequency of this event
on disjoint intervals strictly between the bounds.
Lemma~\ref{groups:local} makes both errors exponentially small
under the two actual sampling laws. Binary data processing
gives $i_k>0$ and record refinement gives
$i_k\le\min(j_k,l_k)$. These estimates are for existence
of a signal. They do not suggest using the large $h$ in this
argument for small samples.

\subsubsection{Rates under conditioning}\label{groups:treecondition}
Suppose a shared raw event $E$ has cost $\tau=-\log P(E)=o(n)$.
Denote conditioning by a subscript $E$. In the tree entries
of Theorem~\ref{groups:rate} the corresponding leading terms still
lower bound $\mi_E$ up to $o(q)$. For two trees we also have
the upper bound, hence
\begin{equation}\label{groups:ttcond}
 \mi_E(T;U)=i_k q+o(q).
\end{equation}
These statements allow a fixed number of omitted physical
sites at the edges, a detail used in Section~\ref{groups:surgery}.

Here are details. At fixed large $h$, take disjoint blocks
of $h$ groups, and trim $\lceil\log^4 h\rceil$ groups at
each end. Keep both arm trees or their pooled order and
the folded tree or order, replacing time data by ranks.
All these restrictions are readable from the actual records.
The versions computed from disjoint internal raw labels,
dropping a boundary label if needed, have a product law
before conditioning. Under conditioning, by Lemma~\ref{groups:local}
and locality the average discrepancy probability between
these versions and the actual restrictions is at most
$\eta_h+o_n(1)$ where $\eta_h$ decreases faster than any
power of $1/h$. The same $\eta_h$ bounds the unconditioned
internal comparison to stationarity.

The joint entropy of the sequence of internal block records,
or of either marginal sequence, equals the sum of unconditioned
block entropies up to $o_n(n)$ at fixed $h$. Indeed, divergence
to the product law is at most $\tau$ and the mean change in
expected negative log block probability is $o_n(1)$ on a
fixed finite support. The cost per block of the discrepancies
above is bounded by binary flag entropies plus
$O((\eta_h+o_n(1))h\log h)$. Apply data processing and take
$n$ large, then $h$ large, using \eqref{groups:treeconstants}.
This proves the lower bounds.

For two trees, recover the full codes from these restrictions
at sublinear cost in the same double limit. Work in physical
order for the ordinary tree, including the join of the two
arms. In any kept interval, the full pop counts exceed or
equal those computed just in the interval. The excess,
including all counts at omitted sites, has sum at most
the number omitted plus the sum of right-spine lengths of
the separate intervals. Indeed the internal counts sum to
interval length minus final stack size. Lemma~\ref{groups:local}
at fixed $h$ and the stationary spine estimate show that
the expected sum divided by $q$ tends to zero in the
double limit. The bound $\psi$ makes the entropy cost per
group vanish. This gives \eqref{groups:ttcond}.

\subsection{Rankings and exact times}\label{groups-s7}\label{groups:orders}

Write superscript $\pm$ for signed records before clamping.
In the signed lists each folded time either agrees with a
specific ordinary time in its two cells, or uses a different
site. Let $J$ be the number of agreeing groups.
Lemma~\ref{groups:local} gives
\begin{equation}\label{groups:match}
 \E_E J=\rho_k q+o(q)
\end{equation}
on every raw event of cost $o(n)$. The distinction between
a time match and an ordinal comparison is important. The
positions of the matches are latent in a pair of rankings.

\subsubsection*{A density budget}
Use independent uniform variables on $[0,1]$ as reference
for the coordinates
$V_j=\tfrac12(1+b_j/(1+|b_j|))$. Denote the conditional
divergence to this reference by $D_E$. For the signed
density in physical coordinates the formula is
\[
 f_b(b)=\frac{(n-1)!\exp(\sum_i y_i)}
 {(\sum_i e^{y_i})^n}\prod_j w_j\ \le\ \prod_j w_j ,
\]
where $w_j$ again denotes a witness length. To see this,
retain one common shift of the log clocks, use the tree
of attaining edges for differences, then integrate that
shift in the product log-clock density. The Jacobian factor
is the product of the lengths. The bound follows by the
arithmetic-geometric mean inequality. Consequently
\begin{equation}\label{groups:cost}
 D_E\le \tau + N\log2 +\E_E\sum_j
                  \big(\log w_j+2\log(1+|b_j|)\big).
\end{equation}
For $\tau=o(n)$ the right side is $o(q\log q)$.
Indeed the maximum log clock in absolute value exceeds $n$
with exponentially small probability and exponential tail
thereafter under this conditioning. Witnesses have length
at most $n$, and Lemma~\ref{groups:local}, or \eqref{groups:short}, shows
that the mean fraction exceeding any large fixed length
or any large fixed absolute slope can be made arbitrarily
small. Truncate first, then divide by $q\log q$. The same
argument shows the expected number of nonpositive sites
is $o(q)$. Sending their counts in each list and the lost
order inside the initial segment costs $o(q\log q)$ in
conditional entropy either way. Signed ranks therefore
suffice at this scale, with clamped times functions of signed
times.

\begin{lemma}\label{groups:matchingcode}
For the signed observations under any raw conditioning of
positive probability,
\[
 \mi_E(R^\pm;S^\pm)
       \ge \E_E\log(J!)-D_E-O_k(q).
\]
For either signed time row against the opposite signed rank,
and hence also for two ranks, the upper bound is
\[
       \E_E J\log q+D_E+O_k(q).
\]
\end{lemma}
\begin{proof}
The reference folded rank is uniform by disjointness and
equal widths, so its entropy under conditioning is at least
$\log(q!)-D_E$. Given the ordinary rank, send for each group
which arm, if any, matches the folded winner. On the $J$
matches the relative order is now known. At most $q!/J!$
rankings remain, proving the first bound.

For the upper bound keep the exact row, in unit coordinates,
and specify all winning physical positions in both rows
by a discrete variable $M$ of entropy $O_k(q)$. Delete
the $J$ repeated coordinates from the opposite row of length
$h$ ($q$ or $2q$). Conditional on $M$, the surviving entries
and the exact row are distinct physical coordinates. Their
mean conditional divergence to independent uniforms is at
most $D_E+\ent_E(M)$. Indeed, compare the joint law of
$(M,V)$ with the product of its $M$ law and independent
uniforms, then project according to $M$. This bounds the
conditional mutual information with the surviving entries.
Their order has at most $h!/(h-J)!$ refinements on restoring
the deleted positions. The log of this number is at most
$J\log q+O(q)$. The chain rule proves the result.
\end{proof}

In particular, since $0\le J\log q-\log(J!)\le q$, all
three rank-scale mutual informations, with the actual
clamping rule, equal $\rho_k q\log q+o(q\log q)$ conditionally
on any event of cost $o(n)$.

\subsubsection*{From information to testing}
For any of the eight nonsingular observations denote the
two records by $D,F$ in this paragraph and the log likelihood
against independent records by $\imath$. Under conditioning,
\[
 \E_E\imath=\mi_E(D;F)
     -\KL(P_{D,F\mid E}\Vert P_{D,F})
     +\KL(P_{D\mid E}\Vert P_D)+\KL(P_{F\mid E}\Vert P_F).
\]
Each divergence costs at most $\tau$. Let $B$ denote the
leading term in the table. For every fixed $\eta>0$ the
shared mass below $(1-\eta)B$ in log likelihood is at most
$e^{-c_\eta n}$ for large $n$. Otherwise the lower-tail
events on a subsequence have cost $o(n)$, contrary to the
conditional information lower bounds. The unconditional
means are $B+o(B)$ and the mean negative part is at most
one. Thus $\imath/B\to1$ in $L^1$ also for the rank entries.
A likelihood threshold gives size at most $e^{-(1-\eta)B}$
when $t_n=o(n)$. Conversely at power bounded away from zero,
some fixed positive mass must be accepted below
$(1+\eta)B$, giving the reverse leading bound. This proves
the nonsingular rates and sufficiency in Theorem~\ref{groups:reliability}.

\subsubsection*{An alternating region}
Fix $0<\delta\le1$, let $d=\lfloor\delta q\rfloor$, and
restrict the outermost $kd+1$ labels at each end, reading
inwards. On both arms require successive log clocks in
$[.5,.55]$, $[-.55,-.5]$, $[.5,.55]$, and so on. The
conditions agree if they share the central label. Bound
the remaining absolute log clocks by $.55+.1a$, where
$a$ is distance to the nearest restricted label. This
event $E$ has cost at most $C_k(d+1)$, since the remaining
tail costs are summable.

In each of the first $d$ groups, every layer has a drop
of at least one on one of its physical arms. Both arms
also have a rising edge in the group since $k\ge2$.
Any slope over such an edge has length at least two if
positive, and is at most $.55+.1$ when it reaches unrestricted
labels. Indeed for either endpoint the excess allowance
$.1a$ is bounded by $.1$ times its distance from the gap.
Thus $C\ge1$ and both $A$ entries are at most $.65$.
There are no matches there.

Under this product conditioning $D_E=O_k(n)$ and the
expected number of nonpositive sites is $O(1)$. Here are
details for the bound uniform in the extent of the alternating
region. All single-clock tails remain bounded by $C e^{-u}$
at absolute height $u$. At an interior site with $r$ labels
on each side choose $\lfloor\sqrt r\rfloor$ disjoint crossing
pairs among the nearest $O(\sqrt r)$ labels, with the left
label having an available high interval and the right label
a low one. Within each stretch of alternating labels at
least half up to rounding have the required sign. A bounded
number of joins changes the count by $O(1)$. Unrestricted
labels allow both intervals with probability uniformly
bounded below. The proof of locality therefore works at
slope $c/\sqrt r$ with $c$ small. The probability of a
nonpositive site is summable in distance to the nearer
end. For the expectation of $\log w_j$ at scale $r$, if
a site has fewer than $r$ labels on one side charge such
sites the trivial $\log n$ bound for $r=\lceil\log^4 n\rceil$.
For the remaining sites sum the locality tails at all smaller
radii and the last tail times $\log n$. The expected positive
and negative log-height costs in \eqref{groups:cost} are bounded
per site by the exponential tails on endpoints, summing
over crossing edges by length.
Consequently the rank code of Lemma~\ref{groups:matchingcode} gives
an upper bound with error $O_k(n)$ also for clamped records.
Away from interfaces the remaining groups have the stationary
local limit, by the same truncation followed by increasing
distance from the restricted labels. Hence
\[
 \mi_E\le (1-\delta)\rho_k q\log q+o(q\log q).
\]

For any law $P'$ on records with density bounded by $e^a$
relative to $P$, a test with miss probability $\epsilon$
has power at least $1-e^a\epsilon$ under $P'$. Binary
data processing gives, for $e^a\epsilon<1$,
\begin{equation}\label{groups:binary}
 L_n(\epsilon)\le
 \frac{\KL(P'\Vert Q)+\log2}{1-e^a\epsilon}.
\end{equation}
Take $P'=P(\cdot\mid E)$ projected to the records.
The numerator costs at most $\mi_E+2\tau+\log2$.
If $t_n\ge b n$ on a subsequence for fixed $b>0$, choose
a fixed $\delta>0$ small enough to have $\tau\le b n/2$.
This proves the necessary loss at rank scale. For
$t_n/n\to\infty$ take $\delta=1$.

\subsubsection*{Two exact time vectors}
Let $p_0$ be the shared probability of no common positive
value. The alternating event at $\delta=1$ gives
$p_0\ge e^{-O(n)}$. The reverse exponential bound follows
from Lemma~\ref{groups:local} and $\rho_k>0$ applied to the
match indicator. Even under clamping a positive shared
value is a null event for independent races. On its
complement the shared law is absolutely continuous relative
to $Q$. Indeed fix a zero pattern and the winning sites.
Every nonzero selected coordinate then comes from a
distinct site. Apply Lemma~\ref{groups:lift} and project. Both
marginals have positive densities on every such face,
including the face consisting of a point. Thus size zero
is possible exactly for $\epsilon\ge p_0$, by absolute
continuity also for the infimum over tests.

At zero tolerance the exact size is
\begin{equation}\label{groups:zeroexact}
 Q\{ C_f\ge \max(A_{f,L},A_{f,R})\ \text{for every } f\},
\end{equation}
where the two $A$ entries are in the matching physical groups.
The inequalities are necessary. For sufficiency disregard
positive ties, a $Q$-null set. In a group with positive $C_f$
place the ordinary minima on distinct layers. Complete one
of these at $C_f$ and all others later. Realize a group with
zero $C_f$ by making all its sites negative. Lemma~\ref{groups:lift}
gives positive density along each such face, so no subset of
positive $Q$-mass in \eqref{groups:zeroexact} can be discarded.
Under $Q$ a violation has positive stationary probability,
so \eqref{groups:zeroexact} is exponentially small by Lemma~\ref{groups:local}.
Conversely in the alternating event no site value is
shared between lists. The projection argument of
Lemma~\ref{groups:matchingcode} with $J=0$ bounds the mutual
information even of both real lists there by $O(n)$.
Use \eqref{groups:binary} with zero misses.

Finally, for a discrete folded record, any fixed ordinary
values on any zero face admit any folded order. Put the
ordinary minima on different layers, then complete one
of these layers at a prescribed time above \emph{all}
ordinary values in each group and delay the other layers.
Take negative entries for each required zero. This construction
has open freedom in every unselected coordinate and in the
positive minima along their face, so the independent law
is absolutely continuous relative to the shared law for
$(A,S)$ and its restrictions. For discrete ordinary records
against $C$ the exact size at zero misses is the $Q$-probability
that both arm vertices of every zero folded cell are
increasing in the ordinary precedence graph. Indeed all
their ancestors must also be zero, and the union of these
paths can be made precisely the ordinary zero set. Put all
other ordinary values in a compatible order below the least
positive folded value, using the same construction as in
\eqref{groups:zeroexact}. This condition is automatic whenever all
$C$ are positive. The excluded probability goes to zero since the chance of even one physical zero is at
most $\sum_{j=1}^{n-1}\binom nj^{-1}=O(1/n)$ by uniformity at
slope zero. This proves Theorem~\ref{groups:times}.

\subsection{How the tree rate can be lost}\label{groups-s8}\label{groups:surgery}

For trees an $O(n)$ change-of-law error is the same size as
the answer. We need two different bounds for an artificial
sample. Its cost per group under common clocks may be large
but must be bounded. Its observed cost per group against
independent clocks must be \emph{small}. We first build
these bounds on a long pair of arms and then insert those
arms at the two ends of an otherwise typical sample.

\subsubsection*{Independent records on a pair of arms}

Here an arm is a separate finite line of $D+1$ labels.
Compute births internally. The right line is read in
reverse for pairing. Keep both ordinary trees separately
and one folded tree on these arms. Write $P_o$ for the
shared experiment on these records and $Q_o$ for its
product of ordinary and folded marginals. Raw clocks on
the two arms are independent in either construction.

\begin{lemma}\label{groups:arms}
Fix $k\ge2$. For each sufficiently large integer $H$ and
any $M\ge3$, let
\[
 L=Hk,\quad p=L+k,\quad D=Mp-k.
\]
There is a law on the raw clocks of the two arms inducing
independent ordinary and folded records $R_o$ such that
\begin{enumerate}
\item its raw density relative to independent clocks is
at most $\exp(C_H M)$,
\item each record marginal can also be obtained under raw
density at most $\exp(\gamma_H M)$, with $\gamma_H/H\to0$.
\end{enumerate}
All these raw constructions keep the absolute log clocks
bounded by a constant depending only on $H,k$, and all
internal births above another positive constant depending
only on $H,k$.
\end{lemma}

Partition each arm in layer order into $M$ cores of $H$
groups each with one separating group of width $k$
between successive cores. In each separator distinguish
its first layer from the outside, called a break.
On each arm split the labels at these $M-1$ breaks. This
gives a short outermost block of $L+1$ labels and all
other blocks of $p$ labels. Each long block includes
$k-1$ padding gaps from the separator.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.56cm,y=1cm,font=\small]
\foreach \x/\lab in {0/1,7/2,14/3}{
 \fill[fog,rounded corners] (\x-.47,.15) rectangle ++(4.94,1.77);
 \node[font=\sffamily\bfseries\small,deep] at (\x+2,2.25){core \lab};
 \foreach \i in {0,1,2,3,4}{
   \fill[deep] (\x+\i,1.5) circle (1.75pt);
   \fill[deep] (\x+\i,.54) circle (1.75pt);
 }}
\foreach \x in {4,11}{
 \fill[rust!10,rounded corners] (\x+.49,.15) rectangle ++(2.03,1.77);
 \draw[rust,dashed,thick] (\x+.5,-.08)--(\x+.5,2.15);
 \node[rust,anchor=north] at (\x+.5,-.1){break};
 \foreach \i in {1,2}{
  \fill[pine] (\x+\i,1.5) circle (1.75pt);
  \fill[pine] (\x+\i,.54) circle (1.75pt);
 }}
\foreach \a/\b in {0/4,5/11,12/18}{
  \draw[deep,thick,->] (\a,1.5)--(\b,1.5);
  \draw[deep,thick,->] (\b,.54)--(\a,.54);
}
\node[anchor=east] at (-.5,1.5){left};
\node[anchor=east] at (-.5,.54){right};
\node[deep] at (9,-.86){layer index increases to the right};
\end{tikzpicture}
\caption{Both arms in layer order. Arrows show physical
order. The shaded cores are schematic, with the intervening
padding shown for $k=3$. The break is the gap across
the dashed line.}
\label{groups:blocks}
\end{figure}

The trees will join across separators that win before any
core group. Fix these orders of comparison on the separators,
indexed by $j=1,\ldots,M-1$ from the outside.
On $j\ge2$, larger $\nu_2(j)$, the exponent of two in
$j$, wins earlier. In any interval the largest such exponent
is unique, since two ties enclose a higher one. Separator
1 comes last on the left and the fold, first on the right.
This specifies all three trees of separators, without
specifying a full rank. It costs little to resolve the
required comparisons since
\begin{equation}\label{groups:depth}
 \sum_{j=1}^{M-1}(1+\nu_2(j))\le 2M.
\end{equation}
We give two constructions, with the same separator trees.

\subsubsection{Low cost on each marginal}\label{groups:cheap}
First force these joins cheaply in an ordinary sample.
In the estimates below $H$ can increase with $k$ fixed.
Let $r=\lfloor H^{1/3}\rfloor$, $s=1/r$. We will have each
break birth in $(s,1.1s)$ and all other gaps dirty at $2s$.
On both arms prescribe the target slopes
\[
 b_j^*=s(1.04+.02\cdot2^{-\nu_2(j)}) \quad (j\ge2)
\]
and on the left and right respectively $1.09s,1.01s$ for
$j=1$. Tolerance $.001s\,2^{-\nu_2(j)}$ suffices for all
the required comparisons, also after taking maxima on
the fold.

For each break use physical indices with the break between
0 and 1. On the $r$ labels on each side prescribe
\[
 y_{1-r}=(r-1)b_j^*,\qquad y_r=-r b_j^*.
\]
From the first label to 0 and separately from 1 to $r$
let the prescribed $y$ decrease by $4/r$ at each step.
Put each clock in a box of radius $10^{-4}s\,2^{-\nu_2(j)}$
about its prescription. At the actual slope of the edge
$(1-r,r)$ the two extreme scores agree. All intervening
scores on the left are strictly lower and all on the right
strictly higher. The edge slope has the desired accuracy.
At $2s$ the scores within either patch still decrease.

For every exterior label let $a$ be its distance in label
units to the nearest break midpoint or end of the arm.
Impose
\[
 |y|\le\min(3\log H,\ \max(1,a/r)/2),
\]
except at the first and last labels of the arm, placed in
$[2,3]$ and $[-3,-2]$ respectively. All exterior scores
at the candidate break slope are on the required sides
of the common score, which is within $.01$ of zero in
local coordinates. Indeed the label distance from the
break is at least $r$, giving drift at least $s$ per
label against a bound of half this slope, up to the
half-step convention. Other patches and the end labels
are order $H$ away with bounded heights. Thus the edge
really attains the birth.

We verify dirtiness of the other gaps. At $2s$ a gap
just before the patch, within $r/16$ steps of its left
edge, has a label immediately to its left with tilted
score above $-2.7$ and the label at zero has score below
$-2.8$ for large $r$. On the other side label 1 has
score above $2.8$ and a label just beyond the gap has
score below $2.7$. The two outer endpoints similarly
give inversions within $r/16$ of the arm ends.
For every remaining exterior gap use $\lfloor r/32\rfloor$
disjoint crossing pairs of length at most $r/16$, avoiding
the special labels. Under the independent truncations a
left log clock in $[.25,.45]$ and a right one in
$[-.45,-.25]$ have probability bounded below and suffice.
Within one exterior stretch between patches, or between a
patch and the end, the probability of success throughout
is at least $1-O_k(H e^{-c r})>1/2$. Different stretches
use disjoint labels. We condition on success in each,
without a union bound over $M$.

The negative log probability per patch is
$O(r(\log r+1+\nu_2(j)))$. Exterior truncations cost
$O_k(r+1)$ per stretch by the exponential tails, summing
at distances $a$ up to the cap and using $O_k(H)H^{-3}$
beyond it. Thus the total cost is at most
$\gamma_H M$ with $\gamma_H=O_k(r\log r)=o(H)$.
Under this conditioning take the law of the ordinary
trees from one sample and the law of the folded tree
from another, independently. Call their product $R_o$.
This proves the marginal assertion in Lemma~\ref{groups:arms}.
The join rules imply that in either record the separator
tree together with the individual core trees determines
the whole record.

\subsubsection{A common sample for that product}\label{groups:expensive}
We next show how to force \emph{every} collection of such
core trees by common clocks, at cost $C_H M$. Draw the
desired records from $R_o$. In each pair of corresponding
cores use Theorem~\ref{groups:all} and Lemma~\ref{groups:lift} to realize
its two ordinary trees and folded tree together with
strictly positive site times. Take the order of the $2L$ sites
from the proof of Theorem~\ref{groups:all}. Real birth times in
this order can be prescribed on each arm separately, since the
signed births are global coordinates on each line
\cite[Theorem~1.1]{cuts}. Use the physical direction on
each core. Scale the log clocks down and add a decreasing
linear profile of slope one. This applies the same strictly
increasing affine map to all signed births. After shifting
the first log clock to zero the core log clocks can therefore
be taken within $.001$ of
\[
                        0,-1,-2,\ldots,-L.
\]
Only finitely many prescriptions occur at fixed $H,k$.
Keep one per triple with strict positive comparison margins
for all compared sites.

On each full block put its physical peak at the first label
at height zero. Give it a total drop
\[
 V+\xi_j,\qquad V=L+\tfrac78(k-1),\qquad
 \xi_j=.01\,2^{-\nu_2(j)}
\]
if preceded in physical order by break $j$. Use $\xi=0$
if there is no preceding break. This is possible by
adjusting the $k-1\ge1$ padding drops equally, all between
$.85$ and $.90$, and translating the core as needed.
The short block uses its unpadded core with peak zero.
All prescriptions here concern raw log clocks.

A slope internal to a core cannot improve by extension
through padding, since every padding drop is smaller
than every internal adjacent drop. More precisely, the
extended slope is an average of the internal portion,
which already spans the gap, and smaller numbers.
An edge crossing a break is also harmless for these
internal births. Its greatest slope across two neighboring
blocks of label lengths $a,b$ is
\begin{equation}\label{groups:saw}
 \frac{\text{total drop of the second block}}{a+b-1}.
\end{equation}
Indeed this ratio lies between $.4$ and $.6$ for large
$H$. At that slope scores in each block decrease, with
the first score of the first block equal to the last
score of the second. More distant competitors cannot
improve this. Each intervening block shifts the peaks
by its length times the slope, the valleys differing in
drop by at most $O_k(1)$. Equivalently the extreme
ratio over three or more blocks is at most
$(V+.02)/(3(L+1)-1)<.4$ and trimming within the end
blocks cannot raise it above $.4$, by the same tilted
score comparison. All padding births are above $.8$.

For $j\ge2$ both break values are therefore
$(V+\xi_j)/(2p-1)$. For the first break the denominator
is $2p-k$ on both arms. The left numerator is $V+.01$,
the right numerator $L+O(.001)$. The first ratio is
above all regular values and the second below all regular
values. Indeed shortening the denominator changes the
required numerator at a regular slope by between $.4(k-1)$
and $.6(k-1)$, less than $\tfrac78(k-1)-.02$.
The folded maxima thus give precisely the prescribed
separator tree.

To obtain open boxes, vary each log clock by at most
$\eta_H$ times the smaller of the two incident block
boundary weights $2^{-\nu_2(j)}$, using weight one for
a missing boundary. A common $\eta_H>0$ suffices. The
finite core choices have positive margins and the distances
between prescribed slopes at unequal neighboring depth
levels in \eqref{groups:saw} are bounded below by a constant
depending on $H,k$ times the larger weight. Comparisons
at equal depth are irrelevant. All log clocks lie in
a bounded interval depending only on $H,k$. By
\eqref{groups:depth} the product probability of every such
prescription is at least $e^{-C_H M}$. Mixing the raw
laws conditioned on these boxes according to $R_o$
preserves the density bound and yields exactly the
desired product law of the trees. This proves
Lemma~\ref{groups:arms}.

\subsubsection{Joining the two ends to an ordinary middle}\label{groups:middle}

Fix $0<\delta<1$. Choose $M$ so that the number
$D/k=(H+1)M-1$ of groups on each modified arm is
$\delta q+O_H(1)$. Use the outer $D+1$ labels at each
end. All remaining labels form a single middle interval
of length $J=n-2D-2$, a positive fraction of $n$. One
additional group on each arm contains its interface
with the middle. We construct a common condition on the
middle alone, of cost $o(n)$, which works uniformly for
\emph{both} constructions of Lemma~\ref{groups:arms}.

Let $K\ge4$ be a common bound for absolute log clocks in the
outer constructions. Set $d=n^{-1/2}$,
$B=\lceil(4\log n+10K)/d\rceil$, $R_*=2K+10$,
$a=\lfloor R_*/d\rfloor$. Use indices $1,\ldots,J$ within
the middle. Restrict the first $B$ log clocks to
$[K+2,K+3]$, the last $B$ to $[-K-3,-K-2]$ and the others
to $[-2\log n,2\log n]$, with three exceptions:
\begin{align*}
 y_1&\in[K+5,K+6],&
 y_J&\in[-K-6,-K-5],\\
 y_{J-a}&\in[K+R_*+3,K+R_*+4]. &&
\end{align*}
Here $y$ is indexed locally. For large $n$ these restrictions
cost $O_K(B)+o(1)=o(n)$. The left interface gap is clean
at $d$ and the right one is clean at $4d$, by comparing
scores to the worst possible outer values $\pm K$.
At $d$ the exceptional clock at $J-a$ still ranks after
the first right label, since its raw excess is at least
$R_*+3>d(a+1)$.
At $4d$ that excess over even the lowest right height
is at most $2K+R_*+4<4d(a+1)$.

Require in addition that all internal middle gaps be dirty
at $4d$. This costs $o(1)$ more. The two end values give
deterministic inversions within $1/(16d)$ of the ends.
Elsewhere take $\lfloor1/(32d)\rfloor$ disjoint crossing
pairs of length at most $1/(16d)$, discarding the at
most three exceptional pairs. A drop of $1/2$ has
probability bounded away from zero uniformly in these
pairs. This uses only the bounded end bands and the
central truncated law, with any transition going from
the higher to the lower band. A union bound over gaps
now suffices.

Both outer constructions have internal births bounded
away from zero at fixed $H$. Because the two interfaces
are clean at $4d$, all internal births then agree exactly
with those computed separately. Each interface cell has
its minimum at the actual interface and the folded cell
uses the same layer. Thus the left and right interface
vertices are the first two ordinary splits in that order,
and their group gives the first folded split. All other
trees are attached in the prescribed intervals. In the
middle the unused $k-1$ gaps at either end belong to the
interface cells. The omitted sites at the seam stay fixed
in number. This verifies the hypotheses of \eqref{groups:ttcond}.

\begin{proof}[Completion of Theorem~\ref{groups:reliability}]
Let $P'$ be the resulting law of the observed trees under
the product of the common outer construction and the
conditioned middle. Its density relative to $P$ is at most
$\exp(C_H M+o(n))$ by projection. Each of its two marginal
laws has divergence from the corresponding true law at
most $\gamma_H M+o(n)$ by the cheaper construction,
using the identical middle condition. The two outer
records are independent and independent of the middle.
The grafting rule and \eqref{groups:ttcond} therefore give
\begin{align*}
 \KL(P'\Vert Q)
 &=\mi_{P'}(T;U)+\KL(P'_T\Vert P_T)+\KL(P'_U\Vert P_U)\\
 &\le (1-\delta)i_k q+2\gamma_H M+o(n).
\end{align*}
If $t_n\ge b n$ on a subsequence, take $H$ large enough that
$2\gamma_H/(H+1)<i_k/2$, then $\delta>0$ small enough that
$C_H M\le b n/2$. Inequality~\eqref{groups:binary} forces a loss
of at least $\delta i_k/2$ in the limiting upper bound
per group on that subsequence. For $t_n/n\to\infty$ first
take any fixed $\delta<1$ and $H$, then let $H$ increase
and $\delta$ tend to one. The leading rate vanishes.
\end{proof}

\FloatBarrier
\section{Strict information gains from ranking}\label{sec-6}

\subsection{One bit on either side}\label{ranks-s1}

In first-to-last order the lists $(2,1,3)$ and $(2,3,1)$
give the same tree. Gap 2 wins and the two remaining gaps
lie on opposite sides. Can the lost comparison help detect
a common source?
For $k\ge2$ we cannot hope for an outright contradiction
in the aligned ranking model by Theorem~\ref{groups:all}.
We seek instead a strict gain in the testing rate.

\subsubsection*{The complete groups}
To compare all widths use the same convention for the seam.
Recall from Section~\ref{unit-s1} the birth at gap $g$,
\begin{equation}\label{ranks:birth}
 B_g=\max(0,b_g),\qquad b_g=\max_{a\le g<c}\frac{y_a-y_c}{c-a}.
\end{equation}
A maximizing pair is a \emph{witness} for gap $g$. The layer
indexed by $g<n/2$ consists of gaps $g$ and $n-g$.

Use $q=\lfloor(n-1)/(2k)\rfloor$ consecutive groups of $k$
layers, starting at the outside. Leave out the remainder and
any unpaired middle gap. For group $i$ write
\[
 D_i=\{(i-1)k+1,\ldots,ik\},\quad
 L_i=\min_{g\in D_i} B_g,\quad W_i=\min_{g\in D_i} B_{n-g},\quad
 Z_i=\min_{g\in D_i}\max(B_g,B_{n-g}).
\]
The time lists are $A=(L_1,\ldots,L_q,W_q,\ldots,W_1)$ in
physical order and $C=(Z_1,\ldots,Z_q)$ outside in. Their ranks
$R,S$ use smaller list index first in a tie. A rank is the
position in increasing order, starting at one. Their minimum
Cartesian trees $T,U$ have the given lists as inorder, split
at the least rank, and recurse on the two remaining intervals.
Equivalently they report the first position in every subinterval.
All comparisons and ranks are internal to an observer's list.

Let $P$ denote common clocks and $Q$ independent copies for the
two observers. For any reports $G,V$, one from each list, $Q$
is the product of the actual marginal laws. Use natural logarithms.
The information density and its mean under $P$ are
\[
 \surp(G;V)=\log\frac{dP_{G,V}}{d(P_G\otimes P_V)}(G,V),
 \qquad \mi(G;V)=\E_P\surp(G;V).
\]
One report will always be a tree. A rate $a$ means
$q^{-1}\surp\to a$ in $L^1(P)$ as $n\to\infty$ at fixed width.
In particular at any fixed power in $(0,1)$ for detecting common
clocks, the smallest size has negative logarithm $qa+o(q)$.
Indeed, threshold just below $qa$ on the scale $q$, and for
the converse restrict to the event where the log likelihood is
at most $q(a+\eta)$ for any fixed $\eta>0$.

Here are the rates in question, in nats per complete group.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Line $\backslash$ fold & Tree $U$ & Rank $S$ & Times $C$\\
\midrule
Tree $T$ & $i_k$ & $j_k$ & $j_k$\\
Rank $R$ & $l_k$ & &\\
Times $A$ & $l_k$ & &\\
\bottomrule
\end{tabular}
\end{center}
Existence, the equalities in the table and positivity of $i_k$
are inputs from Sections~\ref{unit-s4}--\ref{unit-s6} and~\ref{unit-s8} and
Section~\ref{groups-s6}. For $k=1$ omitting the unpaired seam
costs at most the insertion of one position in the ordinary
ranking, with sublinear tree cost as below. The constants are
those for the stationary arms. We will need only the discrete
records for the strict improvements.

\begin{theorem}\label{ranks:main}
At every fixed integer width $k\ge1$,
\[
                  0<i_k<\min\{j_k,l_k\}.
\]
On either side, one bit of rank information per $h$ disjoint
triples of groups already strictly improves on $i_k$ for every
fixed positive integer $h$. The rule below works without
knowing the width or the law of the winning times.
\end{theorem}

At width one the inequalities follow already from
Theorem~\ref{unit:introinfo}. The argument below works at every
fixed width and quantifies the benefit of partial reports.
We do not order $j_k$ and $l_k$ at small widths.

\subsubsection*{A bit from ranks}
Normalize rank $a$ in a list of length $m$ to $(a-1/2)/m$.
Enumerate all half-open dyadic cubes in $[0,1)^p$ starting
at depth one, first by depth and then by lexicographic order
of their lower corners. Use $p=2$ on the line, $p=3$ on
the fold. Start the numbering at one. Divide the groups into
successive disjoint triples. On triple $jh$, $j\ge1$, send
one bit indicating membership in cube
\begin{equation}\label{ranks:schedule}
                    1+\nu_2(j),
\end{equation}
where $\nu_2(j)$ counts factors of two. On the line take the
normalized pooled ranks of the first left and last right entries
of the triple, indexed outside in. On the fold take all three
normalized ranks in order. Thus cube 1 is used at odd reports,
cube 2 at reports $2,6,10,\ldots$, and each cube has positive
limiting frequency. Locations and cubes are known to the receiver.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.93cm,y=.85cm]
\foreach \x/\lab in {0/$L$,4.65/$W$}{
  \node[deep,left] at (\x-.64,2.35) {\lab};
  \foreach \i in {1,2,3}{
    \node[fill=fog,rounded corners,minimum width=1.0cm,minimum height=.65cm]
       at (\x+1.3*\i-1.3,2.35) {$\i$};
  }
}
\draw[deep,thick] (-.53,1.82)--(3.14,1.82);
\draw[deep,thick] (4.12,1.82)--(7.8,1.82);
\foreach \x in {0,7.25}{
  \draw[pine,very thick,rounded corners] (\x-.52,1.94) rectangle (\x+.52,2.76);
}
\node[deep,left] at (-.64,.63) {$Z$};
\foreach \i in {1,2,3}{
 \draw[rust,very thick,rounded corners,fill=fog] (1.3*\i-1.82,.22)
     rectangle (1.3*\i-.78,1.04);
 \node at (1.3*\i-1.3,.63) {$\i$};
}
\node[anchor=west,rust] at (3.97,.63) {$(Z_1,Z_2,Z_3)$};
\draw[deep!30] (8.32,-.04)--(8.32,3.14);
\begin{scope}[shift={(9.08,.32)},x=2.2cm,y=2.2cm]
 \fill[pine!19] (0,0) rectangle (.5,.5);
 \draw[deep] (0,0) rectangle (1,1) (.5,0)--(.5,1) (0,.5)--(1,.5);
 \fill[pine] (.34,.19) circle[radius=2pt];
 \node[below,deep] at (.5,0) {\small rank of $L_1$};
 \node[above,deep] at (.5,1) {\small vertical rank of $W_3$};
\end{scope}
\end{tikzpicture}
\caption{Two alternative reports on a triple. The indices run
inward on both arms, so $W_3$ precedes $W_1$ in physical order.
The first cube on the line asks if both marked ranks lie in the
lower half. We show that some cube works, without assuming the
first one does.}\label{ranks:reportfig}
\end{figure}

\subsubsection*{A richer starting record}
Choose the side $Y=A$ or $C$ to be enriched. Denote the opposite
tree by $\V_q$. Write $\G_q$ for the following report on the
chosen side.
\begin{itemize}
\item Keep the tree. Also keep the depth-$d$ dyadic bin of
each normalized rank, for fixed $d\ge0$. Depth zero adds nothing.
\item Optionally keep all comparisons between entries at group
distance at most $r$, for fixed $r\ge0$. On the line this
includes comparisons across the arms, with distance measured
outside in. Use $r=-1$ to omit these comparisons.
\end{itemize}
On the line replace triples in the reporting rule by blocks
of length $D=\max(3,r+2)$, using $L_1,W_D$ in local group
coordinates. On the fold always use $D=3$. Write $g$ for
the rate of $(\G_q,\V_q)$ and $g_h$ for the rate after sending
the extra bits. The full rate $f$ is $l_k$ on the line and
$j_k$ on the fold.

\begin{theorem}\label{ranks:refine}
Both rates exist. For some $\gamma=\gamma(k,Y,d,r)>0$
independent of $h$,
\begin{equation}\label{ranks:gain}
       \frac{\gamma}{Dh}\le g_h-g\le\frac{\log 2}{Dh},
       \qquad g_h\le f .
\end{equation}
Consequently $g<f$ at every fixed finite resolution.
As $d\to\infty$ the rates $g$ tend to $f$ for any fixed $r$.
\end{theorem}

This is a strict deficit at each finite resolution. We do not
assert a strict improvement at each consecutive depth. Nor do we
give a numerical lower bound for $\gamma$. A useful cube can
have very small frequency in \eqref{ranks:schedule}. The proof also
covers any number of bits up to one per block in an
information sense, including a single bit
(Theorem~\ref{ranks:budget}).

\subsubsection*{Why the two directions differ}
On the line a near coincidence of winners on opposite arms can
reverse a comparison on the fold. On the fold we use three
strictly ordered values $t<u<v$. Across
\[
              (3k-2)v-(3k-1)u+t=0
\]
a witness can change even though every visible comparison
stays fixed. This changes the density of the times. The
direction of the change identifies a particular arrangement
of the opposite trees. The issue is to keep this effect after
integrating out all the unobserved clock values and conditioning
on a whole infinite record. Sections~\ref{ranks:sec:stationary}--\ref{ranks:sec:wall}
do this locally. Sections~\ref{ranks:sec:rate}--\ref{ranks:sec:budget}
turn it into an observation on a finite race.

\subsection{Local geometry and prediction}\label{ranks-s2}\label{ranks:sec:stationary}

\subsubsection*{Two infinite arms}
Use independent iid sequences $(y_i^+)_{i\in\Z}$ and
$(y_i^-)_{i\in\Z}$, with laws $\log E$ and $-\log E$,
respectively, for $E$ unit exponential. Apply the signed formula
\eqref{ranks:birth} on each infinite line, taking a supremum. The
minus sign accounts for reading the second arm backwards.
Use the same groups $D_i$ for all $i\in\Z$, now grouping
the two signed arrays for $L,W$ and their pointwise maximum
for $Z$. A shift of one group or any positive multiple is
mixing, being a factor of an iid shift. The two arm minima
have the same one-point law by reflection.

We recall three facts and detail the regularity needed later.
First, at every gap the supremum is positive and attained.
The probability of a different answer from using only $a$
labels on either side is $O(\exp(-c\sqrt a))$. Indeed one
can use $\lfloor\sqrt a\rfloor$ disjoint pairs across that
gap within distance $2\sqrt a$. Each has probability bounded
away from zero of achieving slope above $1/\sqrt a$.
The probability of an outside pair this steep is bounded by
$\sum_{j\ge a}j\exp(-j/\sqrt a)$. This also proves the
finite version away from the ends.

Second, recall the signed coordinates of Section~\ref{unit-s2}. On an interval of labels, retain
the height at its first label as anchor $a_0$ and use all
internal signed gap values $b$, computed there. The map from
heights to $(a_0,b)$ is a piecewise linear homeomorphism,
Lipschitz in both directions. At the least gap value $p$ split
there, solve in each part, and translate to match
\begin{equation}\label{ranks:split}
 \max_{a\ {\rm left}}(y_a+ap)=\min_{c\ {\rm right}}(y_c+cp).
\end{equation}
This gives the right cross maximum. Internal values larger
than $p$ must come from their own side. Even at a tie a smaller
internal value in the left child would put the prefix before
that gap strictly below the left maximum at $p$, precluding
a cross witness. Use the suffix on the right. This gives
uniqueness, including at ties, and the finitely many linear
constructions agree on overlaps.

For strict gaps with unique witnesses the chosen edges form
a tree on the labels, adding one edge between the two children
at each split. The inverse volume factor is
\begin{equation}\label{ranks:jac}
                J(b)=\prod_g(c_g-a_g),
\end{equation}
where $(a_g,c_g)$ is the witness for gap $g$. In adjacent
height differences the equations, descendants first, are
triangular with new coefficient $c_g-a_g$ on $b_g$.
The density in the new coordinates is therefore $J(b)$
times the product of the original densities at the reconstructed
heights. Both height laws have continuous positive densities
bounded by $C\exp(-c|y|)$. The product is continuous across
every change of witnesses, even when $J$ jumps. For a fixed
window the full density is bounded by
$C'\exp(-c'\|(a_0,b)\|)$, with constants allowed to depend on
the window.

Third, any finite selection of distinct infinite gaps has
an absolutely continuous joint law. Use stabilization in
a countable union of finite windows and the preceding coordinates.
In particular the group times within one list have no ties,
and their one-point distribution functions $F_A$ on either
arm and $F_C$ on the fold are continuous. They assign positive
mass to every open interval in $(0,\infty)$. To see this,
take a finite ramp of constant positive slope in that interval,
allow small perturbations, and exclude steep pairs reaching out
of the ramp as described in Section~\ref{ranks:sec:opening} below.
Consequently a time can almost surely be recovered from its
marginal quantile.

\subsubsection*{What the observer already knows}
Let $\rinf$ denote the stationary reduced record of $Y$.
Use all winners of finite intervals in each row, with the
two arms kept separate if $Y=A$. Add the depth-$d$ bins
of $F_Y$ applied to each time and the indicated comparisons
at distances at most $r$. Thus no infinite pooling of ranks
is needed. Use blocks of $D$ consecutive groups as in
Theorem~\ref{ranks:refine}, indexed by $i\in\Z$ with block 0
starting at group 1.

The opposite trees reveal a bit $X_i$ on each such block.
Write $X=X_0$. In local group coordinates use
\begin{equation}\label{ranks:x}
\begin{array}{ll}
 Y=A & X=\ind\{Z_1=\min_{1\le j\le D} Z_j\},\\[2pt]
 Y=C & X=\ind\{\text{neither arm has its entries in order }3,1,2\}.
\end{array}
\end{equation}
Order $3,1,2$ means group 3 wins on the triple and group 1
wins on the first two. These are queries to the ordinary
trees, including on the reversed arm. Let
\[
 \W=\sigma(\rinf,X_i\colon i<0),\qquad
                    F=\E[X\mid\W].
\]
Use a Borel version in $[0,1]$ on the entire space of discrete
records. Define $V=(L_1,W_D)$ or $V=(Z_1,Z_2,Z_3)$ according
to the chosen side. For cube number $j$ let $B^j$ be the bit
testing membership of the coordinatewise $F_Y(V)$ in that cube.

\begin{proposition}\label{ranks:key}
For either side and every fixed $k,d,r$, some finite $j$
has
\[
                    c_j=\mi(X;B^j\mid\W)>0 .
\]
\end{proposition}

It suffices to find a bounded Borel function $a(V)$ with
$\E[(X-F)a(V)]\ne0$. Indeed, if every $c_j$ vanished,
conditional independence would give zero for all the cube
indicators. Dyadic cubes generate the quantile field and
$\E(X-F)=0$. Uniqueness of finite signed measures and recovery
from quantiles then give zero for every such function.

\subsubsection*{Two strips}
Use the following choices of a linear form $H$, a restriction
$K$, and a sign $\sigma$.
\begin{align}
 Y=A:\quad &H=L_1-W_D,\quad K=\{3/4<L_1,W_D<5/4\},
                      \quad\sigma=1, \label{ranks:stripA}\\
 Y=C:\quad &(u,v,t)=(Z_1,Z_2,Z_3),\quad N=3k-2,\notag\\
            &H=Nv-(N+1)u+t,\quad K=\{3/4<t<u<v<5/4\},
                      \quad\sigma=-1. \label{ranks:stripC}
\end{align}
We show
\begin{equation}\label{ranks:strip}
 \lim_{\epsilon\downarrow0}\frac1\epsilon
 \E\big[\sigma(X-F)\ind_K
       (\ind_{\{-\epsilon<H<0\}}-\ind_{\{0<H<\epsilon\}})\big]>0 .
\end{equation}
For each fixed small $\epsilon$ the weight on $X-F$
is bounded. We use no pointwise values of a conditional
density at a prescribed time.

\subsection{Taking a difference of traces}\label{ranks-s3}\label{ranks:sec:trace}

We first justify cutting the calculation down to finitely many
heights. The other records in the conditioning field will
remain infinite throughout.

\subsubsection*{Discarding long witnesses}
Call $1,\ldots,Dk+1$ the central labels in each arm. Let
$G_R$, for integer $R\ge0$, require every pair straddling any
central gap with a label outside
$[1-R,Dk+1+R]$ to have slope below $1/2$, on both arms.
These events increase to probability one. On $G_R$ one can
use the window alone to determine $K$ and, on $K$, all
coordinates of $V$. Indeed the central gap values truncated
from below at $1/2$ agree in the window and outside calculation,
and both grouping operations commute with that truncation.

\begin{lemma}\label{ranks:tail}
For constants depending on $k,D$, uniformly for
$0<\epsilon<1$,
\[
 \PP(K,\ |H|<\epsilon,\ G_R^c)\le C\epsilon\exp(-cR).
\]
\end{lemma}
\begin{proof}
For each coordinate in $V$ choose the gap supplying it and
the attaining edge. With probability one these edges form
a forest on the disjoint union of the two label sets, by
common finite stabilization and the witness tree construction.
Each edge has slope above $3/4$. Choose also an offending
exterior edge of slope at least $1/2$. Write $m$ for the
greatest of all these lengths. Then $m>R$, and at fixed $m$
there are at most polynomially many choices because each edge
crosses a central gap.

For each choice a leaf height in the selected forest has
coefficient of absolute value at least $1/m$ in $H$. Thus the
strip costs an interval of length at most $2m\epsilon$ in
that height. To retain the tail estimate even if this height
is on a longest edge $(a,c)$, multiply the density by
\[
          \exp\{(y_a-y_c)/2-m/4\}.
\]
This is at least one on the required event. The two tilted
height densities are bounded and integrable, also for the
reflected arm. Integrate the leaf first and then all other
heights. This costs at most $C m\epsilon\exp(-m/4)$ per choice.
Sum and absorb the polynomial.
\end{proof}

\subsubsection*{Stability of the discrete conditioning data}
A change to finitely many heights can alter a few gap values
outside the chosen window. It need not alter any of the
associated discrete data.

\begin{lemma}\label{ranks:stable}
For almost every choice of heights outside a fixed finite
window, on any compact range of the remaining heights only
finitely many gap values can depend on them. On that range
each such value is continuous and can be computed in a finite
window. In each group row there are unchanged values arbitrarily
close to zero arbitrarily far in both directions.
\end{lemma}
\begin{proof}
The exterior heights grow at most logarithmically in absolute
value almost surely by the exponential tail bound. A pair
reaching the fixed window from a gap at distance $m$ has
slope at most $O(\log m/m)$ uniformly over the compact range.
Use the disjoint pairs of the locality argument in the exterior
to beat $1/\sqrt m$ at every sufficiently distant gap, by
summability. For each remaining gap there is almost surely
a positive crossing slope from exterior labels alone. For
example take disjoint pairs with one endpoint far on either
side. Slopes of sufficiently long pairs across this gap are
uniformly smaller. This proves continuity by a finite maximum.
The last assertion follows by ergodicity and the one-point
support, since far values are unchanged. One may first draw
a typical full sample and then vary the finite window, using
a countable exhaustion by compact ranges.
\end{proof}

For any configuration as in Lemma~\ref{ranks:stable}, place an
unchanged smaller value on each side of the finite set of
possibly affected groups, smaller than all their priorities
in the row. These two values shield the affected groups
from all longer interval queries. It suffices to check a finite
list of comparisons and bin boundaries, also for the $X_i$
in the past. Strict inequalities in this list persist in a
neighborhood. In particular $F$ has exactly the same value
on any two configurations giving this same entire discrete
record. No continuity of a conditional expectation in its
record is assumed.

\subsubsection*{Integration at the crossing}
Restrict the expectation in \eqref{ranks:strip} first to $G_0$
or to a layer $G_R\setminus G_{R-1}$, $R\ge1$. Keep the
exterior heights fixed and use the finite coordinates
$(a_0,b)$ on both arms of the window of radius $R$. Partition
by the chosen central gaps supplying $V$, with their arms
specified. Thus $H$ is a linear form in two or three distinct
gap coordinates. Integrate in $H$ instead of the coordinate
supplying $L_1$ or $t$, respectively. The absolute Jacobian
of this last step is one.

The normalized difference on this layer tends to the integral
in all remaining variables of the left trace minus the right
trace at $H=0$. Here and below left means negative $H$.
The integrand includes the two inverse factors \eqref{ranks:jac},
the height densities, the layer and selection indicators,
$\ind_K$ and $\sigma(X-F)$. To justify the assertion we give
the null-set details.

\begin{enumerate}
\item The density bound on a fixed window is integrable after
taking the supremum over $|H|\le1$ in these coordinates.
Exterior heights are integrated with their own product law.
By logarithmic growth, membership in the layer is locally
decided by finitely many inequalities. Equalities at slope
$1/2$ are null on the section. On each full-dimensional
linear piece the slopes are homogeneous linear functions of
the heights and the inverse is homogeneous. The section is a
linear hyperplane. An equation at a nonzero constant cannot
contain that hyperplane. For a pair with exterior endpoints
include those independent coordinates as well. Countably
many pairs and finitely many pieces suffice.
\item On $G_R$ and within $K$, the selected large values
persist as the same gap coordinates in all larger windows.
Apart from the specified relation there are almost surely
no equalities of distinct gap values on the section and
no values at fixed positive thresholds, including the
endpoints of $K$ and nontrivial bin boundaries. In the
original window this follows directly in the $b$ coordinates.
For actual gaps outside the window, adjoin finitely many
heights until the desired gaps stabilize, using
Lemma~\ref{ranks:stable}. With the extra heights included, changing
to the larger signed coordinates is bi-Lipschitz. On the set
in question it takes the section into the same hyperplane in
the selected coordinates. An additional independent equality
has surface measure zero there, and hence also in the
original coordinates. Take the countable union over enlarged
windows. Boundary checks for $K$ use the same argument with
the closed inequalities.
\item On the fold the relation uses three distinct values
and imposes no pairwise tie. On the line the sole possible
tie is $L_1=W_D$. It is between arms, outside the comparison
radius, and absent from the disjoint past blocks. The selection
of $V$ itself does not compare these two entries. Thus the
selection, the whole reduced record, the past and $F$ are
unchanged through either crossing, by Lemma~\ref{ranks:stable}
and the shielding argument. For selections inconsistent in
a neighborhood the contribution is simply zero. The bit $X$
can jump on the line. In either case the finite piecewise
linear formulas give one-sided witness choices almost everywhere
on the section.
\end{enumerate}

These facts give the asserted integration rule by dominated
convergence. In particular it suffices to prove nonnegativity
on every layer and strict positivity on $G_0$. Indeed the
estimate of Lemma~\ref{ranks:tail} is uniform after division by
$\epsilon$. Thus the limits on the finite unions of layers
converge to the limit in \eqref{ranks:strip}.

\subsection{A comparison on the line}\label{ranks-s4}\label{ranks:sec:opening}

In \eqref{ranks:stripA} the two selected coordinates are on
different arms. A change of the volume factor in one arm
would require a linear equality within that arm, independent
of the crossing. Thus the product density has agreeing traces
almost everywhere. The remaining difference is proportional
to $X_--X_+$, where subscripts indicate the two sides.

For the bit to change there has to be a tie between group 1
and a competitor on the fold. The sole possible tie compares
the specified entries of groups 1 and $D$. In that case both
are supplying their folded times. They are compared as
$L_1<W_D$ on the negative side, so $X_--X_+\ge0$. It is one
if the two groups beat every interior group. The common
predictor $F$ cancels.

\subsubsection*{An open piece of the section}
We record a convenient choice of exterior for both proofs.
On the central labels of each arm start with a ramp
$y_i=(1-i)s_0$ where $9/10<s_0<11/10$. Choose $s_0$ away
from the finitely many bin boundaries on the time scale. The
central gaps then all have slope $s_0$. Require each exterior
height at distance $m\ge1$ to the left to be below the least
central height minus 2 plus $m/8$, and each at distance $m$
to the right to be above the greatest central height plus 2
minus $m/8$. This has positive probability by independence,
full support and summable tail errors. For central heights
in a small neighborhood it puts all exterior pairs reaching
across a central gap strictly below slope $1/2$, including
pairs with both endpoints exterior on opposite sides. Thus
$G_0$ holds. The construction at any positive $s_0$, reducing
the slope cutoff and tail allowances accordingly, proves
the one-point support assertion used earlier.

Use the freedom of the central signed coordinates near the
ramp. Put the first left gap of group 1 and the first right
gap of group $D$ at $s_0$. At each of the two layers put its
partner slightly below $s_0$. Put all other central gaps
strictly above $s_0$, choosing distinct values and avoiding
the exceptional sections. Then $L_1=W_D=s_0$, the selected
gaps supply both folded times and all interior groups are
later. This persists on a relatively open patch of the
section, including small common changes of the tied values.
The two anchors may vary as well. The trace difference is
strictly positive there. This proves \eqref{ranks:strip} for the line.

\subsection{A density jump on the fold}\label{ranks-s5}\label{ranks:sec:wall}

Here the opposite bit $X$ is locally constant across the
section. This time the relevant difference is
\begin{equation}\label{ranks:diff}
              (F-X)(J_--J_+),
\end{equation}
times the common positive product of height densities. In
this formula $J$ denotes the product of the two arm factors.
A jump in $J$ can reveal a configuration of the unobserved
ordinary trees.

\begin{lemma}\label{ranks:switch}
In \eqref{ranks:stripC}, at almost every point of the section
with a jump, the three selected gaps are on one arm. In the
central numbering they are $1$, a gap in group 2, and $3k$.
The witness for gap $3k$ changes its left endpoint from
label 1 to label 2 as $H$ increases through zero. All other
witnesses agree, $J_->J_+$, and $X=0$.
\end{lemma}

\begin{proof}
All gap values in either window are distinct at a generic
point of this section. Therefore the recursive splitting
positions do not change. To change a witness at a split of
value $p$, two labels $a<b$ in one child must tie at tilt
$p$ for the extreme in \eqref{ranks:split}. Use the child's
witness tree from an adjacent chamber and follow the path
between them. The equality
\[
             y_a-y_b=(b-a)p
\]
expresses its left side as a signed sum of edge lengths times
their gap values. Each path edge occurs once, each with
nonzero coefficient, and all these gap values exceed $p$.
These are independent coordinates before restricting to
the section. At a generic point any such linear relation
must be proportional to $Nv-(N+1)u+t=0$, since a finite
window admits only finitely many paths and choices.

It follows that $p=t$ and that the path uses exactly the
two edges with values $u,v$ on this same arm. Both edges
belong to the left child, as their gaps precede the split
in group 3. The tie is for a maximum. Call the common
vertex of the two edges $c$. Along any witness edge, at
tilt $t$ the smaller label has strictly greater score since
the edge slope exceeds $t$. If $a<c<b$ the endpoint
scores cannot tie. If $c<a$ the common vertex would exceed
both maxima. Thus $a<b<c$. Comparing the two slopes to $c$
shows
\[
 y_a-y_c=(c-a)u,\qquad y_b-y_c=(c-b)v,\qquad
                     c-b=N(b-a).
\]
If the selected gaps are $g_1,g_2,g_3$, then
$a\le g_1<b\le g_2<c\le g_3$. Indeed the split of value
$u$ must leave the larger edge value $v$ in its right
child, with both $b,c$ still present. In particular
\[
        3k-2=N\le N(b-a)=c-b\le 3k-2,
\]
because $b>g_1\ge1$ and $c\le g_3\le3k$. This forces
$a=1,\ b=2,\ c=g_3=3k,\ g_1=1$. No other split can be
changing, and the right extreme of this split is unique
since its child contains neither of the required edges.

At tilt $t$ the difference between the scores of labels 1
and 2 is $(3k-1)u-(3k-2)v-t=-H$. Thus the negative side
uses the longer witness. If its right endpoint is $e$,
the ratio is $(e-1)/(e-2)>1$. On this arm the first edge
covers every gap of group 1 and the second covers every gap
of group 2. The selected gaps attain their respective lower
bounds. Group 3 has minimum at most $t$. Hence this arm has
order $3,1,2$ and $X=0$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.48cm,y=.90cm,>=Stealth]
 \foreach \start/\end/\msg in {0/2/{Group 1},2/4/{Group 2},4/6/{Group 3}}{
  \fill[fog,rounded corners] (\start+.03,-.82) rectangle (\end-.03,-.22);
  \node[font=\small\sffamily,deep] at ({(\start+\end)/2},-.52) {\msg};
 }
 \foreach \x in {0,...,5}{
   \draw[deep!45] (\x,0)--(\x+1,0);
 }
 \foreach \x in {0,...,6}{
   \fill[deep] (\x,0) circle (2pt);
   \node[deep,above,font=\small] at (\x,.01) {\the\numexpr\x+1\relax};
 }
 \draw[very thick,deep] (0,.64) .. controls (1,2.78) and (4,2.78) .. (5,.64);
 \draw[thick,pine] (1,.64) .. controls (2,1.75) and (4,1.75) .. (5,.64);
 \node[fill=white,text=deep] at (2.5,2.24) {$u$};
 \node[fill=white,text=pine] at (3,1.47) {$v$};
 \foreach \x/\col in {.5/deep,2.5/pine,5.5/rust}{
     \draw[\col,very thick] (\x-.19,-.10)--(\x+.19,-.10);
 }
 \draw[very thick,rust] (0,-.90) .. controls (1,-3.26) and (5,-3.26) .. (6,-.90);
 \draw[dashed,thick,rust] (1,-.90) .. controls (2,-1.99) and (5,-1.99) .. (6,-.90);
 \node[fill=white,text=rust] at (3,-2.67) {$t,\ H<0$};
 \node[fill=white,text=rust] at (3.5,-1.73) {$t,\ H>0$};
\end{tikzpicture}
\caption{The two possible witnesses for the third group at
$k=2$ in the central window. Marked segments are selected
gaps. At $4v-5u+t=0$ the witness of gap 6 changes length
between 6 and 5. Neither of the two upper edges changes.}
\label{ranks:fig:switch}
\end{figure}

In particular \eqref{ranks:diff} is nonnegative. We need two more
facts for strict positivity. The switch must occur on a piece
of positive surface measure, and seeing the whole reduced
record there must still leave open the possibility $X=1$.

\subsubsection*{Opening the switch}
Use the exterior in Section~\ref{ranks:sec:opening}, now
with $D=3$. Start at the central ramps. For almost every
such exterior all outside gap values on each arm are distinct,
with no ties within a folded list outside and no coincidences
with a fixed threshold or $s_0$. Indeed a witness for an
outside gap uses at least one exterior height. Distinct
such slopes have distinct coefficient vectors on the exterior
heights. If a single pair were to win at two gaps, an
intervening score would tie its endpoints at their common
tilt, giving a tie with a different pair. These equalities
form a countable family of null events.

Now fix such an exterior satisfying Lemma~\ref{ranks:stable}.
In a sufficiently small neighborhood of the central ramps
all outside comparisons needed for $\W$, including those
with central entries, stay unchanged. For tree queries
use the same two shielding values as before. All central
folded bins also stay fixed. Thus in this neighborhood the
single strict order $Z_3<Z_1<Z_2$ specifies one and the
same entire record for $\W$, including the past $X_i$.

Write $c=3k$. On one arm prescribe
\begin{equation}\label{ranks:example}
 b_1=u,\quad b_{k+1}=v=u+\delta,\quad
 b_{3k}=t=u-N\delta,\qquad u=s_0,
\end{equation}
for small $\delta>0$. On the gaps $2,\ldots,c-1$ other
than $k+1$, start at a common slope $v+\eta$ and perturb
slightly to distinct slopes, where $0<\eta\ll\delta$.
There are no such extra gaps for $k=1$. Put the other arm's
central gaps strictly below $t$, all near $s_0$.
The inverse of Section~\ref{ranks:sec:stationary} keeps all the
heights in the required neighborhood.

At the split of value $v$ the children are the label intervals
$[2,k+1]$ and $[k+2,c]$. Within each child the tilted scores
at $v$ decrease strictly, first on the common ramp and then
by continuity. Thus the witness is $(2,c)$. With
$\eta$ sufficiently small compared with $\delta$, the scores
from 2 to $c$ are strictly decreasing at both $u$ and $t$,
as seen by first setting $\eta=0$. The witness at $u$ is
$(1,c)$. At $t$ only labels 1 and 2 compete for the left
maximum. They tie by \eqref{ranks:example}. Moving $t$ through
this point gives exactly the switch of Lemma~\ref{ranks:switch}.
The right label is $3k+1$, so on this piece $J_-/J_+=
3k/(3k-1)$. The inequalities persist on a relatively open
subset of the section while varying $u,v$ and both anchors.
Additional accidental ties among the freely perturbed gaps
can be avoided.

Unequal increments above $v$ alone need not give the
required witness. Already at $k=3$ one can obtain $(3,9)$
in place of $(2,9)$. Perturbing a common increment $\eta$
preserves strict decrease within each child at $v$.

\subsubsection*{A second opening with the same record}
Keeping the exterior, prescribe instead the following arm
minima, all near $s_0$, with $p<s<t<u<v$.
\[
\begin{array}{c|ccc}
          &1&2&3\\\hline
 L        &u&p'&t\\
 W        &p&v&s\\\hline
 Z        &u&v&t
\end{array}
                 \qquad p'<t .
\]
In each group take all its gaps close to its listed minimum,
attaining it once. Make the neighborhoods sufficiently small
that the same arm dominates in all pairs in a group. Both
arms fail order $3,1,2$, the first because $p'<t$ and the
second because $p<s$. Here $X=1$ and the strict folded order
has stayed fixed. There is an open set of such central heights,
of positive probability conditionally on the exterior.

Since $\PP(X=1,F=0)=0$, for almost every fixed exterior
this event has zero conditional probability over the
central heights. Thus the value of $F$ on the common record
is strictly positive, including at the first opening.
This step uses the positive volume of the second opening.
An isolated point on the section would give no information
about the predictor. Integrating \eqref{ranks:diff} now gives
strict positivity on $G_0$. With Sections~\ref{ranks:sec:trace}
and~\ref{ranks:sec:opening} this proves \eqref{ranks:strip} and
Proposition~\ref{ranks:key}.

\FloatBarrier
\section{Sparse reports and a local question}\label{sec-7}

\subsection{Rates on an actual race}\label{ranks-s6}\label{ranks:sec:rate}

We give the entropy details for the additional observations,
including the schedule with no finite period. They also explain
why a comparison in the stationary arms suffices in spite of the
joined ordinary tree on the finite line.

\subsubsection*{An editing bound}
For discrete observations on the same space let
\[
             \Delta(G,G')=\ent(G\mid G')+\ent(G'\mid G).
\]
The $L^1$ distance of the two surprises $-\log P_G(G)$ and
$-\log P_{G'}(G')$ is at most $\Delta(G,G')$, by inserting
the joint surprise. This applies also with common extra data,
since conditioning reduces entropy on average. By taking the
difference of marginal and joint surprises, changing one side
at cost $\Delta$ changes the information density by at most
$2\Delta$ in $L^1$. Two finite-alphabet words of length $O(q)$
that disagree in $o(q)$ coordinates in mean have
$\Delta=o(q)$, by coding the error indicators with the binary
entropy bound and then the changed letters.

\subsubsection*{Stationary words}
In $q$ stationary groups take finite row trees separately
and keep the indicated local comparisons and the bins of
the true marginal quantiles. Use the same quantiles for
reporting bits. The differences between this experiment and
the finite race are treated below.

We recall the tree code from Section~\ref{groups-s6}.
Scan along a row maintaining an increasing stack, popping
larger entries before pushing the new value. Record the
number popped at each step. These counts determine the
finite tree and conversely, as the stack is the right spine
of the prefix tree. The count increases weakly with the
extent of the past, with limiting mean at most one by
stationarity and the bound $q$ on total finite pops. The
stationary counts therefore have finite entropy. On a finite
block their excess over the finite counts has mean total
$o(q)$ by Ces\`aro averaging. Its entropy is $o(q)$ by
concavity of the maximum entropy at nonnegative integer
mean $a$, namely
$(1+a)\log(1+a)-a\log a$.
Thus one can replace any of the tree observations by the
stationary count word at $\Delta$ cost $o(q)$.
Likewise boundary conventions for the bounded-range marks
cost only $O(1)$ at fixed resolution.

These stationary words of counts and marks have normalized
surprises converging in $L^1$ to their entropy rates.
For completeness, tile by blocks of any fixed length and
use the product of their true block laws and a remainder
law. The true surprise minus the product surprise has
upper tail at $t>0$ bounded by $e^{-t}$. The normalized
product surprise converges in $L^1$ to the normalized block
entropy by ergodicity of the power shift and truncation.
Subadditivity gives the infimum of these bounds as the
limit of the normalized means. The upper deviation and
hence both deviations from this limit vanish in $L^1$.

For the reports \eqref{ranks:schedule}, blank out every $2^a$th
report, for a fixed integer $a$. The resulting rule is
periodic with period $Dh2^a$ in groups. Apply the argument
to periods, including the other observations in the same
word. Restoring the omitted bits costs at most
$q\log 2/(Dh2^a)$ in conditional entropy. Taking $a$ to
infinity proves existence and $L^1$ convergence for the
full schedule, by the editing bound. Apply the argument
to both marginal and joint words.

\subsubsection*{From quantiles to ranks}
The empirical distribution functions of $L,W,Z$ in the
stationary sample converge uniformly almost surely to their
respective continuous marginal laws. Use the ergodic theorem
on a finite quantile grid and then refine the grid. The two
arms have the same marginal distribution, so the same holds
for their pooled sample. At any fixed depth the fraction of
entries whose normalized ranks give a different bin from
the true quantile then tends to zero in mean. Only a small
neighborhood of finitely many endpoints matters. This
also treats the cubes through each fixed index, and the
remaining sparse tail can again be blanked out.

For the finite race, couple the two halves of the heights
to the two stationary arms, reversing and negating the second.
Omit $\lceil\log^4 n\rceil$ groups at either end of the paired
list. The interior values then agree with probability tending
to one by the locality estimate, including for the clamped
times. The omitted fraction goes to zero. This leaves the
empirical distribution argument valid on the interior, with
the prescribed tie order at zero. The bounded-range comparison
marks and the disjoint opposite bits also incur $o(q)$
expected changes.

For trees use the same coupling and the spine bound in
Section~\ref{groups-s6}. On a stationary row the probability of an
end entry winning against a growing interval tends to zero
by ergodicity and positivity of mass below every positive
time. Consequently both end spines have expected length
$o(q)$. A tree restricted to any interval is readable.
Joining two adjacent trees interleaves their touching
spines with at most one bit per step, and each new spine
has length at most the two old lengths combined. Keep the
omitted intervals as separate trees at cost $O(\log^4 n)$
and join in a fixed order, including the join between the
arms. On a coupling error use the whole trees at cost
$O(q)$ bits. This proves $\Delta=o(q)$ between the actual
tree and the corresponding stationary row trees. It is here
that we account for comparisons between distant arms in $T$.
They need not be locally stable.

Thus the stationary rates just proved are the actual
information-density rates, both before and after reporting.
All reports are read from the chosen ranking, so $g_h\le f$.
The upper bound on $g_h-g$ follows by counting the bits.

\subsubsection*{Approaching the full rate}
For clarity let $Y^q$ denote the chosen time data on a
stationary block and $V^q$ the opposite stationary tree
\emph{code} word. Let $M_d^q$ be the depth-$d$ quantile
word of $Y^q$. Conditional entropy is subadditive in
block length for both conditioning variables. Hence
\begin{align*}
 \inf_d\lim_{q\to\infty}q^{-1}\ent(V^q\mid M_d^q)
 &=\inf_q q^{-1}\inf_d\ent(V^q\mid M_d^q)\\
 &=\inf_q q^{-1}\ent(V^q\mid Y^q).
\end{align*}
The middle infimum over $d$ is a limit under increasing
conditioning fields at fixed $q$, by finite code entropy.
The stationary rank and time rates agree because fixed
bins can be recovered from the rank and bin totals at cost
$O_d(\log q)$. Since $\G_q$ contains the bin
word in the stationary comparison, this proves $g\to f$.

\subsection{Gains from sparse reports}\label{ranks-s7}\label{ranks:sec:budget}

\subsubsection*{Charging the bits once}
Write $m=\lfloor q/D\rfloor$ and let $X_1,\ldots,X_m$ be
the bits of the opposite tree on successive whole blocks,
using the evident shift of the stationary indexing.
For any selected blocks $\mathcal S$ and one bit $B_i$
reported on each of them, the chain rule and data processing
give
\begin{equation}\label{ranks:charge}
 \mi(\V_q;(B_i)_{i\in\mathcal S}\mid\G_q)
 \ \ge\ \sum_{i\in\mathcal S}
     \mi(X_i;B_i\mid\G_q,X_1,\ldots,X_{i-1}).
\end{equation}
Indeed first reduce the opposite observation to all $X_i$,
expand in their order, and only then discard terms and
individual reports. The past in this display prevents a
single piece of evidence from being charged many times.

Use the stationary finite experiment first. For any fixed
cube $j$, the summand with $B_i=B_i^j$ converges to $c_j$
as both distances from the block to the ends go to infinity.
To see this, express it as a difference of two conditional
entropies of $X_i$. After translation the conditioning data
lie between a finite neighborhood of the whole reduced record
with past bits, and that whole record with all past bits.
The same inclusion holds after adding the specified cube bit.
The finite neighborhoods exhaust $\W$, so both entropies
converge. This argument uses the row trees, whose interval
winners are exactly readable on subintervals.

Take a $j$ from Proposition~\ref{ranks:key}. A fraction
$2^{-j}/h$ of all blocks receive that cube asymptotically.
Keeping only their summands in \eqref{ranks:charge} gives the
lower bound in \eqref{ranks:gain} with
\[
                          \gamma=2^{-j}c_j.
\]
Apply Section~\ref{ranks:sec:rate} to transfer the two total rates
back to the finite race. This proves Theorem~\ref{ranks:refine},
and setting $d=0,r=-1$ proves Theorem~\ref{ranks:main}.

\subsubsection*{Even a single extra bit}
At sublinear budgets the preceding edit cost $o(q)$ may
exceed the entire gain. Here is a way to retain a positive
average gain per bit. It uses an independent public design,
so the drawing of the design is outside the report budget.

\begin{theorem}\label{ranks:budget}
Let $1\le b\le m$. Select a uniform $b$-subset of the
$m$ blocks, independently of the clocks. Draw one independent
cube index with probabilities $2^{-j}$, $j\ge1$, putting
the tail beyond $q$ at index one. Use that same cube on
all selected blocks, with the actual normalized ranks.
Write $D_*$ for the public choices and $B_*$ for the $b$
bits. For some $\gamma>0$ as in Theorem~\ref{ranks:refine},
uniformly over these budgets as $q\to\infty$,
\[
 b(\gamma-o(1))\le
     \mi(\V_q;B_*\mid\G_q,D_*)\le b\log 2 .
\]
In particular a deterministic choice with at least this
gain exists for each sufficiently large $q$ and each budget.
\end{theorem}

\begin{proof}
For the good fixed $j$, let $B_i^j$ now denote its bit
on actual ranks at block $i$. It suffices by \eqref{ranks:charge}
and uniform sampling to prove
\begin{equation}\label{ranks:avg}
 \liminf_{q\to\infty} \frac1m\sum_{i=1}^m
   \mi(X_i;B_i^j\mid\G_q,X_{<i})\ge c_j .
\end{equation}
The first conditional entropies sum to
$\ent(X_1,\ldots,X_m\mid\G_q)$. This differs from the
stationary row-tree version by $o(q)$ by the coupling and
editing bounds. Dividing by $m$, it tends to
$\ent(X\mid\W)$ by the neighborhood argument.

For the subtracted terms use just an upper bound.
Retain only the two-sided reduced record within a fixed
neighborhood of the block, the past $X$ bits there and
the bit $B_i^j$. For interior blocks these data are
readable from the conditioning variables, including the
restriction of the joined tree to each arm. Dropping the
other data can only increase conditional entropy.
The average of these upper bounds tends to the stationary
finite-neighborhood entropy with the true quantile bit.
Indeed the alphabets at fixed neighborhood size are finite
and the average coupling error goes to zero, so use
continuity of finite entropy. The bounded number of end
blocks costs $o(m)$. Growing the neighborhood gives the
upper limit $\ent(X\mid\W,B^j)$. This proves
\eqref{ranks:avg}. The public design selects this $j$ with
probability at least $2^{-j}$ eventually, and includes
each block with probability $b/m$. The upper bound is
immediate.
\end{proof}

The one-sided argument in \eqref{ranks:avg} matters. It would
be unsafe to bound the total change in all the subtracted
terms by the entropy of a discarded common key. For
independent fair bits $X_i$ and a single independent fair
key $K$, give $B_i=X_i\mathbin{\mathrm{xor}}K$. Learning
$K$ lowers each $\ent(X_i\mid X_{<i},B_i)$ by one bit.
The total decrease can be arbitrarily larger than the key.
Theorem~\ref{ranks:budget} concerns additional mutual information.
It gives no positive change of the rate per group at $b=o(q)$.

\subsection{How local can the extra report be?}\label{ranks-s8}\label{ranks:sec:local}

There is a version requiring no global ranks. It complements
the fact that no fixed radius gives the full rate.

\begin{corollary}\label{ranks:local}
For fixed $k,Y,d,r$ there is a fixed finite neighborhood and
a question about the relative order inside that neighborhood
which, asked once per $h$ blocks, increases $g$ by at least
$\gamma'/(Dh)$ for every fixed $h$, for some $\gamma'>0$.
The observer need only answer a single bit on each selected
block. With no bins, the rates using just the tree and all
comparisons up to radius $r$ tend to $f$ as $r\to\infty$.
They cannot reach $f$ at any finite $r$.
\end{corollary}

\begin{proof}
Choose a cube with $c_j>0$ and take the normalized ranks
in just the central block and the $a$ blocks on each side,
pooling the arms on the line. Denote the resulting stationary
bit by $B^{j,a}$. Ergodicity, continuity and the null probability
of cube boundaries give $\PP(B^{j,a}\ne B^j)\to0$. Thus
\[
 \mi(X;B^{j,a}\mid\W)\ \longrightarrow\ c_j
\]
by the binary entropy bound. Fix $a$ giving at least $c_j/2$.
Use the question on every $h$th block, blanking incomplete
neighborhoods at the ends. As a periodic local mark it
has the rate and coupling proof of Section~\ref{ranks:sec:rate}.
Equation~\eqref{ranks:charge} gives the gain with $\gamma'=c_j/2$.
The neighborhoods may overlap.

For the second assertion, split the stationary experiment
into consecutive stretches of $r+1$ groups. On each complete
stretch the comparisons alone supply the entire internal rank
including cross-arm comparisons. By subadditivity the conditional
entropy rate of the opposite code is bounded above by its
conditional entropy on one stretch given the internal rank,
divided by the stretch length. This tends to the full-rank
conditional entropy rate, giving the claim by data processing
and Theorem~\ref{ranks:refine}.
\end{proof}

In particular, with no bins there can be no last helpful
increase in the radius. The corollary gives neither a length
for the finite neighborhood nor a guaranteed gain at a
prescribed next radius.

\subsection{From strict loss to a finite certificate}\label{local-s1}

Strict loss at every fixed resolution leaves open a
quantitative question. How many positions must be compared to
lose at most a given amount of information per group?
Keep the lists $A,C$ with the seam omitted as in
Section~\ref{ranks-s1}. For later use on a finite
interval write the signed slope as
\begin{equation}\label{local:birth}
               b_g=\max_{a\le g<c}\frac{y_a-y_c}{c-a}.
\end{equation}
An attaining edge $(a,c)$ is its witness.

One side gives just its tree $V$. Call the other side $Y$.
Allow it its own tree and the following extra observations,
separately or together.
\begin{enumerate}
\item Comparisons between any two entries within $r$ groups,
numbered from the outside on both arms. On the line this
includes comparisons between the arms.
\item The first $d$ binary digits of each normalized rank.
Use half-open bins at depth $d$ on $(a-1/2)/p$ for rank
$a$ in a list of length $p$. The line ranks pool both arms.
\end{enumerate}
Throughout, $k$ is fixed. Define a rate as the limiting mutual
information under common clocks, divided by $q$, in nats.
The comparison law is the product of the true marginals.
By Theorem~\ref{unit:introinfo}, Theorem~\ref{groups:rate} and Section~\ref{ranks-s6}, these rates also give the
optimal negative log false-positive probability per group for
testing against independence at any fixed power in $(0,1)$.

Write $i_k$ for the two-tree rate and $f$ for the rate if
$Y$ gives its entire ranking. It is $l_k$ if $Y$ is the line
and $j_k$ if $Y$ is the fold. Let $g_{r,d}$ be the rate
at radius $r$ and depth $d$, using $r=-1$ to omit all
extra comparisons and $d=0$ to omit bins. In particular
$g_{-1,0}=i_k$.

\begin{theorem}\label{local:main}
For each side and all finite $r,d$, the deficit $f-g_{r,d}$
is positive. There are bounds
\begin{equation}\label{local:result}
 \begin{split}
 f-g_{r,0}&=O_k\big(\log^4(2r)/\sqrt r\big),\qquad r\ge1,\\
 f-g_{-1,d}&=O_k\big((d+1)^4 2^{-d/2}\big).
 \end{split}
\end{equation}
The three rates $i_k,j_k,l_k$ and the finite-resolution
rates $g_{r,d}$ are computable real numbers, uniformly
in the integer parameters. Finite certificates for them
are given below.
\end{theorem}

The strict inequalities, qualitative convergence and existence
of a helpful local bit follow from Sections~\ref{ranks-s6}--\ref{ranks-s8}. The
estimates here concern the population limit at a fixed design,
followed by refinement. We make no assertion about the sharp
powers in \eqref{local:result}. The finite certificates use
entropies of finite blocks and an explicit error, without
needing the constants in the order estimates. They also
give an algorithm to find and certify a local question that
strictly helps at any prescribed finite resolution
(Theorem~\ref{local:question}). The search can be very large.

\subsubsection*{Stationary coordinates and the cost of a block}
We recall the stationary representation of
Sections~\ref{unit-s4}--\ref{unit-s5} and Section~\ref{groups-s6}.
Take two independent doubly infinite lines of heights with
laws $\log E$ and $-\log E$ respectively. The sign accounts
for reading the second arm in reverse. Use \eqref{local:birth}
on each line and group as above. Both slope rows now have
strictly positive values. Take trees separately on $L,W$,
and the tree on $Z$. A line ranking still pools $L,W$.
These stationary rates are the actual rates above.
Within the stationary experiment, times on side $Y$ have
the same rate as full ranks. At fixed depth the stationary
bins use marginal quantiles in place of normalized ranks
as in Section~\ref{ranks-s6}. We use these identifications
throughout.

For $m$ consecutive groups let $D_m$ be the vector of all
$p_m=2km$ individual slopes, with no grouping yet. Form a
countable code $\code_m$ consisting of
\begin{enumerate}
\item $\lfloor mD_m\rfloor$ coordinatewise,
\item the order of the $2k$ slopes inside each group,
\item the three trees on $L,W,Z$ restricted to these groups.
\end{enumerate}
Thus the second part identifies the individual slopes
supplying all grouped times. Let $W_*$ denote the length
of the witness at one stationary gap on one arm, and put
\begin{equation}\label{local:excess}
 \dens=1+\gamma_{\rm E}-\E\log W_*,
 \qquad
 \ex_m=\ent(\code_m)-p_m(\log m+\dens).
\end{equation}
Here $\gamma_{\rm E}$ is Euler's constant and $\ent$ is
Shannon entropy with natural logarithms.

\begin{theorem}\label{local:quant}
The one-arm differential entropy rate in the slope coordinate
is $\dens$. With $\dif$ denoting differential entropy,
\begin{equation}\label{local:sandwich}
 0\le \dif(D_m)-p_m\dens\le\ex_m
                 =O_k\big(\log^6(2m)\big).
\end{equation}
In these units
\[
                 0.616634401<\dens<0.616635220.
\]
\end{theorem}

This last number is a bulk term for ungrouped times. It is
coordinate dependent. None of $i_k,j_k,l_k$ is given by
that numerical interval. Section~\ref{local:numerical} derives
it by integrating a single witness.
Section~\ref{unit-s10} relates the divergence rate of the
full transformed slopes to a sum involving log lengths.
Our main task is to control the finite error at a specified
mesh \emph{even after marking the trees}.

\subsubsection*{How the proof works}
There are two reasons a block can misstate the available
information. Its neighbors know something about it, and
the real times contain more than their bins. Both costs
fit within the single excess \eqref{local:excess}. One additional
charge joins the trees. We derive the certificates and
Theorem~\ref{local:main} first assuming \eqref{local:sandwich}. We then
prove the marked entropy estimate by varying one slope at a
time. A uniform upper bound on how far \emph{every} label
can move when all slopes move together would be too costly
at this mesh.

\subsection{Certificates from one block}\label{local-s2}\label{local:cert}

\subsubsection*{What to charge to a join}
For a row $x=L,W,Z$, let $s_m(x)$ be the expected right
spine length of its tree on $m$ consecutive groups. For
a set of rows $A$ write
\begin{equation}\label{local:spine}
 J_m(A)=\sum_{x\in A}m\psi\big(s_m(x)/m\big),\qquad
 \psi(t)=(1+t)\log(1+t)-t\log t,
\end{equation}
with $\psi(0)=0$. Use $J_m$ without an argument for all
three rows.

\begin{lemma}\label{local:join}
When joining $a$ consecutive blocks of $m$ groups,
the total conditional entropy of the long trees on rows
$A$, given the individual block trees, is at most
$aJ_m(A)$. Moreover $J_m=O_k(\log^4(2m))$.
\end{lemma}
\begin{proof}
Scan a row in group order with the increasing stack, popping
larger entries on each push. The counts of pops encode the
tree and conversely since the stack is the right spine of
the prefix tree. This argument uses the reversed orientation
of $W$ consistently. Global pop counts dominate counts
within blocks. The total excess is at most the sum of the
final spine lengths of the blocks. For a nonnegative integer-valued
variable of mean $t$, the geometric entropy bound is $\psi(t)$.
Concavity gives \eqref{local:spine} by encoding the vector of
excesses. The block trees themselves are readable from
each long tree by interval queries.

For the expectation we recall a locality bound. Restricting
a gap to $h$ labels on either side fails, on either arm,
with probability at most
\begin{equation}\label{local:loc}
 \lambda_h=(1-p)^{\lfloor\sqrt h\rfloor}
          +\sum_{\ell\ge h}\ell e^{-\ell/\sqrt h},
               \qquad p=(1+e^2)^{-1}.
\end{equation}
Use $\lfloor\sqrt h\rfloor$ disjoint pairs across the gap
of length at most $2\sqrt h$ to beat slope $1/\sqrt h$.
Each succeeds with probability at least $p$ by the
logistic difference of log exponentials. Sum the omitted
competitors above this slope. This also gives positivity,
attainment and uniqueness almost surely, the last by
finite stabilization and the continuous heights.

The spine counts the suffix records. For a suffix of
length $b$, use radius $h=\lceil C\log^2(2b)\rceil$
with $C$ large. Select equally spaced groups including
the first, with disjoint windows for the restricted values.
Their minima, or minima of paired maxima, are iid with a
continuous law. The first group must beat this subset
if it wins the suffix. Thus its probability is
$O_k(\log^2(2b)/b)+O_k(b\lambda_h)$, summing to
$O_k(\log^3(2m))$ over suffix lengths. This gives the
claim about $J_m$.
\end{proof}

\subsubsection*{Sharing across the boundary and within a bin}
Set
\[
 A_m=\dif(D_m)-p_m\dens,\qquad B_m=\ex_m-A_m .
\]
Write $V_m$ for the opposite tree or pair of trees on the
block and $Y_m$ for the chosen side's actual time vector.
Let $P_m=\lfloor mY_m\rfloor$.
The $a$ consecutive raw slope blocks have total correlation,
that is, divergence from the product of their block laws,
\begin{equation}\label{local:tc}
      a\dif(D_m)-\dif(D_{am})\le a A_m .
\end{equation}
No discretization enters this bound.

The remaining cost has the following meaning. Given
$\code_m$, consider the independent uniform law on the raw
slope bins in that code, ignoring its other components.
The mean conditional divergence from that reference is
exactly
\begin{equation}\label{local:residual}
       \ent(\code_m)-p_m\log m-\dif(D_m)=B_m .
\end{equation}
This follows by writing the conditional density on each
part of the code, a deterministic partition of $D_m$.
Project to the coordinates supplying $Y_m$, using the
selection stored in the code. These coordinates are
distinct on the chosen side. The projected reference
depends only on $P_m$, even though the selection can
depend on all the raw positions in the group. By the
divergence chain rule and data processing,
\begin{equation}\label{local:extra}
       \mi(V_m;Y_m\mid P_m)
       \le\mi(\code_m;Y_m\mid P_m)\le B_m .
\end{equation}
This use of a selected subvector would fail for both
time lists jointly. A single coordinate can supply the
same winning time to both observers.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[deep!9,rounded corners] (0,0) rectangle (5.65,1.48);
\fill[pine!11,rounded corners] (5.76,0) rectangle (11.41,1.48);
\node[deep] at (2.825,1.07) {$A_m=\mathsf h(D_m)-p_m h_*$};
\node[pine] at (8.585,1.07) {$B_m=\mathsf H(\mathcal M_m)-p_m\log m-\mathsf h(D_m)$};
\node[deep] at (2.825,.47) {Dependence between blocks};
\node[pine] at (8.585,.47) {Information within bins};
\draw[deep,thick] (0,1.61)--(0,1.80)--(11.41,1.80)--(11.41,1.61);
\node[above,deep] at (5.705,1.84) {$\mathcal E_m=\mathsf H(\mathcal M_m)-p_m(\log m+h_*)$};
\end{tikzpicture}
\caption{The unknown block differential entropy cancels.
Both costs can be paid once from the same computable
quantity. Joining the tree shapes costs a separate
$J_m$.\label{local:fig:cancel}}
\end{figure}

\subsubsection*{Two-sided estimates}
Let $T_m,U_m$ be the pair of ordinary trees and the folded
tree on the block. Define
\[
               e_m=\mi(T_m;U_m),\qquad z_m=\mi(V_m;P_m).
\]

\begin{proposition}\label{local:rates}
With $J_m(V)$ using the rows of the opposite tree,
\begin{align}
 e_m-\ex_m &\le m i_k\le e_m+\ex_m+J_m ,\label{local:small}\\
 z_m-\ex_m &\le m f\le z_m+\ex_m+J_m(V). \label{local:large}
\end{align}
For $Y$'s tree with the extra radius and bin marks, replace
$e_m$ in \eqref{local:small} by the one-block mutual information
with $V_m$, including all marks internal to the block.
Add $8\max(0,r)^2\log 2$ to the upper bound to cover all
cross-boundary comparisons.
\end{proposition}

\begin{proof}
For block functions $G_i,H_i$ the difference
$\mi(G^a;H^a)-\sum_i\mi(G_i;H_i)$ is
\[
         \tc(G,H)-\tc(G)-\tc(H).
\]
Here each total correlation refers to the $a$ blocks.
The first dominates either of the other two and is at
most $aA_m$ by \eqref{local:tc}, also for continuous side data.
Thus the absolute difference is bounded by $aA_m$.
All terms are finite by the same bound and the finite
tree alphabet. This identity also follows directly by
the chain rule for relative entropy.

In the tree case split into blocks and use Lemma~\ref{local:join}
to put the long trees back. Any extra mark meeting a boundary
compares entries within $r$ positions on either side of
it, with at most two entries per position. Charge those
bits at each boundary. The bins here are population
quantiles so are already internal. In the time case use
$G_i=Y_m$ and $H_i=V_m$ on the respective blocks. The
only join needed is that of $V$. For the upper bound
apply \eqref{local:extra} and add $A_m+B_m=\ex_m$. For the
lower bound drop to $P_m$. Divide by $a$ and let $a$
increase at fixed $m$.
\end{proof}

\subsubsection*{The histogram argument}
We show \eqref{local:result}. With $m\ge2$, cap each entry of
$P_m$ at $M=\lceil 10m\log(2m)\rceil$. The entropy lost
per entry is $O_k(m^{-8})$. Indeed, $\PP(b_g>u)\le
\sum_{\ell\ge1}\ell e^{-\ell u}$ for $u\ge1$.
A union bound covers any of the grouped times.
For an excess integer over the cap its unconditional
mean is $O_k(m^{-9})$ by summing these tails, so use
$\psi$ on that mean.

Take $a$ consecutive blocks, retaining only comparisons
in neighborhoods of $s$ blocks at a time, with $a$ a
multiple of $s$ and $ms\le r+1$. Each stretch gives
all ranks of $Y$ on it. With the histogram of capped
bins on the stretch we can recover their entire ordered
assignment. This needs at most
$(M+1)\log(2ms+1)$ nats per stretch, also with both
ordinary arms pooled. Apply the lower-bound argument
of Proposition~\ref{local:rates} to the $a$ binned vectors,
then charge for the missing data. Comparing to
\eqref{local:large} gives
\begin{equation}\label{local:hist}
 f-g_{r,0}\le \frac{2\ex_m+J_m}{m}
     +\frac{(M+1)\log(2ms+1)}{ms}+O_k(m^{-8}).
\end{equation}
Use $m=\lceil\sqrt r\,\log^2(2r)\rceil$ and
$s=\lfloor(r+1)/m\rfloor$ for large $r$. This proves
the first bound.

With depth $d$ instead, a quantile bin determines the
capped time bin unless it straddles one of at most $M$
thresholds. The ambiguous bins have total probability
at most $M2^{-d}$ by uniformity of the quantile. They
are known from the bin index. Thus in \eqref{local:hist}
replace the middle term by $2M2^{-d}\log(M+1)$.
Use $m=\lceil 2^{d/2}(d+1)^2\rceil$ to obtain the
second bound. These proofs even allow the chosen
observer to omit its tree in the lower approximation.

\subsection{Finding an informative local question}\label{local-s3}\label{local:effective}

\subsubsection*{Evaluating the certificates}
All inequalities in Proposition~\ref{local:rates} can be
evaluated to any prescribed absolute error by a finite
algorithm. This assertion uses the exact definition
of $\dens$, not a single fixed-precision interval for it.

For a finite set of groups use \eqref{local:loc} with an increasing
integer padding. Given a tolerance, both the error and the
tail of $\E\log W_*$ are effectively bounded. For example
$W_*>2h$ has probability at most $\lambda_h$. The tail
beyond $2h$ is bounded by summation or the integral estimate
in Section~\ref{local:numerical}. The clipped length and all
finite-alphabet probabilities may be computed on the
padded heights by interval subdivision. Truncate the heights
to a large cube using their explicit tails. On a rational
grid of boxes the probabilities are products of exponential
differences, computable by elementary functions. Refine
until the total undecided mass is below tolerance.
The finite strict decisions stabilize almost everywhere
by the piecewise linear coordinates below. Positive ties
between the two lists coming from a shared selected slope
are identified by the selected indices. A formula involving
a marginal quantile uses bisection in the continuous
strictly increasing marginal distribution on $(0,\infty)$.
For certified interval decisions one can search over rational
brackets whose endpoint probabilities strictly straddle the
desired level. Existence follows from the ramp argument
of Section~\ref{ranks-s4}. This avoids an equality test
on computable reals.

For countable bin words cap each coordinate at a large
integer, using the same tail and geometric entropy bound
as in Section~\ref{local:cert} to control the difference of
entropies. After capping, finite entropy is continuous
with an effective modulus, for instance by giving a mismatch
flag and on mismatch sending the symbol. Euler's constant
is computable by harmonic sums with their integral remainder.
Thus one can increase $m$ and the working precision until
the two endpoints of any desired certificate are as close
as required. Theorem~\ref{local:quant} and Lemma~\ref{local:join}
guarantee termination. In particular joint and marginal
tree entropy rates are computable by the same block
argument, with the same dependence and join charges.

\subsubsection*{A question using a bounded interval of ranks}
Here is an application where it is important to know when
to stop. Fix $k,r,d$ and the chosen side. Divide the groups
into blocks of $D=\max(3,r+2)$ groups if the chosen side
is the line, and $D=3$ otherwise. Label the blocks by integers.
Define $X_i$ on block $i$ from the \emph{opposite} trees
as in Section~\ref{ranks-s2}. On enriching the line ask
whether the first group wins on the fold within that block.
On enriching the fold ask whether neither arm has groups
$3,1,2$ in that order of increasing time within the triple.
This order means group 3 wins the triple and group 1 wins
on the first two. Both answers use interval minima.
Let $\mathcal R$ contain the full reduced record on the
infinite chosen side, namely all finite interval winners
in each row together with the prescribed quantile bins and
comparisons. Put
\[
             \mathcal W=\sigma(\mathcal R,X_i\colon i<0).
\]

For a question on the line use the first left and last
right positions of block zero, read outside in. On the
fold take its three positions. In a neighborhood of $2a+1$
blocks centered at zero, form the internal normalized ranks
of these positions, pooling the arms on the line. The question
$B$ is whether this vector belongs to a given half-open
dyadic cube. The existence theorem of Sections~\ref{ranks-s2} and~\ref{ranks-s8}
gives some finite $a$ and cube with
\[
                     \mi(X_0;B\mid\mathcal W)>0.
\]
One cannot certify this simply by testing the conditional
information in a large finite neighborhood. Both entropies
in its difference could decrease with more conditioning.

\begin{theorem}\label{local:question}
A finite search finds such a neighborhood and cube and
a positive rational lower bound $\lambda$ on the conditional
information. Reporting that same bit every $h$th block
improves the rate by at least $\lambda/(Dh)$ simultaneously
for all fixed positive integers $h$.
\end{theorem}

\begin{proof}
Take $m=bD$ groups and let $G_m$ denote the stationary
chosen-side record restricted to them, with internal marks.
Let $X^b$ be the word of the $b$ opposite bits. We claim
\begin{equation}\label{local:questioncost}
 \ent(X_0\mid\mathcal W)\ \ge\
 \frac{\ent(X^b\mid G_m)-\ex_m-J_m-8\max(0,r)^2\log 2}{b},
\end{equation}
and that the bound converges to the left side as $b$ grows.

In a long interval of whole blocks the conditional entropy
of its opposite bits given its reduced record, per block,
tends to $\ent(X_0\mid\mathcal W)$. Apply the chain rule
in order of the opposite bits. At an interior block the
conditioning contains any fixed neighborhood and earlier
bits there, and is contained in the full field after
translation. Finite neighborhoods exhaust the full field,
and end blocks have negligible density. Now divide the
long interval into pieces of $b$ blocks. Bound the joint
entropy of the restricted records and bits below by the
sum over pieces less $\ex_m$ per piece using \eqref{local:tc}.
The restricted records are readable in the long record.
Bound the entropy of the long reduced record above by
the sum of its piece entropies plus the join and comparison
charges. This proves \eqref{local:questioncost}. Its convergence
follows by the same chain rule and the vanishing normalized
charges.

Subtract the entropy of $X_0$ given $B$, the reduced data
internal to a finite centered neighborhood, and all preceding
$X_i$ there. The subtracted term bounds
$\ent(X_0\mid\mathcal W,B)$ from above and decreases to it.
Use the preceding effective evaluations. Enumerate questions,
both window sizes for the bounds, and increasing precisions
by stages, revisiting every question. A positive rational
lower endpoint must eventually appear by existence.

For the final assertion expand the information gained
in all opposite bits in order before dropping all but the
report at each selected position. This leaves a sum of
conditional information terms given the reduced record and
earlier opposite bits. Interior terms converge to the
certified quantity as in the neighborhood argument. The
stationary-to-actual transfer for a periodic finite mark
is that of Sections~\ref{ranks-s6}--\ref{ranks-s8}. The design does
not require a different certificate for each spacing.
\end{proof}

\FloatBarrier
\section{Entropy of a marked interval}\label{sec-8}

It remains to control the price of cutting the stationary
arms into blocks. An endpoint outside a block can certify a
birth inside it. This prevents treating the blocks as
independent. We will first quantify the information in the
signed coordinates alone and then account for the extra
comparisons needed to specify all three trees.

\subsection{Entropy of the signed gap coordinates}\label{local-s4}\label{local:bulk}

The remaining work is to prove Theorem~\ref{local:quant}.
We first calculate the bulk term. On a finite arm of
$N$ labels write $y_a=\sigma\log E_a$, with $\sigma=1$
or $-1$. Use every internal gap in \eqref{local:birth}, allowing
negative slopes and using only these labels. Let $b$ be
the resulting vector and $w_g$ the length of its witness at
gap $g$.

\subsubsection*{Anchor and shape}
Here is the finite change of coordinates from
Section~\ref{unit-s2}. Heights up to common translation
can be recovered from the slopes. Split at the least slope
$t$, solve on both child intervals and translate one child
so that
\[
  \max_{a\ \mathrm{left}}(y_a+at)
  =\min_{c\ \mathrm{right}}(y_c+ct).
\]
This gives the required cross maximum. Any larger internal
slope must be supplied by its own child. For the calculation
a generic configuration suffices. Distinct pairs have
distinct slopes almost surely, and a pair cannot win two
different gaps. Indeed, at a common winning slope the
height of any label between the two gaps, tilted by that
slope, would have to equal the tilted height of both
winning endpoints. The construction works recursively
for every generic list of slopes. The extremes in the
translation rule are unique outside finitely many linear
walls.

On such a piece each join adds a single edge between
the two children. The resulting graph on labels is a tree.
The linear map from heights to one anchor and the edge
differences has absolute determinant one by leaf deletion.
Passing to slopes gives inverse volume factor
$\prod_g w_g$. Write $v$ for the reconstruction with
$v_1=0$. Integrating the translate of $v$ gives density
\begin{equation}\label{local:finite}
 p_N(b)=
 \frac{\Gamma(N)\exp(\sigma\sum_a v_a)}
      {(\sum_a\exp(\sigma v_a))^N}
                 \prod_g w_g .
\end{equation}
This formula also explains why recording changes of
witness can matter for quantization.

The random variable $S_N=\sum_a E_a$ is gamma of shape
$N$ and unit rate. Dividing the exponentials by $S_N$
gives a uniform simplex vector independent of $S_N$,
by the elementary change of variables. It determines
$b$ and is determined by $b$. Given $b$, the anchor is
therefore a translate of $\sigma\log S_N$. Since
$\dif(\log E)=1+\gamma_{\rm E}$, the Jacobian gives
\begin{equation}\label{local:entropyfinite}
 \dif(b)=N(1+\gamma_{\rm E})-
            \dif(\log S_N)-\sum_g\E\log w_g .
\end{equation}
In fact $\dif(\log S_N)=\log\Gamma(N)+N-N\Gamma'(N)/\Gamma(N)$
by integrating the log density. It is $O(\log(2N))$
by Stirling's estimate and the harmonic sum for the
logarithmic derivative.

\subsubsection*{The stationary lower bound}
Put $L_N=\log(2N)$. With a sufficiently large fixed $C$,
every gap at least $C L_N^2$ labels from the ends can
be coupled to its stationary witness with failure
probability $O(N^{-12})$ by \eqref{local:loc}. The finite log
length is at most $\log N$, and the stationary log length
has a finite second moment by \eqref{local:loc}. Cauchy--Schwarz
on failures and the trivial bound at the ends show
\begin{equation}\label{local:bulkfinite}
                 \dif(b)=(N-1)\dens+O(L_N^3).
\end{equation}
Reflection of the labels and negation of heights preserve
lengths, so the same bulk term works on both arms.

For any fixed $u$, write $b^\infty_{[u]}$ for $u$
consecutive stationary slopes on one arm. They have an
absolutely continuous joint distribution by stabilization
in a countable union of finite windows. We claim
\begin{equation}\label{local:blocklow}
                 \dif(b^\infty_{[u]})\ge u\dens .
\end{equation}
Partition the finite vector in \eqref{local:bulkfinite} into
pieces of length $u$ and a remainder. Use subadditivity
of differential entropy. All one-coordinate absolute
first moments are uniformly integrable by the positive
tail bound in Section~\ref{local:cert} and comparison below
with the adjacent height difference. Consequently every
piece entropy is bounded above by a constant depending
only on $u$, by comparison with a product Laplace density.
All finite piece entropies are finite by \eqref{local:entropyfinite}
and the same comparison.

As the distance to the ends tends to infinity the pieces
converge in total variation to the stationary block by
\eqref{local:loc}. Their limiting upper entropy is at most
$\dif(b^\infty_{[u]})$. Indeed the expected negative log
of the Laplace density converges by uniform integrability,
and divergence from it is lower semicontinuous, by the
variational formula over bounded tests. This argument
allows the proposed upper bound to be $-\infty$. Apply
it uniformly away from a fixed end margin by the sequence
criterion. The margin and remainder contribute a vanishing
fraction as $N\to\infty$. Equation~\eqref{local:bulkfinite}
now proves \eqref{local:blocklow}, in particular ruling out
$-\infty$.

Add \eqref{local:blocklow} on the two independent arms for
$u=km$ and use \eqref{local:residual}. This proves both
inequalities in \eqref{local:sandwich}. An upper bound
$\ex_m=o(m)$ also identifies the one-arm entropy rate,
since the two arm entropies agree by reflection (take
$k=1$ to cover every length). We show the stronger
bound in the next two subsections.

\subsection{A slope moves a component}\label{local-s5}\label{local:sections}

Take two independent finite arms, each with $N=km+1$
labels, in the two orientations. Let $b$ now denote their
concatenated signed vector. Use the notation
\[
 L_0=\log(2N),\qquad \delta=1/m .
\]
In estimates the constants can depend on the fixed $k$.
We work for sufficiently large $N$.

\subsubsection*{Code on a finite chamber}
Choose an integer $R$ of order $L_0^2$ as specified
below. Mark the groups except for the first and last
$2R$ groups. Use the following finite-arm record $C$:
\begin{itemize}
\item all bins $\lfloor b_g/\delta\rfloor$ and all witnesses,
\item the internal order in each marked group and the
three trees restricted to the marked interval.
\end{itemize}
The restriction here is a tree built on the interval
itself. This record is a deterministic function of $b$.
Given the edges on an arm, the differences of reconstructed
heights are linear by the tree equations. Prescribing the
winners requires precisely the strict inequalities
\begin{equation}\label{local:wall}
 (c-a)b_g-y_a+y_c>0
    \quad(a\le g<c,\ (a,c)\ne e_g),
\end{equation}
where $e_g$ is the prescribed edge at $g$. The other
constraints are the bin walls, the internal orders and
parent-child inequalities on selected coordinates.
Once the order marks fix the selections these too are
linear. Each non-null cell is convex up to its boundary,
which has probability zero.

Fix a coordinate $j$ and condition on $C$ and every
other coordinate of $b$. Let $I_j$ be its feasible interval
in the bin, and $P_j$ its conditional law there. With
$\uu_{I_j}$ denoting the uniform law on that interval,
\begin{equation}\label{local:slice}
 \ent(C)-p_m\log m-\dif(b)
 \le \sum_j \E\left[
       \log\frac{\delta}{|I_j|}
             +\KL(P_j\Vert\uu_{I_j})\right].
\end{equation}
As in \eqref{local:residual}, the left side is mean divergence
conditional on the record from independent uniforms on
whole bins. Use the chain rule, then condition each term
on all the remaining coordinates by convexity. Splitting
the univariate divergence at the uniform law on its
feasible interval gives \eqref{local:slice}. We estimate the
smooth term first.

\subsubsection*{When the witness graph separates}
Let $e_j=(a,c)$, $w=c-a$. Varying $b_j$ by $\theta$
within $I_j$ amounts, up to common translation, to moving
all heights of one component $A$ of the tree minus
$e_j$ by $w\theta$, taking $A$ to contain $a$. This is
because the other edge differences stay fixed. A component
can be disconnected in the physical order
(Figure~\ref{local:fig:edges}). We need control over long stretches
on which it has constant membership.

\begin{lemma}\label{local:regular}
There are integers $a_0,R,S$ of orders $L_0,L_0^2,L_0^3$
respectively and an event $\mathcal G$ of probability
$1-O(N^{-10})$ with these properties on each arm:
\begin{enumerate}
\item All $|y_i|$ and $E_i$ are bounded by $C_0 L_0$, and
$\max_{u\le N}|\sum_{i\le u}(E_i-1)|\le C_0\sqrt N L_0$.
\item Every gap with at least $a_0$ labels on each side has
$b_g>1/a_0$. Every witness with slope above $1/a_0$
has length at most $R$.
\item For $2S<j<N-2S$, membership in $A$ is constant
on the labels in $[a_0+1,j-S]$ and constant on those in
$[j+S+1,N-a_0]$, possibly with different constants.
\end{enumerate}
\end{lemma}

\begin{proof}
The first estimates follow from the height tails and
the exponential moment of $E_i-1$, whose log is
$O(t^2)$ for $|t|\le1/2$. For example, apply both signs
of $t=L_0/\sqrt N$ at each prefix with a sufficiently
large multiplier in the threshold. Choose $a_0$ a
sufficiently large constant times $L_0$, rounded up.
Use $a_0$ disjoint pairs crossing each eligible gap,
each of length at most $2a_0$, and the success bound
$p$ in \eqref{local:loc}. A union bound gives the lower slopes
except with probability $O(N^{-12})$. Fix
$R=\lceil 20 C_0 L_0 a_0\rceil$. The height bound gives
the length assertion. We may increase the constant in
$a_0$ to have $\lambda_R=O(N^{-12})$.

Consider the maximal central run of gaps with $b_g>1/a_0$
containing all the eligible gaps. Its edges join only
labels of this run, including its two endpoint labels:
an edge reaching farther would also compete across a
bounding gap of smaller slope. They form a connected
tree there by counting edges in a forest. A gap $u$ of
the run whose value is least among run gaps within
distance $R$ is crossed by just its own edge
\emph{in this tree}. Any other crossing run edge would
come from within that distance and offer a larger slope
at $u$. Thus each side of $u$ is connected within the
run. If $u<j$, no edge belonging to the left side can
be $e_j$ since it straddles $j$. Deleting $e_j$ leaves
that side connected. The corresponding assertion on
the right holds for $u>j$.

To find such gaps, take a trial of $9R$ consecutive
interior gaps, each restricted to $R$ labels on either
side. Compare the minima of its first, middle and last
$R$ gaps (three stretches with $3R$ gaps between
successive stretches). They are iid and continuous by
disjointness. With probability $1/3$ the middle minimum
is least. Then the minimum in the \emph{whole} trial
lies outside both end stretches, even if it is in one
of the intervening spaces. It is a radius-$R$ minimum.
In each of the two intervals of length $S$ immediately
to the left and right of $j$, pack at least
$C_1 L_0$ such trials with disjoint padded supports,
choosing $S$ a sufficiently large multiple of $RL_0$
and rounding. For the indicated $j$ they are all in
the central range. For each interval the restricted
trials are independent. Take $C_1$ large and use a
union bound over all $j$ and both sides. On the height
and slope event the restricted and true answers agree
there. Intersecting events gives the stated probability
and the two constant portions.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\node at (2.1,2.13) {\panel{Crossing edges}};
\draw[deep,very thick] (0,0) to[out=75,in=105] (2.8,0);
\draw[white,line width=4pt] (1.4,0) to[out=75,in=105] (4.2,0);
\draw[rust,very thick] (1.4,0) to[out=75,in=105] (4.2,0);
\draw[densely dashed,thick] (1.4,0) to[out=-50,in=230] (2.8,0);
\foreach \i/\x/\c in {1/0/deep,2/1.4/rust,3/2.8/deep,4/4.2/rust}{
\fill[\c] (\x,0) circle (3pt);
\node[below] at (\x,-.05) {\i};}
\node at (2.1,-.88) {$b=(1,3,0)$};
\end{scope}
\begin{scope}[shift={(6.25,0)}]
\node at (2.3,2.13) {\panel{An edge from the fringe}};
\fill[deep!7,rounded corners] (.88,-.45) rectangle (4.91,1.03);
\draw[pine,very thick] (1.15,0) to[out=50,in=130] (2.3,0)
(3.45,0) to[out=50,in=130] (4.6,0);
\draw[deep,very thick] (1.15,0) to[out=58,in=122] (4.6,0);
\draw[rust,very thick] (0,0) to[out=70,in=110] (4.6,0);
\draw[densely dashed,thick] (2.875,-.45)--(2.875,1.78);
\foreach \i in {1,...,5}{
\fill[deep] ({1.15*(\i-1)},0) circle (3pt);
\node[below] at ({1.15*(\i-1)},-.05) {\i};}
\node at (2.3,-.88) {$b=(1,31,30,32)$};
\end{scope}
\end{tikzpicture}
\caption{Left, deleting the dashed edge separates $\{1,3\}$
from $\{2,4\}$. Right, gap 3 is the least in the run of
slopes above 2. Only one edge of the shaded run crosses
it, but the long witness of gap 1 crosses it too. This is
why the separator argument only specifies membership
away from the ends.\label{local:fig:edges}}
\end{figure}

\subsubsection*{The smooth cost}
Conditionally on the other slopes and the record, the
log density along the interval has derivative at the
sampled point, by \eqref{local:finite},
\begin{equation}\label{local:score}
             \sigma w\sum_{i\in A}
                       \left(1-\frac{N E_i}{S_N}\right).
\end{equation}
The derivative is bounded by $2N^2$ everywhere, and
the absolute second derivative by $Nw^2/4$, since it is
$Nw^2$ times a mass fraction times its complement.

There are two useful bounds for a density on an interval
of length $a$ relative to the uniform density there. If
the log density has Lipschitz constant $B>0$, the divergence
is at most $\log(e\max(1,Ba))$. Indeed, integrating
within $1/B$ of a maximum bounds the maximum density
by $e/\min(a,1/B)$. If the log oscillation is at most
$\Delta$, the divergence is at most $\Delta^2/2$.
Exponentially tilt the uniform distribution by $t$ times
the log density ratio, $0\le t\le1$. The divergence
at one is the integral of $t$ times the variance of
that log ratio under the tilt, and this variance is at
most $\Delta^2$.

The first bound costs $O(L_0)$ for every slice, including
the $O(S)$ fringe coordinates. On $\mathcal G$ and for
an interior $j$ as in Lemma~\ref{local:regular}, the sum in
\eqref{local:score} has magnitude
\[
           O(\sqrt N L_0+(S+a_0)L_0)=O(\sqrt N L_0).
\]
Indeed the two constant portions use just prefix sums,
$S_N=N+O(\sqrt N L_0)$, and the remaining labels cost
at most $O(L_0)$ each. Now $w\le R$ and $|I_j|\le\delta$.
The log oscillation on the entire slice is bounded by
\[
            O(R\sqrt N L_0\delta+NR^2\delta^2)
                         =O_k(L_0^3/\sqrt N).
\]
We bound the slice divergence pointwise using the event
at the sampled configuration. There is no conditioning
of $P_j$ on the good event. Squaring this last bound for
interior coordinates and using the first bound otherwise
gives
\begin{equation}\label{local:smooth}
               \sum_j \E\KL(P_j\Vert\uu_{I_j})
                         =O_k(L_0^6).
\end{equation}

\subsection{Narrow intervals and comparisons}\label{local-s6}\label{local:narrow}

If $|I_j|<u\le\delta$, an inequality other than a bin wall
must become tight within distance $u$ of the sampled
coordinate. Otherwise intersecting the bin with the
radius-$u$ neighborhood would already leave length
at least $u$. In all configurations
\begin{equation}\label{local:crude}
              \PP\{|I_j|<u\}\le C N^6 u .
\end{equation}
In fact a pair of different edge slopes, possibly from
different arms, must be within $(N+1)u$ at the sample,
since the winning coordinate moves at speed at most one
and any competing slope at speed at most $N$. There are
$O(N^4)$ pairs. Condition on all but an endpoint present
in only one edge. Its slope coefficient in the difference
has magnitude at least $1/N$, and its height density is
bounded. This proves \eqref{local:crude}. A much smaller
coefficient is needed for interior gaps.

\subsubsection*{Conditioning on one endpoint}
Use the height part of $\mathcal G$ only where specified,
meaning $|y_i|,E_i\le C_0 L_0$ at all labels used in the
comparison. We record two estimates which also work on
a restricted window with fixed endpoint sets.

\begin{lemma}\label{local:near}
For a given gap, the probability that the height bound
holds and some loser in \eqref{local:wall} has slack at most
$z$ is $O(L_0 z)$. For two distinct gaps with distinct
witnesses, the probability that the height bound holds,
the first witness has length at most $R$ and their slopes
are within $u$ is $O(RL_0 u)$. The second estimate also
holds with a fixed target in place of the second gap.
\end{lemma}

\begin{proof}
On conditioning on all but one label $i$, orient its
height $x$ so larger values favor an edge through $i$
at the first gap. Thus $x$ has law $\log E$ or $-\log E$.
The ratio of its density to its upper tail is respectively
$e^x$ or $e^{-x}/(\exp(e^{-x})-1)$. The latter is at
most one and the former is at most $C_0 L_0$ on the
height bound. In the increasing orientation for a left
endpoint we use $x=y_i$, for a right endpoint $x=-y_i$.

For a near loser choose one of its endpoints absent from
the winner. The best slope without that endpoint is
fixed. The endpoint wins for $x>\tau$ for a fixed
threshold $\tau$ given the others, by taking the first
crossing over all its incident edges. In height units
each such inequality has slope one in $x$, so a losing
slack at most $z$ requires $x\in[\tau-z,\tau]$. It
suffices to treat $z\le1/L_0$, by the trivial bound
otherwise. If the interval meets the height bound,
the density to tail ratio throughout the interval is at
most $e C_0 L_0$ (enlarge $C_0$ to exceed one).
Integration of the logarithmic tail derivative gives an
interval probability at most
\[
    (\exp(e C_0 L_0 z)-1)\PP(x>\tau)
                \le C L_0 z\,\PP(x>\tau).
\]
Sum over all possible endpoints and average. The sum
of the winning probabilities is exactly two. Missing
incident competitors can be ignored, and if there is no
possible winner excluding $i$ this losing case is empty.

For near slopes, use an endpoint of the first winner
absent from the second. The second slope is then the
best excluding that endpoint, a fixed target given
the others. Omit the case if exclusion is impossible.
For a prescribed target just use either endpoint of
the first winner. On its winning half-line the maximum
over incident edges of length at most $R$ increases
at speed at least $1/R$ and gives the actual answer
whenever the winning edge has this length bound.
Hence the admissible heights are contained in an
interval of length $2Ru$. On the winning half-line
with good height the density is at most $C_0 L_0$
times the probability of that half-line. Summing over
endpoints again proves the claim. The argument allows
an always winning endpoint with threshold $-\infty$.
\end{proof}

\subsubsection*{Which inequalities can move?}
Fix $2S<j<N-2S$. We show that for $0<u\le\delta$,
\begin{equation}\label{local:tight}
        \PP(\mathcal G,\ |I_j|<u)\le C_k L_0^6 u .
\end{equation}
Consider first \eqref{local:wall} at a gap $g\ne j$ on the
moving arm. Its slack changes by at most $Ru$ since
only one component translates and $w\le R$. At $g=j$
it can change by $(R+c-a)u$. For either case, if $g$
has at least $a_0$ labels on each side, a competitor
reaching the wall has slope at the sample at least
\[
                  1/a_0-(R+1)u\ge 1/(2a_0)
\]
for large $N$. Its length is then at most $R$ by
the height bound. Thus even at $j$ the original slack
was at most $2Ru$. For $g$ at distance greater than
$S+2R$ from $j$ and more than $2R$ gaps from both ends,
the endpoints of such a competitor have equal velocity
by Lemma~\ref{local:regular}. Its slack cannot change.
This leaves $O(S)$ gaps, including \emph{all} end
gaps even if their edges are long. By Lemma~\ref{local:near}
the total cost is $O(S L_0 R u)$ in probability.

A change of order within a marked group requires a
near tie of the moving gap with one of $O_k(1)$ other
slopes. This costs $O_k(RL_0 u)$. For the tree marks,
only the three rows at the group containing $j$ can
have a moving coordinate. Consider a potential parent
or child at group distance $b\ge1$ in the same row.
For $b\le 12R$ use Lemma~\ref{local:near} for each of the
$O_k(1)$ possible supplying gaps per group. The sum is
$O_k(R^2 L_0 u)$.

For $b>12R$ use the fact that \emph{both} entries of a
direct parent-child pair beat every intervening entry.
This follows from inorder and the heap inequalities:
every strictly intervening position is a descendant of
that child. On $\mathcal G$, replace the signed gaps of
each marked group by their radius-$R$ restrictions, which
agree there. Between the two candidate groups take a
subsequence spaced $4R$ groups apart, starting from the
far endpoint and stopping at least $4R$ groups before
the moving group. Including the far endpoint gives at
least $c b/R$ independent identically distributed
continuous row entries in these restricted windows.
Their windows are also disjoint from the moving group's
window. The far endpoint must win this subsequence,
an event of probability at most $C R/b$.
Fix these windows. The restricted slope at $j$ must be
within $u$ of that far value. Retain only the local
height bound at $j$ and the length bound on its witness
for this last condition. The fixed-target estimate of
Lemma~\ref{local:near} costs $O(R L_0 u)$ independently of
the fixed values. In this multiplication the global
event was dropped \emph{before} using independence,
leaving necessary local conditions only.
Summing over $b$ and directions costs $O_k(R^2 L_0^2 u)$.
Since $S=O(L_0^3)$ and $R=O(L_0^2)$, these bounds
prove \eqref{local:tight}.

\subsubsection*{Summing and returning to the stationary arms}
Integrate with $u=\delta e^{-t}$ over $t\ge0$.
By \eqref{local:crude} each fringe coordinate costs $O(L_0)$,
and the contribution of $t>20L_0$ summed over all
coordinates is $o(1)$. Up to $20L_0$ we may pay for
the exceptional event by $20L_0\PP(\mathcal G^c)$ per
coordinate. Equation~\eqref{local:tight} then gives
\[
        \sum_j \E\log\frac{\delta}{|I_j|}
          =O_k(SL_0+N L_0^6\delta+1)=O_k(L_0^6).
\]
Together with \eqref{local:smooth}, \eqref{local:slice} and
\eqref{local:bulkfinite} this gives
\begin{equation}\label{local:finiteupper}
             \ent(C)\le p_m(\log m+\dens)+O_k(L_0^6).
\end{equation}

Couple by extending the finite arms with independent
heights on both ends. By \eqref{local:loc} all individual
slopes in the marked interval agree with their stationary
versions except on a flag of probability $p=O(N^{-10})$.
On agreement the bin and order marks there and the
restricted trees are available from $C$. Encode the
$O_k(R)$ omitted slopes' stationary bins and their
within-group orders. Insert missing tree positions at
the two ends of each row for $O_k(R\log N)$ nats:
one extreme insertion needs only a spine position.
The expected entropy cost per extra bin is $O(\log(2m))$
by its first moment and the geometric entropy bound.
These unconditional costs upper bound the corresponding
average conditional costs on agreement.

On failure we can send the whole stationary code anew.
Conditional on a flag of positive probability $p$, each
bin has mean at most $O(m/p)$, and so its entropy is
$O(1+\log m+\log(1/p))$. The orders and trees together
cost $O_k(N)$ by counting or by a parenthesis code.
The weighted cost on failure is therefore $o(1)$.
Sending also the flag gives
\[
            \ent(\code_m)\le\ent(C)+O_k(L_0^3).
\]
This proves the order bound in \eqref{local:sandwich} and
completes the analytic parts of Theorems~\ref{local:main}
and~\ref{local:quant}.

\subsection{One witness and its mean log length}\label{local-s7}\label{local:numerical}

\subsubsection*{A positive integral}
Work on the stationary arm with $y_i=\log E_i$. For gap
zero write the winning labels as $-i,j$ with $i\ge0$,
$j\ge1$. At their crossing slope $s$ put
\[
    x=E_{-i} e^{-is}=E_j e^{js},\quad
    u_h=x e^{hs},\qquad R(s)=\frac1{e^s-1}.
\]
The letter $i$ here and in exponents is an integer label.
At this time all other left tilted exponentials must be
below $x$, and all other right ones above it. The
absolute Jacobian on the endpoint exponentials is
$(i+j)x e^{(i-j)s}$. Thus the probability element on
$s,x>0$ for this choice of endpoints is
\begin{equation}\label{local:weight}
 (i+j)e^{-js} e^{-x R(s)}
     u_i e^{-u_i}\!
     \prod_{\substack{h\ge0\\h\ne i}}
                       (1-e^{-u_h})\dd x\dd s .
\end{equation}
Indeed the right survival factors together with the
right endpoint density supply $e^{-x R(s)}$. For the
left use the distribution functions except at the
chosen endpoint. Summing and integrating counts each
winner once by \eqref{local:loc}.

Put $K=10^6$. We find separate lower bounds on the
integrals with weights
\[
             w_1(v)=\log v,\qquad
             w_2(v)=\max(0,\log(K/v)),\qquad v=i+j .
\]
The first integral is $\eta=\E\log W_*$. By splitting at the
cutoff, the second is $\log K-\eta+\E\max(0,\log(W_*/K))$.
For $x\ge K$ we have
\begin{equation}\label{local:tail}
    \PP(W_*>x)\le2 e^{-\sqrt x/10},\qquad
    \E\max(0,\log(W_*/K))\le0.04 e^{-100}.
\end{equation}
For the first inequality use the disjoint pairs in
\eqref{local:loc} with $\lfloor\sqrt x\rfloor$ trials and
threshold $1/\sqrt x$. The first term is at most
$e^{-\sqrt x/10}$ since $p=(1+e^2)^{-1}>0.11$.
The remaining sum $\sum_{\ell>x}\ell e^{-\ell/\sqrt x}$
is at most $\int_{x-1}^{\infty} t e^{-t/\sqrt x}\dd t$
and satisfies the same bound. Integrate against $\dd x/x$
and use $1/\sqrt x\le1/1000$ after substitution.
The two positive weights allow simultaneous omission
of terms from both lower sums, with no small-slope
extrapolation.

\subsubsection*{Computing finite sums}
On $[1/16,24]$ use panels $[a,b]$ with $b=13a/12$,
shortening the last. Keep $0\le i<I=\lceil13/a\rceil$
and $i+j\le M=\lceil31/a\rceil$. For either weight
the sum over $j$ in \eqref{local:weight}, with the common
factors removed, is obtained from
\[
    D_M=0,\quad D_i=e^{-s}\big((i+1)w(i+1)+D_{i+1}\big)
                 \quad(i=M-1,\ldots,0).
\]
In $t=\log x$ use step $1/16$, retaining the nodes
$-8,-8+1/16,\ldots,4$. Include the factor $x$ from
$\dd x=x\dd t$. At real retained nodes we truncate the
product to $h<I$. The omitted product is at least
$1-\zeta$, where
\[
     \zeta=\frac{\exp(-e^5)}{1-\exp(-e^5/16)}<10^{-60}.
\]
This follows from $x e^{Is}\ge e^5$, $s\ge1/16$ and a
geometric majorant on the sum of missing exponentials.
Finally apply the 38-node Gauss--Legendre rule in $s$
on each panel. Denote the resulting sums with truncated
product by $P_1,P_2$.

\begin{proposition}\label{local:errors}
Lower bounds on the two integrals are
$(1-\zeta)(P_j-\epsilon)$, $j=1,2$, with
\begin{equation}\label{local:error}
       \epsilon=
        \frac{24\cdot2\cdot10^8}{\exp(16\pi)-1}
        +\frac{24\cdot8\cdot10^8}{2^{76}} <10^{-10}.
\end{equation}
\end{proposition}

\begin{proof}
The order of truncation matters. First, at \emph{real}
$s$, apply the infinite trapezoid estimate in $t$ to
the retained endpoint terms with \emph{full} left product,
divided by $1-\zeta$. Drop the unretained trapezoid nodes
by positivity. At each remaining node the divided product
is at least the truncated product by the preceding bound.
Only at this point use complex $s$, for the \emph{finite}
sum with truncated product. In particular no continuation
of the infinite product in complex slope is needed.

Here are details of the bounds in both variables. Write
$\sigma=\Re s$. In the first step take $|\Im t|\le1/2$.
In the second take $t$ at a real retained node and $s$
in the Bernstein ellipse of parameter 2 about its panel.
Its semiaxes are $5(b-a)/8$ and $3(b-a)/8$.
Consequently
\[
   \sigma\ge(1-1/96)a>0.06,\qquad
   |\Im s|\le a/32\le3/4,\qquad
   (I-1)|\Im s|<13/32 .
\]
In this ellipse $\Re R(s)>0$ since $\cos(\Im s)>e^{-\sigma}$.
For $a\ge1/2$ use $\cos(3/4)>0.7$, and for $a<1/2$
use $1-\cos(\Im s)\le a^2/2048$ and
$1-e^{-\sigma}\ge1-e^{-a/2}\ge a/4$.
In both steps $|e^{-xR(s)}|\le1$ and each $u_h$ used
has argument at most $1/2$ in absolute value. Hence
$\Re u_h\ge c|u_h|$ with $c=7/8$.

For $|u|\le2$ in this sector, $|1-e^{-u}|\le1$.
Indeed $2\cos(\Im u)\ge e^{-\Re u}$ by splitting at
$\Re u=1$ and using $|\Im u|\le0.55\Re u$. For the
remaining factors use $1+e^{-\Re u}$ as a bound. Since
successive moduli increase by at least $\exp(0.06)$,
the product excluding any one index is bounded by
\[
          \exp\left(\frac{e^{-7/4}}{1-e^{-0.06\cdot7/4}}\right)<10 .
\]
The infinite product in the first step converges uniformly
on compact subsets of the strip by the same tail bound.

Let $z=|x|e^{i\sigma}$, still with integer $i$.
The remaining height factor including the differential
is bounded in modulus by
\[
               |x u_i e^{-u_i}|\le e^{-i\sigma} z^2 e^{-cz}.
\]
The last function of $z$ without the prefactor has
integral $1/c^2$ against $\dd z/z$. Its sum on any
log mesh of step $1/16$, multiplied by that step, is
at most $1/c^2+ \sup_z(z^2e^{-cz})/16<2$ by unimodality.
The bound 2 also accommodates division of the integral
by $1-\zeta$ in the first step. Both weights used are
at most 14 on the retained pairs. Thus both the absolute
line integral in the strip and the modulus of the finite
mesh sum in the ellipse are bounded by
\[
        10\cdot2\cdot14\sum_{v\ge1}v^2e^{-0.06v}
             \le \frac{10\cdot2\cdot14\cdot2}{(1-e^{-0.06})^3}
             <10^8 .
\]

For completeness, periodize the first integrand with
period $1/16$, multiplying the sum by $1/16$. The
constant Fourier coefficient gives the desired integral.
Shifting contours to the two edges of the strip bounds
the other coefficients at index $l$ by
$10^8 e^{-16\pi |l|}$. The height envelope above gives
absolute convergence and vanishing vertical segments.
Summing and integrating in $s$ gives the first error
in \eqref{local:error}. For the second, on the rescaled panel
truncate the Chebyshev series at degree 75. By the Laurent
expansion on $|z|=2$ after the substitution
$(z+z^{-1})/2$, the tail is at most
$4\cdot10^8/2^{76}$ uniformly on the real interval.
The positive quadrature integrates that polynomial
exactly. Charge the tail once for integration and once
for quadrature, and sum the lengths of the panels.
This gives the second error. Restoring the factor
$1-\zeta$ proves the claim.
\end{proof}

The calculation uses 128-bit ball arithmetic at 2,850
slope nodes, with 193 height nodes per slope.
Table~\ref{local:tab:values} gives the uncorrected sums
rounded for display. Using the balls themselves in
Proposition~\ref{local:errors} and \eqref{local:tail} gives
\[
              0.960580445 < \eta < 0.960581264 .
\]
Subtracting from $1+\gamma_{\rm E}$ proves the stated
interval for $\dens$.

\begin{table}[ht]
\centering
\caption{Lower-sum calculation before the analytic corrections.
Neither sum is an estimate of a tree information rate.\label{local:tab:values}}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity & Finite sum \\
\midrule
Log length, $P_1$ & $0.96058044533684209694$\\
Complementary weight, $P_2$ & $12.85492929459386797859$\\
\bottomrule
\end{tabular}
\end{table}

\FloatBarrier
\section{From local comparisons to testing rates}\label{sec-end}
The support and rate questions separate already at width two.
At unit width, what is the exact decay rate of the support
probability under independence? For general interval cells,
can one decide feasibility without searching over tight
components? At positive exponential reliability the two-order
transition also leaves a quantitative problem. When the miss
tolerance is $\exp(-bn/\log n)$ for fixed $b>0$, how much of
the loss in the linear term is explained by one early clock?

For groups of fixed width at least two, the necessity in
Theorem~\ref{groups:reliability} covers two trees and the
three entries of order $q\log q$. The mixed observations
with one tree and an opposite rank or time vector still lack
a matching necessity result. The separator construction
also uses padding unavailable to two singleton trees.

The bounds in Theorem~\ref{local:main} give a terminating
search for a useful comparison, but its integrations can be
large. How much of the gain in exponent can a single explicit
rank comparison realize at width two? Is there a matching lower bound for the loss at radius
$r$? The ordering of the two improvements $j_k-i_k$ and
$l_k-i_k$ at small widths is also open. The regime in which
the width grows with the number of groups requires separate
uniform estimates \cite{timing}.

\par\medskip\noindent\textbf{A note on process.}\enspace
Learned Response Labs is a research collaboration between the author
and AI systems. The author chose the problems and directed the research
and review. OpenAI ChatGPT contributed ideas about permanent cuts.
OpenAI Codex developed arguments, drafted the paper and wrote the
software. Separate Codex sessions reviewed earlier arguments and checked
the assembled manuscript's references and finite bounds. Afterwards an
Anthropic Claude Code session that had not worked on the paper read
every proof and recomputed the main examples and constants with
programs of its own. It asked for three changes of wording, which are
included. The accompanying code checks the numerical bounds in
Section~\ref{unit:finite}, the shared fractions in
Section~\ref{groups:share} and the integral in
Section~\ref{local:numerical}, and it implements the test with
$57$ comparisons. It does not verify the general proofs. The author
decides whether to circulate the work. This article is a proof candidate
pending external mathematical review.\par

\end{document}